\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,array}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,shapes.geometric,calc}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={One Ratio Exposes Hidden 8D Triality as One Prime Locks Exceptional Symmetries},
  pdfauthor={Dave Goel}
}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\Spin}{Spin}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Nrm}{N}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spn}{span}

\title[Simultaneous Integral Images and Spin-8 Triality]{One Ratio Exposes Hidden 8D Triality as One Prime Locks Exceptional Symmetries}
\author{Dave Goel}
\subjclass[2020]{Primary 11F80; Secondary 20G25, 20G41, 11R39}
\keywords{compatible systems of Galois representations, simultaneous integral images, half-spin representations, exceptional algebraic groups, triality}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 14, 2026. This version: December 14, 2026.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Starting from a single coefficient place of a regular weakly compatible system of $\ell$-adic Galois representations over a number field (with uniformly potentially unipotent bad inertia) whose connected derived action is half-spin of type $D_r$ ($r\ge 5$) or minuscule of type $E_6$ or $E_7$, we propagate strong irreducibility and full monodromy to every coefficient place above a density-one set of rational primes and prove an exact simultaneous integral commutator-subgroup image formula governed by the adjoint trace field. In dimension eight, one scalar-invariant exterior trace ratio detects $\Spin_8$ triality among separately given compatible families, embeds them into one simultaneous integral image, and reconstructs the third eight-dimensional Frobenius polynomial whenever both given traces are nonzero. Under an explicit residual algebraic envelope hypothesis allowing repeated zero weights, we also prove full split simultaneous integral images for $G_2$ in dimensions $7$ and $14$ and for the $248$-dimensional adjoint representation of $E_8$.
\end{abstract}

\section{Introduction and results}\label{sec:intro}

The study of simultaneous $\ell$-adic monodromy groups in a compatible system of Galois representations goes back to Serre's open-image program~\cite{Se94} and Larsen's hyperspecial maximality conjecture~\cite{Lar}. When the algebraic monodromy group is already known across the system and the coefficients lie in $\mathbb Q$, Larsen~\cite[Theorem~3.17]{Lar} proved hyperspecial maximality at individual primes of natural density one. Two sharper questions remained open for general coefficient fields: how to propagate full monodromy from a single coefficient place, and how to describe the simultaneous integral image across all places of the adjoint trace field.

Several obstructions appear as soon as one passes to arbitrary coefficient fields. A single Frobenius characteristic polynomial $P_v(X)$ can come from two inequivalent linear representations of the same simple group, and an unknown scalar twist hides the underlying derived group. Even after removing scalars, the field $K$ generated by normalized Frobenius polynomials can strictly contain the adjoint trace field $K_0$. In type $D_{2m}$, for instance, the two half-spin representations kill different order-$2$ subgroups of the geometric center $\mu_2\times\mu_2$, so a naive direct product of separate images would contain central elements that cannot occur simultaneously.

\begin{figure}[t!]
\centering
\definecolor{priorGrayFill}{RGB}{212,216,222}
\definecolor{priorGrayStroke}{RGB}{100,106,115}
\definecolor{provedGreenFill}{RGB}{16,118,62}
\definecolor{provedGreenStroke}{RGB}{8,72,36}
\definecolor{condGreenFill}{RGB}{72,162,112}
\definecolor{condGreenStroke}{RGB}{12,86,46}
\definecolor{gridLight}{RGB}{234,237,241}

\begin{tikzpicture}[font=\footnotesize]

\begin{scope}[shift={(0,7.25)}, x=1.60cm, y=0.88cm]
  \node[anchor=west, font=\scriptsize\bfseries] at (1.35, 8.85)
    {(a) Prior literature (Larsen 1995; BLGGT 2014; Hui 2023): integral images open};

  \fill[white] (1.35, 2.2) rectangle (9.25, 8.55);
  \foreach \yy/\lbl in {3/8, 4/16, 5/32, 6/64, 7/128, 8/256} {
    \draw[gridLight, line width=0.5pt] (1.35, \yy) -- (9.25, \yy);
    \draw[black, line width=0.5pt] (1.35, \yy) -- (1.27, \yy)
      node[left, inner sep=3pt] {$\lbl$};
  }
  \foreach \rr in {2,3,4,5,6,7,8} {
    \draw[gridLight, line width=0.5pt] (\rr, 2.2) -- (\rr, 8.55);
    \draw[black, line width=0.5pt] (\rr, 2.2) -- (\rr, 2.08)
      node[below, inner sep=3pt] {$\rr$};
  }
  \draw[black, line width=0.7pt] (1.35, 2.2) rectangle (9.25, 8.55);

  \node[rotate=90, anchor=center, font=\footnotesize] at (0.68, 5.38) {Dimension $\dim V$ ($\log_2$ scale)};

  \draw[priorGrayStroke, line width=1.9pt, dashed, -{Latex[length=5.5pt,width=4.2pt]}]
    (4.0, 3.0) -- (8.85, 7.85);
  \node[priorGrayStroke, anchor=west, font=\scriptsize\itshape] at (4.55, 3.02)
    {Half-spin family $\dim V = 2^{r-1}$};

  \foreach \rr/\yy/\lbl in {5/4.000/{$D_5\,(16)$}, 6/5.000/{$D_6\,(32)$}, 7/6.000/{$D_7\,(64)$}, 8/7.000/{$D_8\,(128)$}} {
    \filldraw[fill=priorGrayFill, draw=priorGrayStroke, line width=0.8pt] (\rr, \yy) circle (1.65pt);
    \node[priorGrayStroke, anchor=south east, inner sep=4.5pt, font=\scriptsize] at (\rr, \yy) {\lbl};
  }
  \filldraw[fill=priorGrayFill, draw=priorGrayStroke, line width=0.8pt] (4.0, 3.000) circle (1.75pt);
  \node[priorGrayStroke, anchor=north, inner sep=5.5pt, font=\scriptsize] at (4.0, 3.000) {$D_4\,(8)$};

  \filldraw[fill=priorGrayFill, draw=priorGrayStroke, line width=0.8pt] (6.0, 4.755) circle (1.65pt);
  \node[priorGrayStroke, anchor=north west, inner sep=4.5pt, font=\scriptsize] at (6.0, 4.755) {$E_6\,(27)$};

  \filldraw[fill=priorGrayFill, draw=priorGrayStroke, line width=0.8pt] (7.0, 5.807) circle (1.65pt);
  \node[priorGrayStroke, anchor=north west, inner sep=4.5pt, font=\scriptsize] at (7.0, 5.807) {$E_7\,(56)$};

  \node[draw=priorGrayStroke, fill=priorGrayFill, line width=0.8pt, diamond, inner sep=1.9pt] at (2.0, 2.807) {};
  \node[priorGrayStroke, anchor=west, inner sep=6pt, font=\scriptsize] at (2.0, 2.807) {$G_2\,(7)$};

  \node[draw=priorGrayStroke, fill=priorGrayFill, line width=0.8pt, diamond, inner sep=1.9pt] at (2.0, 3.807) {};
  \node[priorGrayStroke, anchor=west, inner sep=6pt, font=\scriptsize] at (2.0, 3.807) {$G_2\,(14)$};

  \node[draw=priorGrayStroke, fill=priorGrayFill, line width=0.8pt, diamond, inner sep=1.9pt] at (8.0, 7.954) {};
  \node[priorGrayStroke, anchor=east, inner sep=6pt, font=\scriptsize] at (8.0, 7.954) {$E_8\,(248)$};

  \filldraw[fill=priorGrayFill, draw=priorGrayStroke, line width=0.8pt]
    ($(4.0,4.700)+(-2.0pt,-2.0pt)$) rectangle ($(4.0,4.700)+(2.0pt,2.0pt)$);
  \node[priorGrayStroke, anchor=east, inner sep=6pt, font=\scriptsize] at (4.0, 4.700) {$F_4\,(26)$};

  \filldraw[fill=priorGrayFill, draw=priorGrayStroke, line width=0.8pt]
    ($(4.0,5.700)+(-2.0pt,-2.0pt)$) rectangle ($(4.0,5.700)+(2.0pt,2.0pt)$);
  \node[priorGrayStroke, anchor=east, inner sep=6pt, font=\scriptsize] at (4.0, 5.700) {$F_4\,(52)$};

  \node[draw=priorGrayStroke, fill=priorGrayFill!45, rounded corners=2pt, inner sep=5pt,
        anchor=north west, align=left, font=\scriptsize] at (1.58, 8.32)
    {\textbf{? OPEN across all shown types}\\[-1pt]
     Regular cases: bi-character \& envelopes known;\\[-1pt]
     single-place propagation \& simultaneous integral\\[-1pt]
     images over $K_0$ unknown ($14, 26, 52, 248$ non-regular)};
\end{scope}

\begin{scope}[shift={(0,0)}, x=1.60cm, y=0.88cm]
  \node[anchor=west, font=\scriptsize\bfseries] at (1.35, 8.85)
    {(b) This paper (Theorems A, B, and C): simultaneous integral images over $K_0$};

  \fill[white] (1.35, 2.2) rectangle (9.25, 8.55);
  \foreach \yy/\lbl in {3/8, 4/16, 5/32, 6/64, 7/128, 8/256} {
    \draw[gridLight, line width=0.5pt] (1.35, \yy) -- (9.25, \yy);
    \draw[black, line width=0.5pt] (1.35, \yy) -- (1.27, \yy)
      node[left, inner sep=3pt] {$\lbl$};
  }
  \foreach \rr in {2,3,4,5,6,7,8} {
    \draw[gridLight, line width=0.5pt] (\rr, 2.2) -- (\rr, 8.55);
    \draw[black, line width=0.5pt] (\rr, 2.2) -- (\rr, 2.08)
      node[below, inner sep=3pt] {$\rr$};
  }
  \draw[black, line width=0.7pt] (1.35, 2.2) rectangle (9.25, 8.55);

  \node[rotate=90, anchor=center, font=\footnotesize] at (0.68, 5.38) {Dimension $\dim V$ ($\log_2$ scale)};
  \node[anchor=center, font=\footnotesize] at (5.30, 1.38) {Lie rank $r$ of the simple derived group};

  \draw[provedGreenStroke!55, line width=1.1pt, dashed] (4.0, 3.0) -- (5.0, 4.0);

  \draw[provedGreenFill, line width=2.2pt, -{Latex[length=6pt,width=4.5pt]}]
    (5.0, 4.0) -- (8.85, 7.85);
  \node[provedGreenStroke, anchor=west, font=\scriptsize\bfseries] at (5.30, 3.45)
    {Thm.~A: $D_r$ half-spin ($2^{r-1},\, r \ge 5$)};

  \foreach \rr/\yy/\lbl in {5/4.000/{$D_5\,(16)$}, 6/5.000/{$D_6\,(32)$}, 7/6.000/{$D_7\,(64)$}, 8/7.000/{$D_8\,(128)$}} {
    \filldraw[fill=provedGreenFill, draw=provedGreenStroke, line width=0.8pt] (\rr, \yy) circle (1.65pt);
    \node[provedGreenStroke, anchor=south east, inner sep=4.5pt, font=\scriptsize\bfseries] at (\rr, \yy) {\lbl};
  }

  \filldraw[fill=provedGreenFill, draw=provedGreenStroke, line width=0.9pt] (4.0, 3.000) circle (2.2pt);
  \draw[provedGreenStroke, line width=0.65pt] (4.0, 3.000) circle (4.0pt);
  \node[provedGreenStroke, anchor=north west, inner sep=4pt, font=\scriptsize\bfseries] at (4.08, 2.86)
    {Thm.~B: $D_4$ triality ($8$; witness)};

  \filldraw[fill=provedGreenFill, draw=provedGreenStroke, line width=0.8pt] (6.0, 4.755) circle (1.65pt);
  \node[provedGreenStroke, anchor=north west, inner sep=4.5pt, font=\scriptsize\bfseries] at (6.0, 4.755)
    {Thm.~A: $E_6\,(27)$};

  \filldraw[fill=provedGreenFill, draw=provedGreenStroke, line width=0.8pt] (7.0, 5.807) circle (1.65pt);
  \node[provedGreenStroke, anchor=north west, inner sep=4.5pt, font=\scriptsize\bfseries] at (7.0, 5.807)
    {Thm.~A: $E_7\,(56)$};

  \node[draw=condGreenStroke, fill=condGreenFill, pattern=north east lines, pattern color=condGreenStroke,
        line width=0.85pt, diamond, inner sep=2.1pt] at (2.0, 2.807) {};
  \node[condGreenStroke, anchor=west, inner sep=6pt, font=\scriptsize\bfseries] at (2.0, 2.807)
    {Thm.~C: $G_2\,(7)$};

  \node[draw=condGreenStroke, fill=condGreenFill, pattern=north east lines, pattern color=condGreenStroke,
        line width=0.85pt, diamond, inner sep=2.1pt] at (2.0, 3.807) {};
  \node[condGreenStroke, anchor=west, inner sep=6pt, font=\scriptsize\bfseries] at (2.0, 3.807)
    {Thm.~C: $G_2\,(14)$};

  \node[draw=condGreenStroke, fill=condGreenFill, pattern=north east lines, pattern color=condGreenStroke,
        line width=0.85pt, diamond, inner sep=2.1pt] at (8.0, 7.954) {};
  \node[condGreenStroke, anchor=east, inner sep=6pt, font=\scriptsize\bfseries] at (8.0, 7.954)
    {Thm.~C: $E_8\,(248)$};

  \filldraw[fill=priorGrayFill, draw=priorGrayStroke, line width=0.8pt]
    ($(4.0,4.700)+(-2.0pt,-2.0pt)$) rectangle ($(4.0,4.700)+(2.0pt,2.0pt)$);
  \node[priorGrayStroke, anchor=east, inner sep=6pt, font=\scriptsize] at (4.0, 4.700) {$F_4\,(26)$ ?};

  \filldraw[fill=priorGrayFill, draw=priorGrayStroke, line width=0.8pt]
    ($(4.0,5.700)+(-2.0pt,-2.0pt)$) rectangle ($(4.0,5.700)+(2.0pt,2.0pt)$);
  \node[priorGrayStroke, anchor=east, inner sep=6pt, font=\scriptsize] at (4.0, 5.700) {$F_4\,(52)$ ?};

  \node[draw=black!50, fill=white, rounded corners=2pt, inner sep=5pt,
        anchor=north west, font=\scriptsize] at (1.58, 8.32) {%
    \begin{tabular}{@{}cl@{}}
      \tikz[scale=1,sharp corners,baseline=-2.5pt]\filldraw[fill=provedGreenFill, draw=provedGreenStroke, line width=0.85pt] (0,0) circle (2.2pt);
        & \textbf{Proved unconditionally} (Thms.~A, B) \\
      \tikz[scale=1,sharp corners,baseline=-2.5pt]\filldraw[draw=condGreenStroke, fill=condGreenFill, pattern=north east lines, pattern color=condGreenStroke, line width=0.85pt] (0,3.0pt)--(3.0pt,0)--(0,-3.0pt)--(-3.0pt,0)--cycle;
        & \textbf{Under envelope hyp.} (Thm.~C; $G_2, E_8$) \\
      \tikz[scale=1,sharp corners,baseline=-2.5pt]\filldraw[fill=priorGrayFill, draw=priorGrayStroke, line width=0.85pt] (-2.2pt,-2.2pt) rectangle (2.2pt,2.2pt);
        & \textcolor{priorGrayStroke}{\textbf{? Open} ($F_4$; see \S\ref{sec:discussion})} \\
    \end{tabular}%
  };
\end{scope}

\end{tikzpicture}

\caption{Simple derived Lie types and representations on the $(r, \dim V)$ plane ($\log_2$ vertical scale). \textbf{(a)}~Prior literature (\cite{Lar,BLGGT,Hu}) established formal bi-characters and residual algebraic envelopes for regular systems (and individual-prime hyperspecial maximality with $\mathbb Q$-coefficients for known monodromy), leaving single-place propagation and density-one simultaneous integral commutator images over the adjoint trace field $K_0$ open across all shown types. \textbf{(b)}~Theorems~\ref{thm:A} and~\ref{thm:B} unconditionally establish density-one simultaneous integral commutator images along the half-spin ray $\dim V = 2^{r-1}$ ($r\ge 5$), for $E_6(27)$ and $E_7(56)$, and (given a companion witness) for $\Spin_8$ triality at $D_4(8)$. Theorem~\ref{thm:C} treats $G_2(7)$, $G_2(14)$, and $E_8(248)$ under an explicit residual-envelope hypothesis, while type $F_4$ ($26, 52$) remains open (\S\ref{sec:discussion}).}
\label{fig:landscape}
\end{figure}

Hui's formal bi-character theorem and residual algebraic envelope theorems~\cite{Hu} allow one to compare maximal tori across different coefficient places. Knowing the torus weights alone, however, does not determine the ambient simple group. In dimension eight, the standard orthogonal representation $\SO_8$, the symplectic group $\Sp_8$, and the reducible direct sum $\SO_4 \times \SO_4$ all share the same torus weights. Even after the simple group is identified as type $D_4$, the three eight-dimensional representations of $\Spin_8$ have identical exterior-square characters. To separate a reducible sum from a genuine triality twist, we read off both the local Galois action on weights and the return permutation obtained after passing to a residue field extension.

We address these recognition and simultaneous integral-image questions in three settings, summarized in Figure~\ref{fig:landscape} and Table~\ref{tab:comparison}:
\begin{enumerate}
\item For regular compatible systems, we start from a single coefficient place where the connected derived action is half-spin of type $D_r$ ($r\ge 5$) or minuscule of type $E_6$ or $E_7$. We propagate strong irreducibility and full monodromy to every coefficient place above a set of rational primes of natural density one, and we prove an exact simultaneous integral commutator-subgroup image formula in which the adjoint trace field $K_0$ governs which local factors vary independently (Theorem~\ref{thm:A}).
\item In dimension eight, we detect $\Spin_8$ triality among separately given compatible families via a single scalar-invariant exterior-square trace ratio. This invariant immediately rules out $\Sp_8$. Without assuming regularity or Hodge--Tate conditions on the companions, we embed all families into the same simultaneous integral image. We also show that any two differently labeled eight-dimensional families uniquely determine the third eight-dimensional representation and its scalar at every common good place where both input traces are nonzero (Theorem~\ref{thm:B}).
\item Dropping regularity so that repeated zero Hodge--Tate weights are permitted, we establish full split simultaneous integral images for the $7$- and $14$-dimensional representations of $G_2$ and the $248$-dimensional adjoint representation of $E_8$, conditional on an explicit residual-envelope hypothesis (Theorem~\ref{thm:C}).
\end{enumerate}

The group-recognition arguments rely on finite permutation groups extracted from Frobenius eigenvalues. In the half-spin cases, the most frequent nontrivial ratios of eigenvalues isolate the unoriented coordinate axes of the $D_r$ root system. In types $E_6$ and $E_7$, two Weyl-group orders inside a single coset suffice. For $\Spin_8$ triality, the return permutation over a residue extension can be a square or a cube of a root isometry; we apply a Pfaffian sign test on opposite eigenvalue pairs to rule out $\SO_4\times\SO_4$. For the integral images, we lift a reduced Lie bracket on a saturated lattice via Whitehead's second lemma and assemble the places of $K_0$ through Nori's theorem, principal congruence layers, and profinite Goursat's lemma.

\subsection{Conventions}\label{subsec:conventions}

\begin{table}[t!]
\centering
\caption{Comparison of prior literature and the simultaneous integral commutator image results proved in this paper.}
\label{tab:comparison}
\footnotesize
\setlength{\tabcolsep}{1.8pt}
\begin{tabular}{@{}llll@{}}
\toprule
Type \& action & Dim & Prior literature~\cite{Lar,BLGGT,Hu} & This paper (Theorems~\ref{thm:A}--\ref{thm:C}) \\
\midrule
$D_r$ half-spin ($r\ge 5$) & $2^{r-1}$ & Bi-character \& envelopes & Density-$1$ image over $K_0$; $[K:K_0]\le 2$ (Thm.~\ref{thm:A}) \\
$E_6$ minuscule & $27$ & Bi-character \& envelopes & Density-$1$ image over $K_0$; $[K:K_0]\le 2$ (Thm.~\ref{thm:A}) \\
$E_7$ minuscule & $56$ & Bi-character \& envelopes & Density-$1$ image over $K_0$; $K=K_0$ (Thm.~\ref{thm:A}) \\
$D_4$ triality & $8$ & $\SO_8$ vs.\ $\Sp_8$/mixed open & Witness $J$: image ($[K:K_0]\le 3$) \& $3$rd rep.\ (Thm.~\ref{thm:B}) \\
$G_2$ minimal & $7$ & Reg.\ envelopes; non-reg.\ open & Split sim.\ product under env.\ hyp.\ (Thm.~\ref{thm:C}) \\
$G_2$ adjoint & $14$ & Regularity excludes $14$ & Split sim.\ product under env.\ hyp.\ (Thm.~\ref{thm:C}) \\
$E_8$ adjoint & $248$ & Regularity excludes $248$ & Split sim.\ product under env.\ hyp.\ (Thm.~\ref{thm:C}) \\
\bottomrule
\end{tabular}

\smallskip
{\scriptsize\emph{Standing hypotheses:} one starting place with the indicated derived action and uniformly potentially unipotent bad inertia; regularity in Theorems~\ref{thm:A}--\ref{thm:B}; a companion witness (with both Frobenius traces nonzero for pointwise reconstruction) in Theorem~\ref{thm:B}.}
\end{table}

For a number field $D$, write $G_D$ for its absolute Galois group, $\Delta_D$ for the closed commutator subgroup of $G_D$, $D^{\mathrm{sol}}$ for its maximal solvable extension, and $D^{(\ell')}$ for the compositum of all finite Galois extensions of $D$ of degree prime to $\ell$ inside a fixed algebraic closure. Set
\[
M_\ell(D) = D^{\mathrm{sol}} D^{(\ell')};
\]
using Galois extensions in $D^{(\ell')}$ is essential. For a finite subgroup $\Gamma\subseteq \GL_n(\overline{\mathbb F}_\ell)$ with $\ell>n$, any $y\in\Gamma$ of order $\ell$ defines the truncated exponential curve $y^t = \exp(t\log y)$ of~\eqref{eq:nori-curves}.

Fix number fields $F$ and $E$. Let $\rho=(\rho_\lambda)$ be a semisimple weakly compatible system over $F$ with coefficients in $E$ as in~\cite[\S 5.1]{BLGGT}: each $\rho_\lambda$ is a continuous $n$-dimensional representation of $G_F$ over $\overline E_\lambda$ ($\lambda\mid\ell$), unramified outside $\ell$ and a fixed finite set of places, with common geometric Frobenius characteristic polynomials $P_v\in E[X]$. Above $\ell$, each $\rho_\lambda$ is de Rham, crystalline away from the bad set, and has fixed labelled Hodge--Tate multisets.

\medskip
\noindent\textbf{Inertia hypothesis.} Over some finite extension $F'/F$, inertia at every bad place $v$ (of residue characteristic $p_v$) acts unipotently on $\rho_\lambda$ whenever $\lambda\nmid p_v$.
\medskip

We call $\rho$ \emph{regular} if the Hodge--Tate weights at each label are distinct. A coefficient choice specifies an embedding $E\hookrightarrow \overline{\mathbb Q}_\ell$ (enlarging $E$ merely repeats geometric representations). A bar denotes semisimplified reduction on a stable lattice over $\overline{\mathbb F}_\ell$. Call a representation \emph{strongly irreducible} when it stays absolutely irreducible on every open subgroup, and define its \emph{connected derived action} as the action of the derived subgroup of the identity component of its Zariski closure. Specifying a simply connected group and a highest weight refers to its image in that representation.

Passing to a finite base extension raises Frobenius eigenvalues to the residue degree. Write $a_j$ for the $j$th elementary symmetric function of the roots of a monic polynomial $P$, put $T=a_1$, and define
\[
P^*(X) = T^{-n} P(TX) \qquad (T\ne 0).
\]
In Theorems~\ref{thm:A} and~\ref{thm:B}, fix a finite Galois extension $B/F$ where the joint monodromy over all embeddings at each rational prime is connected (\S\ref{sec:tori}). Let $K$ be the field generated over $\mathbb Q$ by the coefficients of $P_v^*$ on $B$ with $T\ne 0$; the adjoint trace field $K_0\subseteq K$ is defined below. All densities of coefficient characteristics are natural densities among rational primes.

\subsection{The common image formula}\label{subsec:common-formula}

For a set $\mathcal L$ of rational primes, let $u\mid\ell$ run over places of $K_0$ with local integer rings $\mathcal O_u$. Our local models are unramified simple adjoint groups $H_u$ over $\mathcal O_u$ with simply connected covers $C_u$ (where \emph{unramified} means reductive and split over a finite unramified extension of $\mathcal O_u$). Put
\[
\mathcal J = \prod_{\ell\in\mathcal L} \prod_{u\mid\ell} C_u(\mathcal O_u).
\]
Index the chosen occurrences by $i$ (starting with all coefficient choices above every $\ell\in\mathcal L$), with induced place $u_i$ of $K_0$ and local embedding $\iota_i : (K_0)_{u_i}\hookrightarrow \overline{\mathbb Q}_{\ell_i}$. Over $\overline{\mathbb Q}_{\ell_i}$, identify the adjoint group of occurrence $i$ with $(H_{u_i})_{\overline{\mathbb Q}_{\ell_i}}$ via the unique $G_B$-equivariant isomorphism, and lift it to the simply connected covers. Writing $V_i$ for the resulting representation of $(C_{u_i})_{\overline{\mathbb Q}_{\ell_i}}$ of the stated highest weight, set
\[
\Phi\big((c_u)_u\big) = \big(V_i(\iota_i(c_{u_i}))\big)_i.
\]
Any factor selected multiple times receives the \emph{same} entry each time. The map $\Phi$ can carry a central kernel dictated by all selected representations jointly; existence and compatibility of these models and identifications form part of the theorems below.

\begin{maintheorem}\label{thm:A}
Suppose the system is regular and at one coefficient choice its connected derived action is one of the following:
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Type & Action & Dimension \\
\midrule
$D_r$, $r\ge 5$ & either half-spin & $2^{r-1}$ \\
$E_6$ & either minuscule & $27$ \\
$E_7$ & minuscule & $56$ \\
\bottomrule
\end{tabular}
\end{center}
Then there is a set $\mathcal L$ of rational primes of natural density one such that at every choice above every $\ell\in\mathcal L$ the representation is strongly irreducible. Its connected derived action has the indicated type and highest weight up to diagram automorphism. The geometric algebraic group generated by Nori's unipotent one-parameter subgroups $y^t$ (\S\ref{subsec:envelope}) of the initial residual image has the same action, and the reduction remains absolutely irreducible over $M_\ell(F)$.

Let $K_0$ be generated by the adjoint trace values in~\eqref{eq:adj-trace} (\S\ref{subsec:norm-fields}), each equal to the rank plus the sum of the distinct root values read from a generic good polynomial as in \S\S\ref{sec:half-spin}--\ref{sec:exceptional}. These values are the traces of the adjoint representation at every retained choice. We have $[K:K_0]\le 2$, with $K=K_0$ in type $E_7$. For the simultaneous representation $R$ in suitable bases one has
\begin{equation}\label{eq:sim-image}
R(\Delta_B) = R(G_{B^{\mathrm{sol}}}) = R(G_{F^{\mathrm{sol}}}) = \Phi(\mathcal J).
\end{equation}
This holds for every subcollection by projection. The local diagram action in types $D_r$ and $E_6$ on the two possible labels is the action on the extensions to $K$ of the induced embedding of $K_0$, fixing the chosen label if $K=K_0$. In particular one obtains the split form for trivial diagram action.

The geometric center in odd rank $D_r$ is cyclic of order four and either half-spin action is faithful. In even rank it is $\mu_2\times\mu_2$ and the two half-spin actions kill different subgroups of order two. The two minuscule actions of $E_6$ and the minuscule action of $E_7$ are faithful. Formula~\eqref{eq:sim-image} uses $\mathcal O_u$-points, so the center of $C_u(\mathcal O_u)$ may be strictly smaller than the geometric center.
\end{maintheorem}

\subsection{Separately given representations of dimension eight}\label{subsec:thmB}

\begin{maintheorem}\label{thm:B}
Let the initial system be regular of dimension eight and suppose one connected derived action is the full standard symplectic or special orthogonal action. Over the same $F$ take finitely many further continuous semisimple families of dimension eight indexed at all coefficient places of a finite enlargement of $E$, unramified with common good characteristic polynomials in that enlargement outside a fixed finite set of places and the coefficient characteristic (as in \S\ref{subsec:conventions}, with no Hodge--Tate or de Rham condition imposed on these companions). Compare coefficient choices using one embedding of this enlargement. Assume that each of these families and the initial one agree, at all common good places of $B$ outside a finite set, on the invariant
\begin{equation}\label{eq:J-inv}
J(P) = a_2^4 / a_8.
\end{equation}
Suppose that at least one family differs from the initial one in $P^*$ at a common good place of $B$ with both traces nonzero.

Then the first system satisfies the density, irreducibility, and image conclusions of Theorem~\ref{thm:A} for the eight-dimensional orthogonal representation. Because the symplectic case cannot admit the companion witness, the initial action is necessarily orthogonal; when $K=K_0$ in type $D_4$, fixing the selected label still allows an unramified outer involution swapping the two unselected labels (Proposition~\ref{prop:local-model}). Here
\[
K_0 = \mathbb Q\big(J(P_v) : v\text{ good on } B\big), \qquad [K:K_0]\le 3.
\]
At every retained coefficient choice, each companion family also has connected derived action given by an eight-dimensional orthogonal representation coming from the same simply connected group of type $D_4$ at a common embedding, and~\eqref{eq:sim-image} holds with all families included. Their three labels are the vector and the two half-spin nodes. Two families share a label if and only if their normalized good polynomials agree away from finitely many places, and any two distinct labels have trivial common geometric kernel.

The tensor product of two differently labeled representations contains a unique $G_F$-stable eight-dimensional summand, which carries the third label. At each common good place of $B$ where both input Frobenius traces are nonzero, the two given polynomials determine its characteristic polynomial explicitly via~\eqref{eq:recon} (\S\ref{subsec:recon-collisions}) at coefficient characteristics away from that place.
\end{maintheorem}

The companion families need no envelope or regularity hypothesis. The residual conclusions here are for the initial system. We specify the reconstruction and its sharp limitation at zero traces in \S\ref{sec:third-eight}.

\subsection{The additional envelope hypothesis}\label{subsec:thmC}

\begin{maintheorem}[under the envelope hypothesis of \S\ref{subsec:scalar-envC}]\label{thm:C}
Without assuming regularity, suppose that at one coefficient choice the connected derived action is the $7$-dimensional minimal representation or the $14$-dimensional adjoint representation of $G_2$, or the $248$-dimensional adjoint representation of $E_8$. After removing the common scalar character as in \S\ref{subsec:scalar-envC}, let $K_0$ be the field generated by the good characteristic polynomials of this normalized system. Under the residual-envelope hypothesis~\eqref{eq:envC} (\S\ref{subsec:scalar-envC}), the density and irreducibility conclusions of Theorem~\ref{thm:A} hold for each of these actions, including the assertion on residual one-parameter subgroups. Taking one normalized occurrence per place $u$ and writing $G$ for the split group in the indicated action and $R^\circ$ for the simultaneous normalized representation, we have
\[
R^\circ(G_F) = R^\circ(\Delta_F) = R^\circ(G_{F^{\mathrm{sol}}})
  = \prod_{\ell\in\mathcal L} \prod_{u\mid\ell} G(\mathcal O_u).
\]
The equality on $\Delta_F$ and $G_{F^{\mathrm{sol}}}$ already holds prior to scalar removal, and repeated normalized occurrences are identified via coefficient embeddings and equivalence.
\end{maintheorem}

The zero weight has multiplicity $2$ in the $14$-dimensional adjoint representation of $G_2$ and $8$ in the $248$-dimensional adjoint of $E_8$. Regularity rules out both, since the semisimple part of a labelled Sen operator lies in a toral Lie algebra of the monodromy image and cannot separate repeated weights~\cite[proof of Lemma~5.3.1]{BLGGT}. In the $7$-dimensional action $V_7$ of $G_2$, the zero weight has multiplicity $1$; when a $V_7$-system is regular and satisfies the inertia hypothesis, \S\ref{subsec:envelope} yields~\eqref{eq:envC} unconditionally, so stating Theorem~\ref{thm:C} under~\eqref{eq:envC} treats all three actions uniformly.

\subsection{Organization of the paper}\label{subsec:order}

We begin in \S\ref{sec:tori} by assembling the compatible-system results from~\cite{BLGGT,Hu}, removing scalars for Theorem~\ref{thm:C}, and proving the solvable restriction lemma (Lemma~\ref{lem:solvable-irred}). In \S\ref{sec:permutations}, we construct a semilinear intertwiner that places test permutations inside a single coset $W_S g$ of the actual Weyl group, and we use Pink's theorem to convert local torus prescriptions into global Frobenius tests.

The case-by-case recognition and initial full places occupy \S\S\ref{sec:half-spin}--\ref{sec:local-D4}: half-spin representations of $D_r$ ($r\ge 5$) in \S\ref{sec:half-spin}, minuscule actions of $E_6$ and $E_7$ in \S\ref{sec:exceptional}, the zero-weight actions of $G_2$ and $E_8$ in \S\ref{sec:zero-weight}, and $\Spin_8$ triality in \S\S\ref{sec:comparing-eights}--\ref{sec:local-D4}. From there, \S\ref{sec:density} propagates fullness to natural density one across all splitting types, drawing on the individual integral models constructed in \S\ref{sec:integral-models} (with endomorphism uniqueness verified in Appendix~\ref{app:uniqueness}). We deduce the simultaneous image formula~\eqref{eq:sim-image} in \S\ref{sec:simultaneous}, reconstruct the third eight-dimensional summand and its characteristic polynomial~\eqref{eq:recon} in \S\ref{sec:third-eight}, and conclude with open problems in \S\ref{sec:discussion}.

\section{The two tori and the residual groups}\label{sec:tori}

\subsection{Connected restriction}\label{subsec:connected}

Unless a ground field is specified, algebraic groups are over an algebraically closed field. For a connected reductive subgroup $H\subseteq\GL(V)$ with $S=H^{\mathrm{der}}$ and a maximal torus $T_H\subseteq H$, set $T_S = T_H\cap S$. The simultaneous conjugacy class of
\[
T_S \subseteq T_H \subseteq \GL(V)
\]
is the \emph{formal bi-character} of $H$ (recording weight lattices, multiplicities, and the restriction map $X^*(T_H)\to X^*(T_S)$); for disconnected $H$, apply this to $H^\circ$.

Suppose first that $\rho=(\rho_\lambda)$ is regular. Enlarging $E$ to a finite Galois field of definition via~\cite[Lemma~5.3.1(3)]{BLGGT}, we form the $\mathbb Q_\ell$-compatible system
\[
\widetilde\rho_\ell = \bigoplus_{\lambda\mid\ell} \operatorname{Res}_{E_\lambda/\mathbb Q_\ell} \rho_\lambda
\]
of dimension $n[E:\mathbb Q]$. Its characteristic polynomial at a good place $v$ is $\prod_{\sigma:E\hookrightarrow\overline{\mathbb Q}} {}^\sigma P_v(X)$, and extending scalars from $\mathbb Q_\ell$ to $\overline{\mathbb Q}_\ell$ recovers every original embedding of $\rho$. By~\cite[Theorem~2.4(i) and Remark~2.5]{Hu}, there exists a finite Galois extension $B/F$ such that the algebraic monodromy group of $\widetilde\rho_\ell|_{G_B}$ is connected for every $\ell$. Any finite collection of initial occurrences at a single rational prime therefore has connected joint algebraic monodromy over $B$.

Enlarging $E$ further repeats geometric summands (by semisimplicity, Chebotarev, and Brauer--Nesbitt). By~\cite[Theorem~2.7]{Hu}, the formal bi-character of $\rho_\lambda$ does not depend on $\lambda$, and passing to a finite extension of $F$ leaves $T_H$ and $T_S$ unchanged.

Any $1$-dimensional character obtained from a tensor-dual construction on $\rho$ (including after finite base change) is an algebraic Hecke character in Galois normalization: reductivity gives semisimplicity, good polynomials have coefficients in a number field, and~\cite[Theorem~1.1]{BH} together with class field theory (or local algebraicity of $1$-dimensional de Rham representations) applies. We evaluate such characters at geometric Frobenius.

We use two standard density facts:
\begin{enumerate}
\item In a connected algebraic monodromy group, every open subgroup of the compact image has finite index and is therefore Zariski dense. By Chebotarev, the conjugates of good Frobenius classes at places split completely in a fixed finite Galois extension are profinitely dense in its image, even after omitting finitely many places.
\item On a characteristic-zero compact image, a proper algebraic zero locus containing no connected component has Haar measure $0$ (by local analytic charts and induction on dimension for convergent power series). Passing to finite quotients and applying Chebotarev shows that its preimage has natural density $0$.
\end{enumerate}

\subsection{The projected envelope in the regular case}\label{subsec:envelope}

For a finite subgroup $\Gamma\subseteq\GL_n(\overline{\mathbb F}_\ell)$ with $\ell>n$, let $P=\Gamma^+$ be the subgroup generated by all elements of order $\ell$. Every nonidentity $\ell$-element $y\in\Gamma$ has order $\ell$ and yields a truncated exponential curve
\begin{equation}\label{eq:nori-curves}
y^t = \exp(t\log y), \qquad \log y = \sum_{j=1}^{n-1} \frac{(-1)^{j-1}}{j}(y-1)^j.
\end{equation}
Since $\exp$ also truncates before degree $n$, $y^t$ reproduces ordinary powers for $t\in\mathbb F_\ell$; all polynomial interpolations below run in fixed dimensions after excluding finitely many small $\ell$.

\begin{proposition}\label{prop:reg-env}
Let $\rho$ be regular with the inertia hypothesis, and set $\Gamma=\bar\rho_\lambda(G_B)$ on $V$. There exists a finite Galois extension $L/B$, independent of $\lambda$, such that for all sufficiently large $\ell$ and every coefficient choice above $\ell$, there is a connected reductive subgroup $H\subseteq\GL(V)$ satisfying
\begin{equation}\label{eq:env-reg}
\begin{aligned}
U = \bar\rho_\lambda(G_L) &\subset H, & D_0 = [U,U] &\subset S = H^{\mathrm{der}}, \\
\End_U(V) &= \End_H(V), & \End_{D_0}(V) &= \End_S(V),
\end{aligned}
\end{equation}
where $S = \langle y^t : y\in\Gamma,\ \ord(y)=\ell\rangle_{\mathrm{alg}}$ has the same formal bi-character as in characteristic zero. Moreover, the occurrence envelopes arise as geometric projections of a single rational envelope.
\end{proposition}

\begin{proof}
Restricting the semisimplification over $F$ to the normal subgroup $G_B$ remains semisimple, so $\Gamma$ coincides with the semisimplified reduction over $B$. For all sufficiently large $\ell$, every local field above $\ell$ is unramified. Under the convention of~\cite{BLGGT}, the cyclotomic character $\chi_{\mathrm{cyc}}$ has Hodge--Tate weight $-1$. Pick an integer $N\ge\max(0,\max h)$ over all labelled Hodge--Tate weights $h$, and twist by $\chi_{\mathrm{cyc}}^N$. The shifted weights satisfy $h-N\le 0$, so the opposite Fontaine--Laffaille weights of~\cite{Hu} lie in the range
\[
0 \le N - h \le \ell - 2
\]
for all large $\ell$. The Fontaine--Laffaille bound~\cite[\S 4.1, (41)--(42)]{Hu} relies only on crystallinity, unramifiedness, and fixed Hodge--Tate weights, so it bounds the tame inertia digits uniformly. Away from $\ell$, passing to the fixed inertia extension $F'$ sends bad-place inertia into a normal $\ell$-group, which vanishes on local semisimplification, while all other places away from $\ell$ are unramified. Thus~\cite[\S 3.4]{Hu} applies to the rational system $\widetilde\rho_\ell$ over $B$, and~\cite[Theorem~3.1, Theorem~2.11(i)--(vi), \S 3.3.1, Proposition~3.9, Theorem~3.12(i)--(iii)]{Hu} yields~\eqref{eq:env-reg} for the rational system.

Now fix $\mathcal O_{E_\lambda}$-lattices before taking restriction of scalars. When $\ell$ is large, $\mathcal O_{E_\lambda}$ is unramified and splits geometrically over $\overline{\mathbb F}_\ell$ as a product indexed by the residue embeddings, and semisimplification commutes with direct sums. By the commutant assertion for the rational envelope $\widetilde H$, the projectors onto the individual occurrences commute with $\widetilde H$:
\[
\operatorname{pr}_i \in \End_{\widetilde U}(\widetilde V) = \End_{\widetilde H}(\widetilde V).
\]
Comparing subrepresentations therefore transfers the formal bi-character to each projection and maps derived groups onto derived groups.

Next, take any element $y\in\Gamma$ of order $\ell$. Lift $y$ to an element $\tilde y$ of the finite rational image, and let $m$ be the prime-to-$\ell$ part of $\ord(\tilde y)$. Choosing an integer $e$ with $e\equiv 1\pmod{\ell}$ and $e\equiv 0\pmod{m}$, the power $\tilde y^e$ has $\ell$-power order and projects to $y$. Because the fixed rational dimension $n[E:\mathbb Q]$ is smaller than $\ell$, any nontrivial $\ell$-element in the rational image has order exactly $\ell$. Since projection commutes with the truncated series~\eqref{eq:nori-curves}, the projected derived group $S$ equals the group generated by the curves $y^t$. Simultaneous one-parameter subgroups with a single parameter $t$ are therefore available across all occurrences. Finally, once $\ell > [L:B]$, every order-$\ell$ element of $\Gamma$ lies in $U$, and the same comparison for $B/F$ identifies the curve groups over $F$ and $B$.
\end{proof}

\subsection{Scalar removal and the extra hypothesis in \texorpdfstring{Theorem~\ref{thm:C}}{Theorem C}}\label{subsec:scalar-envC}

Let $G\subseteq\GL(V)$ be one of the three reference groups of Theorem~\ref{thm:C} ($G_2$ on $V_7$ or $\mathfrak g_2$, or $E_8$ on $\mathfrak e_8$). Because $Z(G)=1$ and $\operatorname{Out}(G)=1$, Schur's lemma yields $N_{\GL(V)}(G) = G\times\mathbb G_m$. Let $\lambda_0 : G_F\to\overline{\mathbb Q}_{\ell_0}^\times$ be the resulting scalar character at the starting member: the Lie bracket in $\Hom(\bigwedge^2 V,V)$ (or the octonion cross product on $V_7$) spans a $G_F$-stable line with character $\lambda_0^{-1}$. Since \S\ref{subsec:connected} handles $1$-dimensional characters without regularity, twisting $\rho$ by the inverse of the compatible character attached to $\lambda_0$ (enlarging $E$ and the inertia extension if needed) gives a weakly compatible system with starting Zariski closure $G$. This twist preserves invariant subspaces, leaves $\Delta_F$ and $G_{F^{\mathrm{sol}}}$ unchanged, and preserves~\eqref{eq:nori-curves} since $\bar\lambda_0$ has prime-to-$\ell$ order.

Let $K_0\subset\mathbb C$ be the field generated over $\mathbb Q$ by the coefficients of all normalized good polynomials $P_v(X)$ on $F$ (even when $\tr = 0$).

\begin{proposition}\label{prop:envC-ambient}
For the scalar-normalized system of Theorem~\ref{thm:C}:
\begin{enumerate}
\item Every normalized good polynomial satisfies $P_v(1)=0$. Moreover, $K_0$ is unchanged upon omitting finitely many places or restricting to places split completely in any fixed finite Galois extension $L/F$.
\item There exists a rational compatible system of dimension $n!\,n[K_0:\mathbb Q]$ whose good polynomial is the $n!$th power of $\prod_{\tau:K_0\hookrightarrow\overline{\mathbb Q}}{}^\tau P_v(X)$, capturing every geometric occurrence.
\item At every coefficient choice, the characteristic-zero full torus action is independent of $\lambda$, and the connected algebraic monodromy group is semisimple (so $T_H=T_S$).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) At the starting place, the presence of the zero weight implies $P_v(1)=0$ for every good place $v$ away from the starting residue characteristic. Given any other coefficient characteristic, good places away from both characteristics are dense by Chebotarev, so $P_v(1)=0$ holds at every good place and also restores any finitely many omitted polynomials.

To see that omitting finitely many places does not shrink $K_0$, compare two embeddings of $K_0$ that agree on the remaining good coefficients at an auxiliary prime distinct from the omitted places. Density of the remaining Frobenius classes and semisimplicity force the two representations to be isomorphic, so the omitted coefficients agree as well.

Now restrict to places split completely in $L/F$, omitting the starting residue characteristic. Embed at the starting characteristic and let $\rho'$ be a Galois conjugate that agrees with the starting representation $\rho_0$ on these split tests. By density, $\rho'$ and $\rho_0$ are isomorphic on $G_L$, where the action is irreducible. Hence there is a character $\chi : \Gal(L/F)\to\overline{\mathbb Q}_{\ell_0}^\times$ such that
\[
\rho' \simeq \rho_0 \otimes \chi \qquad \text{on } G_F.
\]
If $\chi(g_0)\ne 1$ on some coset $g_0 G_L$, then $P_v(1)=0$ for $\rho'$ on that coset forces $\rho_0$ to have the constant eigenvalue $\chi(g_0)^{-1}\ne 1$ on a dense subset of $G$, impossible at $1\in G$. Hence $\chi=1$, and the split tests generate $K_0$.

(2) Let $u\mid\ell$ be a place of $K_0$ and put $k=(K_0)_u$. By continuity, every $P_v(X)$ belongs to $k[X]$. Over $\bar k$, the matrices of a semisimple occurrence span a product of matrix algebras
\[
A_{\bar k} = \prod_j M_{a_j}(\bar k),
\]
on which the trace pairing is nondegenerate since all multiplicities are positive in characteristic $0$. Picking a basis of $A_{\bar k}$ from the group image, traces of two- and three-fold products recover the structure constants over $k$, so the group embeds continuously into a $k$-form $\prod_j M_{c_j}(D_j)$ where $b_j\le n$ is the division index of $D_j$ over its center $Z_j$ and $c_j = a_j/b_j$. A simple $M_{c_j}(D_j)$-module contributes $b_j$ copies of each geometric simple summand, and character invariance equalizes multiplicities over the embeddings of $Z_j/k$. Since $b_j\mid n!$, multiplying by $n!$ realizes the occurrence over $k$, and summing $\operatorname{Res}_{k/\mathbb Q_\ell}$ over $u\mid\ell$ yields the required rational compatible system.

(3) The independence of the full torus action follows either from~\cite[Theorems~2.4(ii) and~2.7]{Hu} applied to this rational system, or directly from the unordered spectra as follows. Pass to a common connected restriction via~\cite[Theorem~2.4(i)]{Hu}, where split good Frobenius classes are dense. For each fixed degree $d$, the polynomial identities satisfied by the coefficient tuples of these good polynomials form the kernel of an evaluation map on algebraic tuples, cut out by finitely many linear equations over $\mathbb Q$. Because this linear system commutes with field automorphisms, coefficient conjugation preserves the preimage of a diagonal torus under the symmetric quotient
\[
\mathbb G_m^n \longrightarrow \mathbb G_m^n / S_n,
\]
which is defined by monomial equations. Its irreducible components correspond to the weight orderings, so the full torus action is independent of $\lambda$.

To prove semisimplicity, let $W$ be an irreducible block on the common connected restriction and transfer its determinant $\det_W$ to the starting choice. On every good class, $\det_W$ is a root of the characteristic polynomial of $\bigwedge^{\dim W} \rho$:
\[
\det\Big(\det_W(g)\cdot I - \bigwedge^{\dim W} \rho(g)\Big) = 0.
\]
By density this identity holds on the entire connected joint monodromy group. Because the derived group maps onto $G$ and acts trivially on the $1$-dimensional character $\det_W$, the joint image splits as a product of $G$ and the image of $\det_W$. Evaluating the identity at $1\in G$ forces $\det_W$ to be a root of $(X-1)^{\binom{n}{\dim W}}$, so $\det_W = 1$. The connected center therefore acts trivially on every irreducible block and must be trivial, so $T_H=T_S$.
\end{proof}

\medskip
\noindent\textbf{Envelope hypothesis for Theorem~\ref{thm:C} only.} Keeping Proposition~\ref{prop:envC-ambient}, we assume on the projections of the fixed rational ambient system that for a single finite Galois extension $L/F$ containing a connectedness field, every sufficiently large $\ell$, and every coefficient choice, writing $\Gamma=\bar\rho_\lambda(G_F)$ after normalization, there is a connected reductive subgroup $H\subseteq\GL(V)$ sharing the characteristic-zero full and derived torus actions and satisfying
\begin{equation}\label{eq:envC}
\begin{gathered}
U = \bar\rho_\lambda(G_L) \subset H, \qquad
D_0 = [U,U] \subset S = H^{\mathrm{der}}, \\
\End_{D_0}(V) = \End_S(V), \qquad
S = \langle y^t : y\in\Gamma,\ \ord(y)=\ell \rangle_{\mathrm{alg}},
\end{gathered}
\end{equation}
with $t$ ranging over $\overline{\mathbb F}_\ell$. By Proposition~\ref{prop:envC-ambient}(3), $H=S$. Comparing with~\cite[Theorems~2.7, 2.11, 3.1, 3.12, Proposition~3.9]{Hu}, repeated weights affect neither the tame inertia bound after a fixed twist nor triviality of bad inertia on local semisimplifications; we keep~\eqref{eq:envC} explicit and never use distinctness of zero-weight lines or of $D_0$-summands here.

\subsection{Blocks and scalar centers in the regular cases}\label{subsec:blocks}

\begin{lemma}\label{lem:scalar-center}
In the regular cases of Theorems~\ref{thm:A} and~\ref{thm:B}, let $H,S$ be the connected monodromy group over $B$ and its derived group in characteristic $0$, or the envelope groups of~\eqref{eq:env-reg} in characteristic $\ell$. Then the simple $S$-summands of $V$ are pairwise inequivalent and individually $H$-stable (and, in characteristic $\ell$, coincide with the simple $P$- and $D_0$-summands and are individually $U$-stable); moreover $H = S\cdot Z_H^\circ$ with $Z_H^\circ$ acting by scalars on $V$.
\end{lemma}

\begin{proof}
At the starting choice, every weight of $T_S$ has multiplicity $1$. By invariance of the formal bi-character, all weights of $T_S$ remain distinct at every occurrence. Let $\bar\chi \in X^*(T_H)_{\mathbb Q}$ be the mean of the $T_H$-weights on $V$. At the starting choice, $Z_H^\circ$ acts by scalars and $\det|_S=1$, so the centered weights $\chi - \bar\chi$ span a lattice mapping isomorphically onto $X^*(T_S)_{\mathbb Q}$:
\[
\spn_{\mathbb Q}\{\chi - \bar\chi : \chi\in\Omega(T_H)\} \xrightarrow{\;\sim\;} X^*(T_S)_{\mathbb Q}.
\]
Because formal bi-character invariance preserves the restriction map $X^*(T_H)\to X^*(T_S)$, this isomorphism holds at every occurrence.

In characteristic $0$, distinct $T_S$-weights force the simple $S$-summands of $V$ to be pairwise inequivalent and hence individually $H$-stable. In characteristic $\ell$, both $U$ and $D_0$ are normal in $\Gamma$, so $V|_{D_0}$ is semisimple. Since the $T_S$-weight spaces are $1$-dimensional, the ring $\End_S(V)$ is commutative. By~\eqref{eq:env-reg}, we have $\End_{D_0}(V)=\End_S(V)$, so the simple $D_0$-summands are pairwise inequivalent and their projectors commute with $S$. Because $D_0\subset S$, each simple $D_0$-summand is also $S$-simple. Connectedness of $H$ fixes every primitive idempotent of $\End_S(V)$, so each summand is stable under $H$ and hence under $U$. By polynomial interpolation on the curves~\eqref{eq:nori-curves}, $P$-stability and $S$-stability agree on subspaces and endomorphisms, so the simple $P$-summands coincide with the simple $S$-summands.

Finally, on any simple $S$-summand $W$, we have $\det_W|_S = 1$. The centered weights on $W$ therefore sum to $0$, and $Z_H^\circ$ acts on $W$ through the restriction of the common mean $\bar\chi$:
\[
\chi_W|_{Z_H^\circ} = \bar\chi|_{Z_H^\circ} \qquad \text{in } X^*(Z_H^\circ)_{\mathbb Q}.
\]
Since $Z_H^\circ$ is a torus, its character lattice $X^*(Z_H^\circ)$ is torsion-free. The central characters on all summands are thus equal, which proves $H = S\cdot Z_H^\circ$ with $Z_H^\circ$ acting by scalars on $V$.
\end{proof}

\subsection{A restriction lemma}\label{subsec:restriction-lemma}

\begin{lemma}\label{lem:solvable-irred}
Let $P\subseteq\GL_m(\overline{\mathbb F}_\ell)$ be a finite group generated by elements of order $\ell$ acting irreducibly with $\ell > m^2$. Then every normal subgroup $I\trianglelefteq P$ with solvable quotient $P/I$ acts irreducibly.
\end{lemma}

\begin{proof}
Because $P$ acts irreducibly and $I\trianglelefteq P$ is normal, Clifford's theorem shows that $P$ permutes the $I$-isotypic components of $V$ transitively. There are at most $m < \ell$ such components, so every generator of $P$ of order $\ell$ must fix each component. Since $P$ is generated by elements of order $\ell$, there is only one $I$-isotypic component, and we obtain a tensor factorization
\[
V \simeq T \otimes Y,
\]
where $T$ is a simple $I$-module and $Y$ carries an irreducible projective representation of $P/I$.

Put $b=\dim Y$ and assume for contradiction that $b > 1$. Then the projective image $Q\subseteq \operatorname{PGL}(Y)$ of $P/I$ is nontrivial and solvable. Choose a minimal normal subgroup $A\trianglelefteq Q$; since $Q$ is solvable, $A$ is elementary abelian of prime exponent $p$.

If $p=\ell$, each element $a\in A$ admits a unique unipotent lift $\tilde a\in\GL(Y)$ of order dividing $\ell$. The commutator $[\tilde a_1,\tilde a_2]$ is a scalar matrix of $\ell$-power order in characteristic $\ell$, so $[\tilde a_1,\tilde a_2]=1$. Hence the unipotent lifts form a commuting $\ell$-group and share a nonzero fixed subspace $Y_0\subsetneq Y$. Because $A\trianglelefteq Q$ and unipotent lifts are unique, all lifts of elements of $Q$ preserve $Y_0$, contradicting irreducibility of $Y$.

If instead $p\ne\ell$, then the conjugation action of $A$ on $\End(Y)$ is faithful and diagonalizable, splitting into at most $b^2 \le m^2 < \ell$ distinct characters:
\[
\End(Y) = \bigoplus_{\psi\in\widehat A} \End(Y)_\psi.
\]
Every order-$\ell$ generator of $P$ permutes these eigenspaces and must therefore fix each character $\psi$. Since the kernels of the occurring characters intersect trivially in $A$, every order-$\ell$ generator commutes with $A$, so $A\subseteq Z(Q)$. Now take a nontrivial $a\in A$ with lift $\tilde a\in\GL(Y)$ and any order-$\ell$ generator $x\in P$ with lift $\tilde x\in\GL(Y)$. Their commutator $\tilde x\tilde a\tilde x^{-1}\tilde a^{-1}$ is a scalar matrix whose $\ell$th power is $1$, so it equals $1$. Thus $\tilde a$ commutes with all lifts of $P$, and Schur's lemma forces $\tilde a$ to be scalar, contradicting $a\ne 1$ in $Q$. Therefore $b=1$.
\end{proof}

In $\bar\rho_\lambda(G_F)$, the image of $G_{F^{(\ell')}}$ equals $P$ for large $\ell$ (prime-to-$\ell$ quotients kill $P$, and $P$ contains a Sylow $\ell$-subgroup by the fixed-dimension order bound), and the image of $G_{M_\ell(F)}$ is normal in $P$ with solvable quotient. Once $S$ is irreducible, Lemma~\ref{lem:solvable-irred} gives irreducibility of $P$ and of $G_{M_\ell(F)}$, while semisimplicity and the commutant equality in~\eqref{eq:env-reg} or~\eqref{eq:envC} give irreducibility of $D_0$. In characteristic $0$, irreducibility of $S$ gives strong irreducibility since open subgroups share the same identity component.

\section{Comparing permutations at a coefficient place}\label{sec:permutations}

\subsection{Fields of normalized good polynomials}\label{subsec:norm-fields}

Coefficient-field root permutations use arithmetic Frobenius, so reduction at a place of size $q$ acts by $x\mapsto x^q$. This convention concerns polynomial factorization only and does not affect our use of geometric Frobenius.

\begin{proposition}\label{prop:fields-K-K0}
Let $K$ be the field of normalized good polynomials (\S\ref{subsec:conventions}) in Theorems~\ref{thm:A} and~\ref{thm:B}.
\begin{enumerate}
\item Omitting finitely many places, restricting to places split completely in $L/B$, and imposing finitely many generic open spectral conditions do not change $K$. At every element with $\tr\ne 0$, the coefficients of $P^*$ lie in the completion of $K$ (and in its residue field on $U$).
\item In Theorem~\ref{thm:A}, let $R$ be the reference root set in the common rational weight space and define
\begin{equation}\label{eq:adj-trace}
A_v = \rank(R) + \sum_{\alpha\in R} t_v(\alpha),
\qquad K_0 = \mathbb Q(A_v : v\text{ generic on } B),
\end{equation}
with $t_v$ evaluated on centered weight differences. Then $A_v\in K$ (\S\S\ref{sec:half-spin}--\ref{sec:exceptional}), $K_0\subseteq K$ is unaffected by finite omissions or complete-splitting restrictions, all extensions of a fixed embedding of $K_0$ to $K$ share $R$ up to isometry, and two extensions coincide on $K$ if and only if their centered weight lists match.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Take two coefficient embeddings that agree on the restricted data, and compare them at an auxiliary prime away from all omitted places. For the resulting representations $r$ and $s$, the homogeneous identities
\begin{equation}\label{eq:norm-identities}
a_i(r)(\tr s)^i = a_i(s)(\tr r)^i \qquad (1\le i\le n)
\end{equation}
hold on those restricted good classes. By the density property in \S\ref{subsec:connected}, they hold on the entire connected joint monodromy group. Evaluating~\eqref{eq:norm-identities} at all good places restores the omitted polynomials and proves that $K$ does not shrink. Continuity places the coefficients of $P^*$ inside the completion of $K$ whenever $\tr\ne 0$. On $U$ at a class with nonzero residual trace, we choose a good Frobenius prime in characteristic $0$ with unit trace that realizes this finite conjugacy class, and reduce modulo $\ell$.

(2) On a characteristic-zero torus, both $A_v$ and the elementary symmetric functions of $\{t_v(\alpha)\}_{\alpha\in R}$ are Weyl-invariant Laurent polynomials that factor through the quotient by scalars. By Chevalley's restriction theorem, they extend to regular class functions, so the comparison argument used for~\eqref{eq:norm-identities} applies equally to~\eqref{eq:adj-trace} and shows that $K_0\subseteq K$ is unaffected by finite omissions or complete-splitting restrictions.

Now fix an embedding of $K_0$ and compare all its extensions to $K$ on the joint derived torus $T_S$. Equality of $A_v$ and linear independence of characters identify the root sets $R$, and each root set spans its centered weight space. Because the Weyl group $W(R)$ acts irreducibly on the ambient space, the symmetric tensor $\sum_{\alpha\in R}\alpha\alpha^t$ is a scalar multiple of the identity:
\[
\sum_{\alpha\in R} \alpha\alpha^t = c_R \cdot I \qquad (c_R > 0).
\]
Every root has squared length $2$, so the identification of root sets is an isometry, and the root polynomial $\prod_{\alpha\in R}(X-t_v(\alpha))$ lies in $K_0[X]$.

If two extensions have the same centered weight list, then Lemma~\ref{lem:scalar-center} and~\eqref{eq:norm-identities} give equal normalized polynomials, so the extensions agree on $K$. Conversely, suppose two generic normalized polynomials coincide. Then one of the finitely many bijections between the two weight sets holds identically on the connected torus. Dividing by a matched pair of weights equates all pairwise weight differences:
\[
\omega_i - \omega_1 = \omega'_i - \omega'_1 \qquad (1\le i\le n).
\]
Hence the two centered weight lists differ by a constant shift, and taking the average over all $i$ forces that shift to be $0$.
\end{proof}

\subsection{A single semilinear comparison}\label{subsec:semilinear}

\begin{lemma}\label{lem:semilinear}
Let $r$ be an initial representation on $G_B$ in characteristic $0$ (with $\sigma$ a coefficient automorphism over the completion of $K$), or on $U$ in~\eqref{eq:env-reg} in characteristic $\ell > n(n-1)$ (with $\sigma$ the Frobenius power of the residue field of $K$), and put $s={}^\sigma r$. Then $s\simeq r\otimes c$ for a scalar character $c$ (trivial on $P$ in characteristic $\ell$), giving an invertible $\sigma$-semilinear map $A$ centralizing the test image projectively and normalizing $S$. In Theorem~\ref{thm:C}, the same holds over $K_0$ on $G_F$ and on the finite residual image with $c=1$.
\end{lemma}

\begin{proof}
First consider characteristic $0$. Let $\mathcal G$ be the connected joint algebraic monodromy group of $r$ and $s$ on $G_B$. By~\eqref{eq:norm-identities}, the rational function $c := \tr s / \tr r$ on $\mathcal G$ satisfies
\[
c^n = \frac{\det s}{\det r},
\]
so both $c$ and $c^{-1}$ are integral over the coordinate ring of $\mathcal G$. Because $\mathcal G$ is smooth and hence normal, $c$ is a regular nowhere-vanishing function on $\mathcal G$. On $\mathcal G\times\mathcal G$, the ratio $c(xy)/(c(x)c(y))$ is a regular function whose $n$th power is $1$ and whose value at $(1,1)$ is $1$. Connectedness forces $c(xy)=c(x)c(y)$, so $c$ is an algebraic character and $s\simeq r\otimes c$ by Brauer--Nesbitt.

Next consider characteristic $\ell$. On $U$, the normalized polynomial agreement implies
\begin{equation}\label{eq:res-norm}
(\tr s(g))^n \det r(g) = (\tr r(g))^n \det s(g),
\end{equation}
which also holds trivially whenever $\tr r(g) = \tr s(g) = 0$. Fix any $g\in U$ and order-$\ell$ elements $y_1,\dots,y_a\in P$, and substitute the word $r(g)r(y_1)^{t_1}\cdots r(y_a)^{t_a}$ together with its $\sigma$-conjugate (using the same parameters $t_1,\dots,t_a$) into~\eqref{eq:res-norm}. The determinants are constant in $t_1,\dots,t_a$, and each trace has degree at most $n-1$ in each variable $t_j$. Since $\ell > n(n-1)$, equation~\eqref{eq:res-norm} holds as an identity in the polynomial ring $\overline{\mathbb F}_\ell[t_1,\dots,t_a]$. Inside a polynomial ring, two polynomials whose $n$th powers are proportional either both vanish or are scalar multiples of each other. Taking $g=1$ and evaluating at $t_1=\dots=t_a=0$ gives $n$ for both traces, so $\tr s = \tr r$ on $P$. Since $\ell > n$, Newton's identities and Brauer--Nesbitt yield $s|_P \simeq r|_P$.

Choose bases in which $s|_P = r|_P$. Fix $g\in U$. By Lemma~\ref{lem:scalar-center}, the simple $P$-blocks are pairwise inequivalent, so $r(P)$ spans the full product of their matrix algebras. Since $r(g)$ is invertible on every block, there exists $x_0\in P$ with $\tr(r(g)r(x_0))\ne 0$. Applying the same polynomial interpolation starting from $gx_0$ along words representing $x_0^{-1}x$ produces a constant $c_g\in\overline{\mathbb F}_\ell^\times$, independent of $x$, such that
\[
\tr(s(g)r(x)) = c_g \tr(r(g)r(x)) \qquad (x\in P).
\]
Because the trace pairing is nondegenerate on each block matrix algebra, we obtain $s(g)=c_g r(g)$, and $g\mapsto c_g$ is a scalar character trivial on $P$.

In both characteristics, the intertwiner between $r$ and $s={}^\sigma r$ defines an invertible $\sigma$-semilinear map $A$ that centralizes the image projectively:
\[
A \circ r(g) \circ A^{-1} = c(g) r(g).
\]
In characteristic $0$, adjoining scalars and passing to derived subgroups shows that $A$ normalizes $S$. In characteristic $\ell$, $A$ preserves order-$\ell$ elements of $\Gamma$ and commutes with the truncated series~\eqref{eq:nori-curves}, so $A$ normalizes $S$ there as well. In Theorem~\ref{thm:C}, full normalized polynomials over $K_0$ replace~\eqref{eq:norm-identities}--\eqref{eq:res-norm}, and Brauer--Nesbitt on $G_F$ (with Chebotarev on the finite residual image) directly yields $A$ centralizing the image with $c=1$.
\end{proof}

\subsection{A coset of the actual Weyl group}\label{subsec:coset}

A \emph{test} means a good Frobenius class over $B$ split completely in $L$ (or over $F$ split in $L$ in Theorem~\ref{thm:C}). In characteristic $0$ we fix a lift of local arithmetic Frobenius on the finite unramified test fields; in characteristic $\ell$ we take the matching residue power. Away from the residue characteristics of the finitely many tests and primes where a required difference, denominator, or trace vanishes, the two permutation actions match.

\begin{proposition}\label{prop:weyl-coset}
At generic tests where distinct weights take distinct values (so no root of $S$ evaluates to $1$), all resulting weight-space permutations belong to a single coset $W_S g$ of the actual Weyl group $W_S$, where $g$ normalizes the root system of $S$. If one test induces the identity permutation, then all test permutations lie in $W_S$.
\end{proposition}

\begin{proof}
Since $\Lie(S)\subseteq\End(V)$, every root of $S$ is a difference of two distinct weights of $V$. At a generic test $v$, distinct weights take distinct values, so no root evaluates to $1$ and the connected centralizer in $S$ of the semisimple part is a maximal torus $T_v\subset S$. By Lemma~\ref{lem:scalar-center} (or~\eqref{eq:envC} in Theorem~\ref{thm:C}), the image of the test in $H$ is a scalar multiple of an element of $S$.

Fix one maximal torus $T_0\subset S$. For each generic test $v$, choose $h_v\in S$ with $h_v T_v h_v^{-1} = T_0$, and set
\[
A_v = h_v A h_v^{-1},
\]
where $A$ is the $\sigma$-semilinear map of Lemma~\ref{lem:semilinear}. Because $A$ centralizes the test image projectively and normalizes $S$, the map $A_v$ normalizes $T_0$. In a weight basis for $T_0$, coefficient conjugation $\sigma$ preserves the split diagonal torus $T_0$, which is cut out by monomial equations. Writing $A_v = B_v \circ \sigma$ splits off a linear normalizer $B_v$ of $T_0$, which induces a lattice automorphism $w_v\in\Aut(X^*(T_0))$. Because $A$ fixes each trace-normalized test matrix semilinearly (or fixes the matrix itself in Theorem~\ref{thm:C}), the permutation of weight spaces induced by $w_v$ coincides with the $\sigma$-permutation of the trace-normalized eigenvalues (or of the nonzero weights in Theorem~\ref{thm:C}).

Now compare any two generic tests $v$ and $v'$. The ratio
\[
A_v A_{v'}^{-1} = h_v A h_v^{-1} h_{v'} A^{-1} h_{v'}^{-1} = h_v \big(A h_v^{-1} h_{v'} A^{-1}\big) h_{v'}^{-1}
\]
is linear, lies in $S$ because $A$ normalizes $S$, and normalizes $T_0$. Its induced permutation therefore lies in the actual Weyl group $W_S$, so all test permutations $w_v$ belong to a single coset $W_S g$. If one test gives the identity permutation, then $g\in W_S$. The same argument passes to any common quotient of the permutation action.
\end{proof}

\subsection{From a full member to local prescriptions}\label{subsec:local-prescriptions}

\begin{lemma}\label{lem:local-open}
At any characteristic-zero occurrence with the stated full derived action and induced place $u$ of $K_0$, the projective image of $G_L$ is open in $G_{\mathrm{ad}}(k)$ for a $k$-form of the simple adjoint group over $k=(K_0)_u$. Consequently, any finite collection of generic open conditions realized on a maximal $k$-torus $T\subset G_{\mathrm{ad}}$ (together with simultaneous independent prescriptions at finitely many distinct rational residue characteristics) is realized by an actual good test split completely in $L$.
\end{lemma}

\begin{proof}
Because the geometric center acts by scalars, the projective image of $G_L$ has Zariski closure equal to the simple adjoint group. In Theorem~\ref{thm:A}, traces on the simple derived Lie algebra generate $k=(K_0)_u$ by~\eqref{eq:adj-trace}, generic split density, and continuity; the corresponding verification for Theorems~\ref{thm:B} and~\ref{thm:C} is given in \S\S\ref{sec:zero-weight}--\ref{sec:comparing-eights}. Passing to a finite splitting extension, Pink's theorem~\cite[Proposition~0.6(a) and Theorem~0.7]{Pi} (with no inseparable isogenies in characteristic $0$) implies that this compact projective image is open in $G_{\mathrm{ad}}(k)$.

Let $T\subset G_{\mathrm{ad}}$ be a maximal $k$-torus. Since $\Lie(T)(k)$ is Zariski dense in $\Lie(T)$ after scalar extension, we can pick $X\in\Lie(T)(k)$ avoiding the finitely many proper linear equations among weights and weight differences. For sufficiently small $t\in k^\times$, the exponential $\exp(tX)$ lands in the open projective image in $G_{\mathrm{ad}}(k)$:
\[
t \longmapsto \exp(tX) \in \im_{\mathrm{ad}}(G_L) \cap T(k).
\]
Over a finite splitting extension, we compute in the simply connected Lie model; the central isogeny has isomorphic differential, and the linear representation differs only by a scalar that cancels in all ratios. On a sufficiently small neighborhood of $0$, the exponential map is injective, preserves monomial relations, and keeps nonzero denominators nonzero. Thus torus-neighborhood density realizes any finite list of generic open conditions simultaneously without lifting rationally across the central isogeny.

By Hensel's lemma, after factoring out any forced power of $X-1$ for repeated eigenvalue $1$, the simple roots of the test polynomial vary analytically inside disjoint small balls over a finite Galois splitting extension chosen equivariantly. All numerical conditions, root permutations, and prescribed inertia actions therefore persist on an open neighborhood in the local image. Passing to conjugacy saturations and applying Chebotarev yields a good test split completely in $L$.

Finally, let $p_1,\dots,p_s$ be distinct rational residue characteristics, and choose an open pro-$p_j$ subgroup $U_{p_j}$ inside the $p_j$-th local image for each $j$. Intersecting the compact joint image with the product $\prod_{j=1}^s U_{p_j}$ gives a finite-index subgroup with open projections onto each factor. Because pro-$p_j$ groups at distinct primes share no nontrivial finite quotient, induction and Goursat's lemma show that this intersection equals the full product $\prod_{j=1}^s U_{p_j}$. This supplies the required joint openness near the identity.
\end{proof}

\section{Half-spin actions and orthogonal local models}\label{sec:half-spin}

\subsection{The demicube and its axes}\label{subsec:demicube}

Fix an orthonormal basis $e_1,\dots,e_r$ with $r\ge 5$. Choosing a parity, the centered half-spin weights and reference roots are
\begin{equation}\label{eq:halfspin-weights}
\begin{aligned}
\Omega &= \{(\pm e_1 \pm \cdots \pm e_r)/2 : \text{even number of minus signs}\}, \\
R &= \{\pm e_i \pm e_j : 1\le i < j\le r\}
\end{aligned}
\end{equation}
(see~\cite[Lectures~19--20]{FH}). Any nonzero difference $\omega-\omega'$ ($\omega,\omega'\in\Omega$) has entries $\pm 1$ on an even support of size $j$: each oriented difference occurs $2^{r-j-1}$ times for $j<r$ (one parity constraint on the complement) and once for $j=r$. Hence the most frequent nontrivial eigenvalue ratios recover $R$ on a generic spectrum.

\begin{lemma}\label{lem:demicube}
For $r\ge 5$, let $\mathcal G(\Omega)$ be the graph on $\Omega$ with edges $\{\omega,\omega'\}$ whenever $\omega-\omega'\in R$. Then $\Aut(\mathcal G(\Omega)) = W(D_r)$ (even signed permutations), the norm-$1$ vectors in the dual root lattice $Q(R)^\vee$ are $\{\pm e_i\}_{i=1}^r$, every isometry of $R$ permutes the $r$ unoriented axes $\{\pm e_i\}$, and $[K:K_0]\le 2$.
\end{lemma}

\begin{proof}
Identify $\Omega$ with the collection of even-cardinality subsets of $\{1,\dots,r\}$ by recording the coordinates with a minus sign. Under this bijection, two subsets $S,S'$ are adjacent in $\mathcal G(\Omega)$ if and only if $|S\triangle S'|=2$. Even sign changes act transitively on $\Omega$, so we may fix the base vertex $\emptyset$. Its neighborhood in $\mathcal G(\Omega)$ consists of all $2$-element subsets of $\{1,\dots,r\}$, with two pairs adjacent when they share an index; this is the line graph $L(K_r)$. Every pairwise intersecting family of edges of $K_r$ is either a star or a triangle. For $r\ge 5$, the stars have size $r-1\ge 4 > 3$, so the maximal cliques of size $r-1$ in $L(K_r)$ are precisely the stars. This recovers the $r$ letters uniquely. For any vertex $S\in\Omega$, its graph distance to $\emptyset$ determines $|S|$, and its distances to the pairs $\{i,j\}$ determine $|S\cap\{i,j\}|$ for all $i<j$. Summing $|S\cap\{i,j\}|$ over all pairs containing a fixed letter recovers membership in $S$, so the stabilizer of $\emptyset$ is $S_r$ and $\Aut(\mathcal G(\Omega))=W(D_r)$.

Now impose the finite open torus conditions that $\tr\ne 0$, all eigenvalues are distinct, no extra equalities occur among pairwise eigenvalue ratios, and no extra relations $uv=w$ or $uv=1$ hold among root values. Equivalently, we maximize the number of distinct ratios and minimize these algebraic relations. On such a spectrum, the root values determine the inner product on $R$ completely for distinct $\alpha,\beta\in R$:
\[
\langle\alpha,\beta\rangle = \begin{cases}
-2 & \text{if } uv = 1,\\
1  & \text{if } u/v \in R,\\
-1 & \text{if } uv \in R,\\
0  & \text{otherwise,}
\end{cases}
\]
where $u=t_v(\alpha)$ and $v=t_v(\beta)$. The root lattice is $Q(R) = \{x\in\mathbb Z^r : \sum_{i=1}^r x_i \in 2\mathbb Z\}$, so its dual lattice is
\[
Q(R)^\vee = \mathbb Z^r \cup \Big(\frac{1}{2}+\mathbb Z\Big)^r.
\]
Every vector in $(\frac{1}{2}+\mathbb Z)^r$ has squared norm at least $r/4 > 1$ because $r\ge 5$. The norm-$1$ vectors in $Q(R)^\vee$ are therefore precisely $\{\pm e_i\}_{i=1}^r$, so every isometry in $\Aut(R)$ permutes the $r$ unoriented axes $\{\pm e_i\}$. Taking differences identifies $\Aut(\mathcal G(\Omega))$ with this axis action.

By Proposition~\ref{prop:fields-K-K0}(2), any two realizations above a single embedding of $K_0$ share the same root system $R$. Under $\Aut(R)$, there are only two half-cube weight sets for $R$, exchanged by an odd sign change, so $[K:K_0]\le 2$. At any unramified place, the axis permutation over $K$ is therefore either the first or the second power of the axis permutation over $K_0$.
\end{proof}

\subsection{The transitivity criterion}\label{subsec:transitivity}

\begin{proposition}\label{prop:halfspin-trans}
Project the coset $W_S g$ of Proposition~\ref{prop:weyl-coset} to $S_r$ on the $r$ unoriented axes. Suppose one test acts trivially on axes and the remaining tests have cycle partitions sharing no common nonempty proper subset sum (for example, the identity, an $r$-cycle, and an $(r-1)$-cycle with one fixed point, which also survive squaring). Then in both characteristics, $S$ has type $D_r$, $V$ is the irreducible half-spin representation, and the image of the simply connected cover is faithful.
\end{proposition}

\begin{proof}
Because one test acts trivially on axes, Proposition~\ref{prop:weyl-coset} places every test's axis permutation inside the image $\overline{W}_S \subseteq S_r$ of $W_S$. Every $\overline{W}_S$-orbit size must be a sum of cycle lengths in each test's cycle partition. Absence of a common nonempty proper subset sum therefore forces $\overline{W}_S$ to act transitively on the $r$ axes. For the explicit triple $(1,\, (r),\, (r-1,1))$, squaring preserves transitivity when $r$ is odd. When $r$ is even, the square of an $r$-cycle splits into two $(r/2)$-cycles (a derangement), whereas the square of $(r-1,1)$ remains an $(r-1)$-cycle with one fixed point; the two partitions still share no proper subset sum.

By Lemma~\ref{lem:demicube}, we have $W_S\subseteq W(D_r)$. Every actual reflection in $W_S$ is an even signed permutation with a $1$-dimensional $(-1)$-eigenspace, so it swaps two axes with equal signs and fixes the other $r-2$ axes. Because every actual root of $S$ is a difference of weights in~\eqref{eq:halfspin-weights}, every actual root has the form $\pm e_i\pm e_j$ ($i\ne j$). Let $\mathcal H$ be the graph on $\{1,\dots,r\}$ in which $i$ and $j$ are joined whenever some actual root has support $\{i,j\}$. Since $W_S$ is generated by reflections and acts transitively on axes, $\mathcal H$ is connected.

Choose a spanning tree of $\mathcal H$ and adjust the signs of the basis vectors $e_1,\dots,e_r$ along this tree so that every tree edge corresponds to a difference root $e_i-e_j$. The reflections along the tree generate $S_r$, so all difference roots
\[
\{e_i - e_j : 1\le i \ne j \le r\}
\]
occur as actual roots. Since the difference roots span a hyperplane of rank $r-1 < r$ and $T_S$ has rank $r$, at least one sum root $\pm(e_i+e_j)$ must also belong to the actual root system. Its $S_r$-orbit together with negatives yields all of $R$. Thus $S$ has type $D_r$. Because $W(D_r)$ acts transitively on $\Omega$, $V$ is irreducible of half-spin highest weight, and $\Omega$ generates the character lattice of the faithful image of the simply connected cover.

In large characteristic $\ell$, realize the characteristic-$0$ highest-weight module over a localized number field. The spanning Lie-operator minors inside $\End(V)$ remain nonzero outside finitely many primes, so the reduced highest-weight module stays simple. We use this same spanning-minor argument for every fixed simple adjoint and minuscule module below.
\end{proof}

\subsection{The vector model over a local field}\label{subsec:vector-model}

This subsection and the next also cover $r=4$ whenever the local diagram action fixes one $8$-dimensional representation (taken as the vector label); for $r\ge 5$ the vector label is fixed automatically. Over $k=(K_0)_u$ at the starting full member, let $G_{\mathrm{ad}}$ be the adjoint $k$-form of Lemma~\ref{lem:local-open}. Proper orthogonal similitudes realize inner automorphisms and an improper isometry realizes the outer involution fixing the vector label, so the descent cocycle descends the vector endomorphism algebra with orthogonal involution (no linear half-spin model over $k$ is required).

\begin{lemma}\label{lem:local-orth}
The descended vector algebra with orthogonal involution over $k=(K_0)_u$ is either a $2r$-dimensional quadratic space over $k$ or an $r$-dimensional skew-hermitian space over the quaternion division algebra $D/k$, classified in the skew-hermitian case solely by $r$ and the signed discriminant $\delta\in k^\times/k^{\times 2}$ ($\delta=(-1)^r\det$ or $(-1)^r\operatorname{Nrd}$). The quadratic character of $\delta$ is the diagram action exchanging the two remaining labels. When the starting diagram action is trivial on a half-spin (or any minuscule) label, the induced completion of $K$ equals $k$.
\end{lemma}

\begin{proof}
Because the Brauer class of the descended vector algebra has order dividing $2$, the local classification~\cite[Theorem~4.5.12, \S\S 5.4--5.5]{Sc} and~\cite[Chapter~VIII, Theorem~6.10]{Mi} shows that it is either a $2r$-dimensional quadratic space over $k$ or an $r$-dimensional skew-hermitian space over the quaternion division algebra $D/k$. Diagonalize the space into orthogonal binary quadratic planes (on which a skew operator has square $-\det$) or into orthogonal skew-hermitian lines (with left multiplication by a pure quaternion coefficient). Scaling the blocks generically produces vector Lie eigenvalues $\pm z_1,\dots,\pm z_r$ with $z_i^2\in k^\times$ and
\[
\prod_{i=1}^r z_i^2 \in \delta k^{\times 2}.
\]
The Galois parity on $\{\pm z_i\}$ coincides with the Galois action on $\prod_{i=1}^r z_i$, which is well defined via reduced characteristic polynomials even in the nonsplit quaternion case. This quadratic character is therefore the diagram action exchanging the two remaining labels.

In the skew-hermitian case, the anisotropic kernel has dimension at most $3$. Indeed, a skew line with pure quaternion coefficient $j$ has nonsquare discriminant $j^2$, giving one class per nonsquare in $k^\times/k^{\times 2}$, while a hyperbolic plane has discriminant $1$. When $r$ is even, the anisotropic dimension is $0$ or $2$, with one binary class for each nonsquare discriminant. When $r$ is odd, the anisotropic kernel is either a line (when $\delta\notin k^{\times 2}$) or the unique anisotropic ternary space (when $\delta=1$). To construct that ternary space, pick two independent square classes $u,v\in k^\times/k^{\times 2}$ and form the orthogonal sum of three skew lines of discriminants $u,v,uv$. Every quadratic extension $K'/k$ splits $D$ by~\cite[Chapter~III, (29)]{Mi} and embeds into $D^{\mathrm{op}}\simeq D$ via the rank-$1$ $D$-module $K'^2$, and this ternary sum cannot split off a hyperbolic plane because that would leave a skew line of trivial discriminant.

Finally, on the split adjoint group, the coefficients of the normalized half-spin (or minuscule) characteristic polynomial are rational class functions invariant under inner twisting. They therefore lie in $k$ on any inner $k$-form, so generic split density yields $K_w = k$.
\end{proof}

\subsection{Prescribing permutations of the squares}\label{subsec:prescribing-squares}

Let $\pm z_i$ be the Lie eigenvalues on the geometric vector module; the Galois action on $\{z_i^2\}$ tracks the $r$ unoriented axes (or the $4$ opposite pairs for $r=4$). Exponentiating as in Lemma~\ref{lem:local-open} evaluates roots to $\exp(t(\pm z_i\pm z_j))$ and unscaled vector pair sums to $2+t^2 z_i^2+O(t^4)$, which transform like $\{z_i^2\}$ for small generic $t$ (and shared trace normalization preserves the pair action). Splitting orthogonally into binary planes or diagonalizing into skew lines with independent scaling yields the identity permutation on squares. We also use the partition pairs whose nonempty proper subset sums are disjoint:
\begin{equation}\label{eq:partitions}
\begin{array}{c|c|c}
r & \text{first partition} & \text{second partition} \\ \hline
r\ge 5\text{ odd} & (1,r-1) & (2,r-2) \\
r\ge 6\text{ even} & (1,r-1) & (3,r-3) \\
4 & (1,3) & (2,2)
\end{array}
\end{equation}

\begin{lemma}\label{lem:etale-squares}
Let $A/k$ be an étale algebra of dimension $r$ and $c\in A^\times$ satisfy $\Nrm_{A/k}(c)\in\delta k^{\times 2}$, with $c_i\notin A_i^{\times 2}$ on every odd-degree field factor $A_i$ and $\Nrm_{A_i/k}(c_i)\notin k^{\times 2}$ on at least one factor. Then the vector model over $k$ admits a skew operator whose geometric eigenvalue squares are the embeddings of $cb^2$ for generic $b\in A$. In particular, one local Galois element realizes the identity together with both partitions in the applicable row of~\eqref{eq:partitions} on separate tests.
\end{lemma}

\begin{proof}
In the quadratic model, equip each field factor $A_i$ of $A=\prod_i A_i$ with the quadratic form
\[
q_i(X,Y) = \Tr_{A_i/k}(X^2 - c_i Y^2),
\]
whose signed discriminant class is $\Nrm_{A_i/k}(c_i)$. Scaling a quadratic factor of dimension $2s$ by $a\in k^\times$ leaves the determinant class unchanged and shifts its Hasse invariant by
\[
(a,a)_k^{\,s(2s-1)} (a,\det)_k^{\,2s-1} = (a,\Nrm_{A_i/k}(c_i))_k.
\]
Since $\Nrm_{A_i/k}(c_i)\notin k^{\times 2}$ for at least one factor, nondegeneracy of the local Hilbert symbol~\cite[Chapter~III]{Mi} lets us adjust that factor's scaling to match the prescribed Hasse invariant of the descended quadratic space. On each factor $A_i$, the block matrix
\[
X_i = \begin{pmatrix} 0 & c_i b_i \\ b_i & 0 \end{pmatrix}
\]
is skew-symmetric for $q_i$ and satisfies $X_i^2 = c_i b_i^2 I$.

In the quaternion model, work on $A\otimes_k D$ and choose a trace-zero element $j\in A\otimes_k D$ satisfying $j^2 = c$. Over each even-degree field factor $A_i$, the quaternion algebra $D$ splits and we take $j_i = \begin{pmatrix} 0 & c_i \\ 1 & 0 \end{pmatrix}$; over each odd-degree factor $A_i$, our hypothesis $c_i\notin A_i^{\times 2}$ lets us embed the quadratic field $A_i(\sqrt{c_i})$ into $A_i\otimes_k D$. Define the form
\[
h(x,y) = \Tr_{A/k}(\bar x j y).
\]
Then $h$ is nondegenerate and skew-hermitian. Over a splitting field, congruence by the embedding matrix of a $k$-basis multiplies reduced norms by the fourth power of the embedding determinant, which is a square in $k$. Each pure quaternion contributes $-j^2$, whose sign cancels $(-1)^r$, so $h$ has signed discriminant $\delta$. Left multiplication by $bj$ is skew-hermitian for $h$ and squares to $cb^2$. In both models, the geometric eigenvalue squares $z_i^2$ are the embeddings of $cb^2$, and varying $b\in A$ enforces all generic open conditions of \S\ref{subsec:demicube}.

To realize the partition pairs in~\eqref{eq:partitions}, we take unramified field factors of the listed degrees:
\begin{itemize}
\item For two odd degrees, choose two nontrivial square classes in $k^\times/k^{\times 2}$ whose product is $\delta$. This is always possible because $|k^\times/k^{\times 2}|\ge 4$, and odd-degree extensions preserve both nontriviality and norm classes.
\item For one even and one odd degree, pick a unit on the even factor whose norm class is either $1$ or a fixed nonsquare unit, chosen so that the complementary odd factor has nonsquare norm. Norms of units are surjective in unramified extensions, even in residue characteristic $2$.
\item For $(2,2)$, take the same nonsquare unit norm on both factors if $\delta=1$, or norms $(\delta,1)$ if $\delta$ is a nontrivial unit. When $v(\delta)$ is odd, choose a representative $\delta$ of valuation $1$, put $A = k(\sqrt{-\delta})\times k(\sqrt{-\delta})$, and take $c = (\sqrt{-\delta},1)$. Both factors then share the same nontrivial automorphism, prescribed jointly with Frobenius on the unramified cubic by linear disjointness. \qedhere
\end{itemize}
\end{proof}

\subsection{The first full places for half-spin}\label{subsec:first-full-halfspin}

\begin{proposition}\label{prop:first-full-halfspin}
In the half-spin case ($r\ge 5$), there are infinitely many \emph{full places} $u$ of $K_0$ at which every occurrence above $u$ satisfies the fullness and irreducibility assertions of Theorem~\ref{thm:A} in both characteristics. At any full place of large odd residue characteristic, one can prescribe both~\eqref{eq:partitions} and a single transposition on axes in inertia.
\end{proposition}

\begin{proof}
At the starting full place $u$, we choose local tests according to $\delta$ and the parity of $r$:
\begin{itemize}
\item If $\delta=1$, apply Lemma~\ref{lem:etale-squares} to both partitions of~\eqref{eq:partitions} and to the identity. Here $K_w = k$ by Lemma~\ref{lem:local-orth}, so a local Frobenius lift fixes $K$.
\item If $\delta\ne 1$ and $r$ is odd, take the unramified degree-$r$ extension $A/k$ with $c=\delta\in k^\times$, so
\[
\Nrm_{A/k}(\delta) = \delta^r \equiv \delta \pmod{k^{\times 2}}
\]
and $\delta\notin A^{\times 2}$. This yields an $r$-cycle that stays an $r$-cycle upon squaring, paired with the identity test.
\item If $\delta\ne 1$ and $r$ is even, take the second row $(1,r-1)$ and $(3,r-3)$ of~\eqref{eq:partitions} together with the identity. Every cycle length here is odd, so squaring preserves the cycle types.
\end{itemize}
Realize these tests simultaneously by Lemma~\ref{lem:local-open}, and embed $K$ together with the axis permutation fields inside a finite Galois extension of $K_0$. By Chebotarev over $K_0$, infinitely many places of $K_0$ realize the same Frobenius conjugacy class. After removing finitely many bad primes, Proposition~\ref{prop:halfspin-trans} yields fullness and irreducibility in both characteristics at every such place.

Finally, at any full place of large odd residue characteristic, both partitions of~\eqref{eq:partitions} remain available regardless of $\delta$. To prescribe a single transposition on axes in inertia, take one ramified quadratic factor with $c=1$ together with $r-2\ge 3$ copies of $k$ carrying nontrivial square classes whose product is $\delta$. Since $|k^\times/k^{\times 2}|=4$, every square class is a product of two nontrivial classes, so such a choice always exists.
\end{proof}

\section{Exceptional minuscule actions}\label{sec:exceptional}

\subsection{Reading the root system}\label{subsec:exc-roots}

Let $\Omega$ be the weight set of a minuscule $27$-dimensional representation of $E_6$ or the $56$-dimensional representation of $E_7$, normalized so that all roots in $R$ have squared length $2$, with reference Weyl group $W$.

\begin{lemma}\label{lem:exc-roots}
The shortest nonzero differences of weights in $\Omega$ equal $R$, and every linear symmetry of $\Omega$ lies in $W$. Moreover,
\begin{equation}\label{eq:aut-E6}
\Aut(R) = W \times \{1,-1\} \qquad \text{in type } E_6,
\end{equation}
while $\Aut(R)=W$ in type $E_7$. Generic good polynomials determine the root values intrinsically over $K_0[X]$, with $K=K_0$ in $E_7$ and $[K:K_0]\le 2$ in $E_6$.
\end{lemma}

\begin{proof}
Every weight difference $\omega-\omega'$ belongs to the even root lattice $Q(R)$. Let $v\in Q(R)$ have $\|v\|^2 = 2$. Write $v = v_+ - v_-$ as a difference of nonnegative combinations of simple roots with disjoint supports. Because the root system is simply laced, we have $\langle v_+, v_-\rangle \le 0$ and therefore
\[
\|v\|^2 = \|v_+\|^2 + \|v_-\|^2 - 2\langle v_+, v_-\rangle \ge \|v_+\|^2 + \|v_-\|^2.
\]
Since every nonzero vector in $Q(R)$ has squared norm at least $2$, one of $v_+,v_-$ must vanish. Replacing $v$ by $-v$ if needed, assume $v > 0$. Then $\langle v,\alpha\rangle > 0$ for some simple root $\alpha$. By Cauchy--Schwarz, either $v=\alpha$ or $\langle v,\alpha\rangle = 1$, in which case $s_\alpha(v) = v - \alpha$ is a positive vector of strictly smaller height and the same norm $2$. By induction on height, $\{v\in Q(R):\|v\|^2=2\} = R$. Applying a simple reflection to the highest weight produces a root as a weight difference, and $W$-transitivity yields all of $R$.

Because $W$ acts irreducibly on $\spn_{\mathbb Q}\Omega$, the sum $\sum_{\omega\in\Omega}\omega\omega^t$ is a scalar multiple of the identity, so every linear symmetry of $\Omega$ is an isometry preserving $R$. The $E_7$ Dynkin diagram has no nontrivial automorphism, so $\Aut(R)=W$ in type $E_7$. In type $E_6$, both $-1$ and the diagram involution exchange the two minuscule classes in $P/Q\simeq\mathbb Z/3\mathbb Z$; hence~\eqref{eq:aut-E6} holds and $\Aut(\Omega)=W$ in both types.

Now choose a finite set of integral generators for the lattice kernel
\[
\mathcal K = \ker\Big(\mathbb Z^\Omega \longrightarrow \mathbb Z \oplus \spn_{\mathbb Q}\Omega,\quad [\omega]\longmapsto (1,\omega)\Big),
\]
and let $\mathcal S$ be the finite set of all coordinate permutations of these generators. Every vector in $\mathcal S$ has coordinate sum $0$, so requiring that a multiplicative eigenvalue relation from $\mathcal S$ holds if and only if its exponent vector lies in $\mathcal K$ cuts out a nonempty Zariski-open subset of the derived torus. Any two valid labelings preserve $\mathcal K$ in both directions and therefore differ by an element of $\Aut(\Omega)=W$.

Imposing also $\tr\ne 0$, distinct eigenvalues, and the root-product exclusions of \S\ref{subsec:demicube} determines the root values and the inner product on $R$ intrinsically. By Proposition~\ref{prop:fields-K-K0}(2), the polynomial $\prod_{\alpha\in R}(X-t_v(\alpha))$ lies in $K_0[X]$. Counting minuscule weight lists over $R$ yields $K=K_0$ in type $E_7$ and $[K:K_0]\le 2$ in type $E_6$. In type $E_6$, we project the $K_0$-Galois action on roots to $W$ via~\eqref{eq:aut-E6}; over $K$, the weight labeling already places the action inside $W$.
\end{proof}

\subsection{Two orders in a coset}\label{subsec:two-orders}

\begin{proposition}\label{prop:exc-orders}
Consider the coset $W_S g\subseteq\Aut(R)$ of Proposition~\ref{prop:weyl-coset} (without assuming $S$ is simple). Suppose the coset contains:
\begin{itemize}
\item in type $E_6$, an element of order $9$ together with either $1$ or an element of order $12$;
\item in type $E_7$, an element of order divisible by $7$ and an element of order divisible by $9$.
\end{itemize}
Then in both characteristics, $S$ has the full reference type ($E_6$ or $E_7$), $V$ is the irreducible minuscule representation, and the simply connected cover acts faithfully.
\end{proposition}

\begin{proof}
Let $R_S$ be the actual root system of $S$. It has full rank in $\spn_{\mathbb Q}R$. Every reflection in $W_S$ preserves $\Omega$ and thus lies in $W$. Every reflection in $W$ is a root reflection, because any other reflection hyperplane would intersect an open Weyl chamber. Therefore each actual root $\alpha_{\mathrm{act}}\in R_S$ is parallel to a primitive root $\alpha\in R$, so $\alpha_{\mathrm{act}} = \pm j\alpha$ for some integer $j\ge 1$. Since $\Omega$ is minuscule, there exists a weight $\omega\in\Omega$ with $\langle \omega,\alpha^\vee\rangle = 1$; integrality of $\langle\omega,\alpha_{\mathrm{act}}^\vee\rangle = \pm 1/j\in\mathbb Z$ then forces $j = 1$, hence $\alpha_{\mathrm{act}}=\pm\alpha$. Thus $R_S\subseteq R$, and every irreducible component of $S$ is simply laced.

\emph{Type $E_6$.} Let $w\in W_S g$ have order $9$. Because $\varphi(9)=6$, $w$ has a primitive $9$th root of unity as an eigenvalue on $\mathbb Q^6$ and therefore acts irreducibly on $\mathbb Q^6$. It must permute the simple factors of $S$ transitively, so the number of simple factors divides $6$ and is a power of $3$; it can only be $1$ or $3$.

If $S$ is simple of rank $6$, its type is $A_6$, $D_6$, or $E_6$. Both $\Aut(A_6)$ and $\Aut(D_6)$ embed into signed permutations on at most $7$ letters, which contain no element of order $9$. Suppose instead that $S$ has $3$ simple factors, so $S$ has type $A_2^3$ and $w$ cycles the three factors. Since $W_S$ stabilizes each factor, every element of the coset $W_S g$ induces that same $3$-cycle on factors:
\[
W_S g \subset \Aut(A_2)^3 \cdot c_3 \qquad (c_3\text{ a }3\text{-cycle}).
\]
This immediately rules out $1\in W_S g$. It also rules out an element $x\in W_S g$ of order $12$, because $x^3$ would have order $4$ inside $\Aut(A_2)^3 \simeq D_{12}^3$, whereas $D_{12}$ contains no element of order $4$. Hence $S$ has type $E_6$.

\emph{Type $E_7$.} Assume for contradiction that $S$ is reducible, and pick a power $w_7\in \langle W_S, g\rangle\subseteq \Aut(R_S)$ of order $7$. Since $\varphi(7)=6$, either $w_7$ cycles $7$ rank-$1$ factors, or $w_7$ acts nontrivially on an irreducible factor of rank at least $6$. In the first case $S$ has type $A_1^7$, whose automorphism group embeds in $W(B_7)$ and contains no element of order $9$. In the second case, neither $|\Aut(D_6)| = 2^6\cdot 6!$ nor $|\Aut(E_6)| = 2\cdot 51840$ is divisible by $7$, so the large factor must be $A_6$ and $S$ has type $A_6+A_1$. Once again, $\Aut(A_6+A_1)$ contains no element of order $9$. Similarly, if $S$ were simple of type $A_7$ or $D_7$, its automorphism group would embed into signed permutations on at most $8$ letters, which excludes order $9$. Thus $S$ has type $E_7$.

In both types, $R_S\subseteq R$ and equality of root counts force $R_S = R$. Transitivity of $W$ on $\Omega$ implies irreducibility in both characteristics (using the spanning-minor argument of \S\ref{subsec:transitivity} in large characteristic $\ell$). Faithfulness of the simply connected cover follows because $P/Q$ has prime order ($3$ for $E_6$, $2$ for $E_7$) and the minuscule highest weight is nontrivial in $P/Q$.
\end{proof}

\subsection{Elliptic elements}\label{subsec:elliptic}

\begin{lemma}\label{lem:exc-elliptic}
The Weyl group $W(E_6)$ contains elliptic elements (having no nonzero fixed vector on $\mathbb Q^6$) of orders $9$ and $12$, and $W(E_7)$ contains elliptic elements of orders $14$ and $18$.
\end{lemma}

\begin{proof}
We realize $E_6$ inside three orthogonal $A_2$-spaces using the triangle weights $b_i = e_i - (e_1+e_2+e_3)/3$ ($i=1,2,3$) in each $A_2$-plane. Take the $18$ roots coming from the three $A_2$ factors together with the $54$ triples $\pm(b_i,b_j,b_k)$:
\[
R(E_6) = \big(R(A_2)\sqcup R(A_2)\sqcup R(A_2)\big) \;\cup\; \{\pm(b_i,b_j,b_k) : 1\le i,j,k\le 3\}.
\]
Each vector has squared length $2$. If two positive triples share $s\in\{0,1,2\}$ entries, their inner product is $s\cdot\frac{2}{3} + (3-s)\cdot(-\frac{1}{3}) = s-1$, so this $72$-element set is closed under all reflections and forms a root system of type $E_6$. Let $c\in W(E_6)$ be the cyclic permutation of the three $A_2$ factors (which has order $3$, hence lies in the index-$2$ subgroup $W(E_6)\subset\Aut(R)$), and let $r_1\in W(A_2)$ be an order-$3$ rotation on the first $A_2$ factor. Set $w_9 = r_1 c \in W(E_6)$. Then
\[
w_9^3 = (r_1, r_1, r_1)
\]
rotates all three $A_2$-planes simultaneously by $120^\circ$, so $w_9$ has order $9$ and no nonzero fixed vector. A Coxeter element of $E_6$ has order $12$ and exponents $1,4,5,7,8,11$, none of which is $0\pmod{12}$, so it is elliptic as well.

In type $E_7$, we have $-I\in W(E_7)$ because the $E_7$ diagram has no nontrivial automorphism. Extend a Coxeter element of an $A_6$ subdiagram (order $7$) and $w_9$ on an $E_6$ subdiagram (order $9$) by the identity on the $1$-dimensional orthogonal complement, then multiply both elements by $-I$. Because $7$ and $9$ are odd, the resulting elements of $W(E_7)$ have orders $14$ and $18$ and act as $-1$ on the orthogonal line, so neither fixes a nonzero vector.
\end{proof}

\subsection{Realizing the exceptional tori}\label{subsec:exc-tori}

Over a finite extension $k/\mathbb Q_p$, we combine Raghunathan's theorem~\cite[Theorem~7.4]{Gi} with inner transfer for elliptic tori~\cite[\S 10]{Ko}. Let $G^*$ be a quasi-split adjoint group over $k$ with simply connected cover $G^*_{\mathrm{sc}}$ and center $Z$. Any continuous finite action of $G_k$ on $R$ with the prescribed diagram projection defines a Weyl cocycle, which is realized on a maximal $k$-torus $T\subset G^*$ by applying~\cite[Theorem~7.4]{Gi} to $G^*_{\mathrm{sc}}$ and projecting to $G^*$.

Now assume $T$ is elliptic, meaning $X_*(T)_{\mathbb Q}^{G_k}=0$. Let $T_{\mathrm{sc}}\subset G^*_{\mathrm{sc}}$ be the preimage of $T$. Local Tate duality gives $H^2(k,T_{\mathrm{sc}})=0$, so the connecting map $H^1(k,T)\to H^2(k,Z)$ is surjective. Meanwhile, Kneser's vanishing theorem~\cite[Theorem~5.2.4]{Sc} makes the coboundary map $H^1(k,G^*)\to H^2(k,Z)$ injective. In the commutative square
\[
\begin{array}{ccc}
H^1(k,T) & \longrightarrow & H^1(k,G^*) \\
\downarrow & & \downarrow \\
H^2(k,Z) & = & H^2(k,Z)
\end{array}
\]
the top arrow $H^1(k,T)\to H^1(k,G^*)$ must therefore be surjective. Twisting by a $T$-valued $1$-cocycle transfers $T$ and its Galois root action to every inner twist of $G^*$.

\begin{proposition}\label{prop:first-full-exc}
In types $E_6$ and $E_7$, there are infinitely many places of $K_0$ split in $K$ at which every occurrence is full in both characteristics.
\end{proposition}

\begin{proof}
At the starting full occurrence, let $G_{\mathrm{ad}}$ over $k=(K_0)_u$ be the local adjoint group of Lemma~\ref{lem:local-open}. By Lemma~\ref{lem:local-orth}, normalized minuscule coefficients descend over the field trivializing the diagram action. Combining Lemma~\ref{lem:exc-elliptic} with the elliptic transfer above, we prescribe two unramified elliptic torus actions sending Frobenius to elements of orders $14$ and $18$ in type $E_7$, or orders $9$ and $12$ in inner type $E_6$.

In outer type $E_6$, let $\epsilon:G_k\to\{\pm 1\}$ be the nontrivial diagram character and let $a:G_k\to\mathbb Z/9\mathbb Z$ be the unramified exponent modulo $9$. By~\eqref{eq:aut-E6}, $-I$ is central in $\Aut(R)$, so both maps
\[
\gamma \longmapsto \epsilon(\gamma) I, \qquad
\gamma \longmapsto \epsilon(\gamma) w_9^{\,a(\gamma)}
\]
are homomorphisms $G_k\to\Aut(R)$ with diagram projection $\epsilon$. Both actions are elliptic, and the square of a Frobenius lift acts as $I$ and $w_9^2$, fixing $K_w$ and attaining orders $1$ and $9$ with no ramification restriction on $\epsilon$.

Realize both tests simultaneously via Lemma~\ref{lem:local-open}. Inside a finite Galois extension of $K_0$ containing $K$ and the root permutation fields, the chosen local element fixes $K$. By Chebotarev over $K_0$, infinitely many places of $K_0$ split in $K$ realize both actions. Since $-1$ intertwines the two minuscule orbits in $E_6$, their induced permutations have identical orders, so Proposition~\ref{prop:exc-orders} yields fullness in both characteristics outside finitely many primes. The nonelliptic tori required later in \S\ref{sec:density} come from the split model of \S\ref{sec:integral-models}, which uses only fullness at a single place.
\end{proof}

\section{Configurations with a zero weight}\label{sec:zero-weight}

We now work under~\eqref{eq:envC}. The normalized weights consist of a set $\Omega$ of nonzero weights and $0$ with multiplicity $m_0$: $\Omega=R$ with $m_0=\rank(R)$ in the adjoint cases ($G_2, E_8$), and $\Omega=R_{\mathrm{short}}$ with $m_0=1$ for $V_7$ of $G_2$. In all three cases $\Omega$ generates the character lattice, and the reference root and weight lattices coincide.

\subsection{Recognizing the configuration}\label{subsec:zero-recog}

Choose tests whose characteristic polynomial has eigenvalue $1$ with exact multiplicity $m_0$, whose remaining eigenvalues are distinct and different from $1$, and for which a product of two non-unit eigenvalues equals $1$ or another non-unit eigenvalue only when the corresponding formal weights sum to $0$ or to a weight in $\Omega$. This cuts out an intrinsic finite open condition on the derived torus that survives reduction outside finitely many primes per test.

We recover the metric and symmetries on $\Omega$ directly from these multiplicative relations:
\begin{itemize}
\item For $E_8$, the inverse, product, and quotient relations recover the inner product on $\Omega = R$ exactly as in \S\ref{subsec:demicube}.
\item For $V_7$, the six nonzero weights form a regular hexagon in which inversion pairs opposite vertices and differences in $\Omega$ join adjacent vertices.
\item For $\mathfrak g_2$ ($14$-dimensional; Figure~\ref{fig:g2-roots}), place the six short roots (length $1$) at angles $60j^\circ$ and the six long roots (length $\sqrt{3}$) at angles $(30+60j)^\circ$. For each $\alpha\in R$, count the root-sum degree
\[
d(\alpha) = |\{\beta\in R : \alpha+\beta\in R\}| =
\begin{cases}
6 & \text{if }\alpha\text{ is short ($4$ short $+$ $2$ long)},\\
4 & \text{if }\alpha\text{ is long ($2$ short $+$ $2$ long)}.
\end{cases}
\]
This degree isolates the short hexagon intrinsically, and every long root is the sum of two adjacent short roots.
\end{itemize}
Hence in all three cases every numerical permutation and every linear symmetry of $\Omega$ lies in $W$. The diagram automorphism group is trivial, and no ordering of the zero-weight space is needed.

\begin{figure}[htbp]
\centering
\definecolor{shortBlue}{RGB}{24,78,136}
\definecolor{longGreen}{RGB}{16,118,62}

\begin{tikzpicture}[scale=1.95, font=\footnotesize]
  \draw[black!22, dashed, line width=0.6pt] (0,0) circle (1.0);
  \draw[black!22, dashed, line width=0.6pt] (0,0) circle (1.73205);

  \foreach \ang in {0,60,120,180,240,300} {
    \draw[shortBlue!35, line width=0.5pt] (0,0) -- (\ang:1.0);
  }
  \foreach \ang in {30,90,150,210,270,330} {
    \draw[longGreen!35, line width=0.5pt] (0,0) -- (\ang:1.73205);
  }

  \foreach \ang/\rad in {60/1.0, 120/1.0, 240/1.0, 300/1.0, 150/1.73205, 210/1.73205} {
    \draw[shortBlue, line width=0.7pt, dotted] (0:1.0) -- (\ang:\rad);
  }

  \foreach \ang/\rad in {240/1.0, 300/1.0, 210/1.73205, 330/1.73205} {
    \draw[longGreen, line width=0.75pt, dash dot] (90:1.73205) -- (\ang:\rad);
  }

  \foreach \ang in {0,60,120,180,240,300} {
    \filldraw[fill=shortBlue, draw=black, line width=0.7pt] (\ang:1.0) circle (2.2pt);
  }
  \draw[shortBlue, line width=1.05pt] (0:1.0) circle (3.8pt);
  \draw[shortBlue, line width=0.7pt, -{Latex[length=4.5pt,width=3.5pt]}]
    (1.86, 0.0) -- (1.16, 0.0);
  \node[shortBlue, anchor=west, inner sep=3pt, font=\footnotesize\bfseries] at (1.88, 0.0)
    {$\alpha_s$ (len.~$1$)};

  \foreach \ang in {30,90,150,210,270,330} {
    \filldraw[fill=longGreen, draw=black, line width=0.7pt]
      ($(\ang:1.73205)+(-2.2pt,-2.2pt)$) rectangle ($(\ang:1.73205)+(2.2pt,2.2pt)$);
  }
  \draw[longGreen, line width=1.05pt] (90:1.73205) circle (4.5pt);
  \node[longGreen, anchor=south, inner sep=11pt, font=\footnotesize\bfseries] at (90:1.73205)
    {$\alpha_\ell$ (len.~$\sqrt{3}$)};

  \filldraw[fill=white, draw=black, line width=0.8pt] (0,0) circle (2.0pt);
  \node[fill=white, inner sep=1.2pt, anchor=north east, font=\scriptsize] at (-0.08, -0.08) {$0$};

  \node[draw=black!45, fill=white, rounded corners=2pt, inner sep=6pt,
        anchor=west, align=left, font=\scriptsize] at (1.95, 1.05) {%
    \textbf{Intrinsic root-sum counts ($\alpha+\beta\in R$)}\\[4pt]
    \tikz[scale=1,sharp corners,baseline=-2.2pt]\filldraw[fill=shortBlue, draw=black, line width=0.6pt] (0,0) circle (2.3pt);
    \;\textbf{Short root} $\alpha_s$ ($|\alpha_s|=1$):\\
    \quad $4$ short $+$ $2$ long $= 6$ partners\\[4pt]
    \tikz[scale=1,sharp corners,baseline=-2.2pt]\filldraw[fill=longGreen, draw=black, line width=0.6pt] (-2.3pt,-2.3pt) rectangle (2.3pt,2.3pt);
    \;\textbf{Long root} $\alpha_\ell$ ($|\alpha_\ell|=\sqrt{3}$):\\
    \quad $2$ short $+$ $2$ long $= 4$ partners\\[4pt]
    \textit{Separates the short hexagon from}\\
    \textit{Frobenius eigenvalue products alone.}
  };
\end{tikzpicture}

\caption{Intrinsic length recognition in the root system of type $G_2$ (\S\ref{subsec:zero-recog}). Each short root $\alpha_s$ (circles, length $1$) has $6$ partners $\beta$ with $\alpha_s+\beta\in R$ ($4$ short and $2$ long), whereas each long root $\alpha_\ell$ (squares, length $\sqrt{3}$) has $4$ partners ($2$ short and $2$ long). This count separates the short hexagon from Frobenius eigenvalue products alone.}
\label{fig:g2-roots}
\end{figure}

\subsection{The datum and the representation}\label{subsec:zero-datum}

\begin{proposition}\label{prop:zero-full}
Under~\eqref{eq:envC}, suppose tests over $K_0$ realize every conjugacy class of $W$. Then $W_S=W$, the root datum of $S$ equals the reference datum, $V$ is irreducible of the reference highest weight in both characteristics, and the residual restriction to $M_\ell(F)$ is irreducible.
\end{proposition}

\begin{proof}
Because one test acts trivially, Proposition~\ref{prop:weyl-coset} places all test permutations inside $W_S\subseteq W$. No proper subgroup $H\subsetneq W$ meets every conjugacy class of $W$: by Burnside's lemma, the average number of fixed points on the transitive coset space $W/H$ is $1$, whereas the identity fixes $[W:H] > 1$ cosets, so some conjugacy class has no fixed coset. Hence $W_S = W$.

Every reflection in $W$ is conjugate to a simple reflection, so the reflecting directions of $S$ match the rays of $R$. Along each ray, the reference root $\alpha$ is primitive in $X^*(T_S)$, so the actual positive root has the form $\alpha_{\mathrm{act}} = j\alpha$ for some integer $j\ge 1$. Pick a weight $\beta\in\Omega$ with $\langle\beta,\alpha^\vee\rangle = 1$: take a signed neighbor in $E_8$, an adjacent short root when $\alpha$ is short in $G_2$, or a short root at $30^\circ$ when $\alpha$ is long in $G_2$. The integrality condition for the actual coroot $\alpha_{\mathrm{act}}^\vee = j^{-1}\alpha^\vee$ gives
\[
\langle \beta, \alpha_{\mathrm{act}}^\vee \rangle = \frac{1}{j} \in \mathbb Z,
\]
which forces $j=1$. Thus the root datum of $S$ equals the reference datum. The highest weight in $\Omega$ is maximal, and the fixed simple adjoint module (or $V_7$ on trace-zero split octonions) stays simple in large characteristic by the spanning-minor argument of \S\ref{subsec:transitivity}. Since this accounts for the entire dimension including the zero-weight multiplicity $m_0$, $V$ is irreducible in both characteristics, and Lemma~\ref{lem:solvable-irred} yields irreducibility over $M_\ell(F)$.
\end{proof}

\pagebreak[3]
\subsection{Supplying the first places}\label{subsec:zero-places}

\begin{proposition}\label{prop:first-full-zero}
In Theorem~\ref{thm:C}, at any full characteristic-zero occurrence the entire normalized image equals $G$, every local form over $k=(K_0)_u$ is split, and there are infinitely many full places of $K_0$ (in both characteristics).
\end{proposition}

\begin{proof}
By \S\ref{subsec:scalar-envC} and Proposition~\ref{prop:envC-ambient}(3), the normalized Zariski closure lies inside $G\times\mathbb G_m$ with identity component $G$. Any element in a coset with scalar $c\ne 1$ would fail to have $1$ as an eigenvalue on a dense open set of $G$, contradicting $P_v(1)=0$. Hence the entire normalized Zariski closure equals $G$.

Next we check that the adjoint traces generate $k=(K_0)_u$. In the adjoint cases $\mathfrak g_2$ and $\mathfrak e_8$, the traces directly determine the polynomial coefficients of the normalized system. For $V_7$, Appendix~\ref{subsec:adj-octonion} shows that $\bigwedge^2 V_7 \simeq \mathfrak g_2 \oplus V_7$, so the adjoint trace is
\[
\tr_{\mathrm{ad}} = a_2 - a_1 \in k.
\]
Conversely, since $\operatorname{Out}(G_2)=1$ and $V_7$ has a split model, the characteristic polynomial coefficients of $V_7$ descend to the adjoint trace field of Pink's local model.

Because $G_2$ and $E_8$ are simply connected and adjoint with trivial Dynkin diagram automorphisms, Kneser's theorem~\cite[Propositions~5.5.1 and~5.5.7]{Sc} implies that every local form over $k$ is split. By \S\ref{subsec:exc-tori}, every cyclic Weyl action is realized on a maximal $k$-torus. Prescribing one unramified test for each conjugacy class of $W$ at the starting place with a single Frobenius lift via Lemma~\ref{lem:local-open}, and applying Chebotarev over $K_0$, produces infinitely many full places by Proposition~\ref{prop:zero-full}. In \S\ref{sec:density}, we will likewise use a ramified quadratic Weyl cocycle acting by a prescribed root reflection, taking both root lengths in $G_2$.
\end{proof}

\section{Comparing eights}\label{sec:comparing-eights}

\subsection{What an external companion determines}\label{subsec:companion-det}

\begin{proposition}\label{prop:companion-triality}
At any characteristic-zero choice where the initial connected derived action is full $\Sp_8$ or $\SO_8$, let $D$ be the derived subgroup of the identity component of the joint algebraic monodromy group over $B$ of the initial family and all companions at matched embeddings.
\begin{enumerate}
\item On a maximal torus of $D$, the initial weights $\{\pm e_i\}_{i=1}^4$ have exterior-square roots
\begin{equation}\label{eq:D4-roots}
R = \{\pm e_i \pm e_j : 1\le i < j\le 4\}
\end{equation}
(plus $0$ four times), and the eight weights of each companion exhaust one of the three triality sets
\begin{equation}\label{eq:triality-lists}
\begin{aligned}
A_0 &= \{\pm e_i : 1\le i\le 4\}, \\
A_+ &= \{(\pm e_1 \pm e_2 \pm e_3 \pm e_4)/2\}_{\mathrm{even}}, \\
A_- &= \{(\pm e_1 \pm e_2 \pm e_3 \pm e_4)/2\}_{\mathrm{odd}}.
\end{aligned}
\end{equation}
\item If the initial group is $\Sp_8$, every companion has list $A_0$; in orthogonal type, all three irreducible $\Spin_8$ minuscule actions occur, the adjoint action is common on all of $G_B$, and two families share a label if and only if their normalized good polynomials agree away from finitely many places. In particular, the companion witness of Theorem~\ref{thm:B} excludes $\Sp_8$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Semisimplicity implies that the identity component of the joint algebraic monodromy group is reductive, and $\det = 1$ on its derived subgroup $D$. By Chebotarev density, the invariant identity~\eqref{eq:J-inv} holds on the joint image, so on $D$ the exterior-square traces satisfy
\[
\big(\tr \bigwedge^2 r_j(g)\big)^4 = \big(\tr \bigwedge^2 r_0(g)\big)^4 \qquad (g\in D).
\]
At $g=1$, both exterior-square traces equal $\binom{8}{2} = 28$. Because $D$ is connected, $\tr\bigwedge^2 r_j = \tr\bigwedge^2 r_0$ identically on $D$. By linear independence of torus characters, the pairwise sums of the eight weights of any companion match the multiset $R \cup \{0,0,0,0\}$.

We claim that the eight companion weights are pairwise distinct. Suppose a weight $\omega$ occurred twice; then its six remaining sums with the other six weights would each occur twice, so all six sums would have to vanish, forcing all six remaining weights to equal $-\omega$. Pairing two of those six weights would then give $-2\omega$ with multiplicity at least $15$, which contradicts having only four zeros and distinct roots in $R$. Hence all eight weights are distinct, and the four zero sums partition them into four opposite pairs $\{\pm\omega_1,\dots,\pm\omega_4\}$ with no weight equal to $0$.

For any companion weight $\omega$ and any other pair $\{\nu,-\nu\}$, we have
\[
2\omega = (\omega + \nu) + (\omega - \nu) \in \mathbb Z R,
\]
and the pairwise sums span $R$. Therefore $D$ has rank $4$, maps with finite kernel onto the initial simple group, and acts faithfully at the Lie algebra level in every companion. Since $\sum_{\alpha\in R}\alpha\alpha^t = 12 I$, mapping $\{\pm e_i\}$ to the companion pairs defines an isometry of $R$. Modulo the root lattice $Q(R) = \{x\in\mathbb Z^4 : \sum x_i\in 2\mathbb Z\}$, the unit vectors of $Q(R)^\vee$ form the three triality classes~\eqref{eq:triality-lists}. The kernel of $\Aut(R)\to S_3$ is $W(D_4)$, and the full $S_3$ diagram group is generated by an odd sign change together with the $3$-cycle of \S\ref{subsec:return-powers}~\cite[\S\S 4--5]{KT}.

(2) In $\Sp_8$, a single coordinate sign change belongs to the Weyl group $W(C_4)$. Since a single sign change leaves neither $A_+$ nor $A_-$ stable, every companion must have weight list $A_0$ when the initial group is $\Sp_8$.

In the orthogonal case $\SO_8$, each of $A_0, A_+, A_-$ is a single $W(D_4)$-orbit, corresponding to the three irreducible $8$-dimensional representations of $\Spin_8$. For any $g\in G_B$, conjugation by $g$ on $\Lie(D)$ factors through the connected first projection and is therefore inner. Lifting geometrically to $\Spin_8$ shows by Schur's lemma that $g$ differs from an element of $\Spin_8$ by a scalar on every family, so all families share the same adjoint action on $G_B$.

Two families with the same label clearly have equal normalized good polynomials on $G_B$. Conversely, if their normalized good polynomials agree outside finitely many places, then~\eqref{eq:norm-identities} holds on the identity component and Proposition~\ref{prop:fields-K-K0}(2) forces equal weight lists. Even if label equality is first checked at the residue characteristic of an omitted test, transferring~\eqref{eq:norm-identities} at all remaining good classes to an auxiliary prime restores equality across all of $G_B$, including at trace $0$ by scalar proportionality.
\end{proof}

\subsection{The multiplier and the fields of the first family}\label{subsec:multiplier}

\begin{lemma}\label{lem:D4-fields}
Over $G_B$, the initial eight-dimensional system carries an algebraic Hecke multiplier $d$ satisfying $r^\vee\otimes d\simeq r$ and $\det r = d^4$ (passing to semisimplified reduction with $\bar d$). At nonzero trace $T=a_1$,
\begin{equation}\label{eq:quartic}
\begin{aligned}
d_v &= T a_8/a_7, & b_v &= d_v/T^2 = a_8/(T a_7), \\
P_v^*(X) &= X^4 C_v(X + b_v/X),
\end{aligned}
\end{equation}
where $C_v\in K[X]$ is the monic quartic of normalized pair sums (distinct whenever eigenvalues are distinct). Setting $D_v = a_2(v)/d_v$, we have
\begin{equation}\label{eq:K0-D4}
K_0 = \mathbb Q\big(J(P_v)\big) = \mathbb Q(D_v) \subseteq K, \qquad [K:K_0]\le 3,
\end{equation}
where $D_v$ equals the adjoint trace at full choices.
\end{lemma}

\begin{proof}
At the starting choice, the invariant bilinear form spans a unique $G_B$-stable line in $(V\otimes V)^\vee$. By \S\ref{subsec:connected}, this line defines an algebraic Hecke character $d$ satisfying $r^\vee \otimes d \simeq r$. Connectedness over $B$ forces the image to consist of proper similitudes, so $\det r = d^4$. Compatibility transfers both identities to every coefficient choice and to semisimplified reductions with multiplier $\bar d$.

Whenever $T = a_1 \ne 0$, the eight roots of $P_v(X)$ pair into four reciprocal pairs $\lambda_i\lambda'_i = d_v$. Summing $\lambda_i^{-1} = \lambda'_i / d_v$ gives
\[
\frac{a_7}{a_8} = \sum_{i=1}^4 (\lambda_i^{-1} + \lambda_i^{\prime -1}) = \frac{T}{d_v},
\]
which yields $d_v = T a_8 / a_7$ and the factorization~\eqref{eq:quartic}. Any root paired with itself would have even multiplicity, so $C_v$ has four distinct roots whenever the eight eigenvalues are distinct.

Now set $D_v = a_2(v)/d_v$. Then $D_v^4 = J(P_v)$, and $d$ factors regularly through each connected initial monodromy group via the invariant form line. Compare two coefficient embeddings that agree on $J(P_v)$: their values of $D_v$ have equal fourth powers on the connected joint monodromy group and both equal $28$ at the identity, so they agree everywhere. This proves~\eqref{eq:K0-D4}, and the field $K_0$ is invariant under finite omissions and complete-splitting restrictions just as in \S\ref{subsec:norm-fields}.

Over any fixed embedding of $K_0$, all extensions to $K$ share the same exterior-square weight list by~\eqref{eq:K0-D4}. Since the formal weights consist of four opposite pairs (\S\ref{sec:tori}), Proposition~\ref{prop:companion-triality}(1) restricts these weight lists to the three sets in~\eqref{eq:triality-lists}, which proves $[K:K_0]\le 3$. We refer to the lists in~\eqref{eq:triality-lists} realized by extensions of one embedding to $K$ as the \emph{selected labels} (for the initial family alone).
\end{proof}

\subsection{The possible blocks}\label{subsec:possible-blocks}

\begin{proposition}\label{prop:8dim-blocks}
At any initial occurrence in characteristic $0$ or on reduction ($H,S$ as in \S\ref{sec:tori}), $V$ decomposes into self-dual simple $S$-blocks of $s$ opposite pairs on which $S$ projects onto the full product of standard $\SO_{2s}$ or $\Sp_{2s}$ factors. If one regular split test fixes all four roots of $C_v$ and either a second acts transitively on them or two tests realize $(1,3)$ and $(2,2)$ from~\eqref{eq:partitions}, then $V$ is irreducible and both actions (in characteristic $0$ and on reduction) are the full orthogonal action $\SO_8$.
\end{proposition}

\begin{proof}
On each simple $S$-block $W$, we have $\det_W|_S = 1$. Linear independence of $e_1,\dots,e_4$ implies that the weight set of $W$ is a union of opposite pairs $\{\pm e_i\}$, so $W$ is self-dual as an $S$-module. In characteristic $\ell$, self-duality holds on $P$ (where $\bar d = 1$) and extends to $S$ by polynomial interpolation on~\eqref{eq:nori-curves}. By Schur's lemma, the bilinear form with multiplier $d$ (or $\bar d$) restricts nondegenerately to each block as either a symmetric or an alternating form, preserved by $S$; in characteristic $\ell$, the isometry condition on $P$ has degree at most $2(n-1)$ in each curve parameter and therefore extends to $S$.

We next show that $\Lie(S)$ acts irreducibly on each block of $s$ opposite pairs. In characteristic $\ell$, any $\Lie(S)$-stable subspace is invariant under $\log$ and $\exp$ in~\eqref{eq:nori-curves}, hence under $P$, and therefore equals $0$ or the whole block. Inside $\prod \SO_{2s}$ or $\prod \Sp_{2s}$, the maximal torus $T_S$ has full rank $4$, so $\Lie(S)$ is spanned by $\Lie(T_S)$ together with a symmetric collection of $1$-dimensional ambient root spaces. Form the graph on the $s$ indices of a block by joining $i$ and $j$ whenever an actual root involves both indices; irreducibility forces this graph to be connected. Adjusting signs along a spanning tree turns the tree roots into differences $e_i-e_j$, whose brackets generate all differences $e_i-e_j$ inside the block. Because a block cannot preserve the positive-weight subspace alone, at least one non-difference root must occur in the block. In an orthogonal block, a single sum root generates all sum roots under permutations. In a symplectic block, the nonvanishing brackets of the root pairs
\[
(2e_i,\; e_j - e_i), \qquad (e_i + e_j,\; e_i - e_j)
\]
produce both sum roots and double roots $2e_i$. Notice also that any $s=1$ block must be symplectic, because $\SO_2$ is a torus and acts reducibly in dimension $2$. Each root space lies in a single factor, so comparing dimensions identifies $S$ with the full product $\prod \SO_{2s}$ or $\prod \Sp_{2s}$.

Now apply Lemma~\ref{lem:semilinear}. One $\sigma$-semilinear map $A$ permutes the simple blocks across all tests and induces the corresponding permutation on the four roots of $C_v$. A test fixing all four roots stabilizes every block. A second test acting transitively on the four roots, or two tests realizing $(1,3)$ and $(2,2)$ from~\eqref{eq:partitions}, rules out every proper block decomposition and forces one $8$-dimensional block. Proposition~\ref{prop:companion-triality}(2) then identifies the characteristic-$0$ derived group as $\SO_8$. After a finite extension, scale the invariant symmetric form to be primitive on a stable lattice. Its reduced radical is a proper invariant subspace and vanishes by residual irreducibility, so the residual action is orthogonal $\SO_8$ as well.
\end{proof}

\subsection{Different coefficient labels on reduction}\label{subsec:diff-labels}

\begin{lemma}\label{lem:diff-labels-res}
Let $K\ne K_0$. Outside finitely many primes $\ell$, any two distinct extensions to $K$ of a common embedding of $K_0$ remain distinct labels from~\eqref{eq:triality-lists} on the joint residual derived group. In both characteristics, $W_S\subseteq W(D_4)$, symplectic blocks cannot occur, and the derived group is either $\SO_8$ or $\SO_4\times\SO_4$. Above the starting embedding of $K_0$, all selected labels are full in characteristic $0$ with a common adjoint action.
\end{lemma}

\begin{proof}
In the rational envelope~\eqref{eq:env-reg}, evaluate both projected exterior-square traces on a word $w$ in simultaneous one-parameter curves~\eqref{eq:nori-curves}. At every $\mathbb F_\ell$-grid point, $w$ is a product of order-$\ell$ elements (or $1$), so both multipliers $\bar d$ equal $1$. Reducing the characteristic-$0$ equality of divided exterior-square traces on $G_B$ yields
\[
\tr \bigwedge^2 r_1(w) = \tr \bigwedge^2 r_2(w)
\]
for all $\mathbb F_\ell$-grid points $w$. Bounded-degree interpolation extends this identity to the joint derived envelope $S_{\mathrm{joint}}$. For $\ell > 28$, character independence recovers the integral weight multiplicities, so Proposition~\ref{prop:companion-triality}(1) puts both lists in~\eqref{eq:triality-lists}.

Pick finitely many regular split tests separating all embeddings of $K$. Outside finitely many primes $\ell$, these tests remain distinct modulo $\ell$. If two extensions shared the same centered weight list on $S_{\mathrm{joint}}$, then because the connected center of the joint envelope acts by scalars on each factor, their normalized polynomials would agree on all of $U$, contradicting the separating tests. Hence the two extensions carry distinct labels from~\eqref{eq:triality-lists}.

In both characteristics, the joint derived group $S_{\mathrm{joint}}$ therefore has rank $4$ and projects with finite kernel onto each rank-$4$ occurrence. Every Weyl element of $S$ lifts to the normalizer of the joint maximal torus and must preserve two distinct lists in~\eqref{eq:triality-lists}. The stabilizer of two distinct lists in $\Aut(R)$ is precisely $W(D_4)$, so $W_S\subseteq W(D_4)$. Any symplectic block would contribute a single coordinate sign change lying outside $W(D_4)$, and every orthogonal block has dimension at least $4$. Proposition~\ref{prop:8dim-blocks} therefore leaves only two possibilities for $S$: either $\SO_8$ or $\SO_4\times\SO_4$.

Finally, above the starting embedding of $K_0$, the joint derived group surjects onto the full $28$-dimensional simple group $\SO_8$. Since $S_{\mathrm{joint}}$ has rank $4$ and finite kernel to $\SO_8$, its Lie algebra is simple of dimension $28$. Every other rank-$4$ projection must therefore also have dimension $28$ and share the same adjoint action.
\end{proof}

\subsection{An orientation test for two four-dimensional blocks}\label{subsec:orientation-test}

\begin{lemma}\label{lem:pfaffian-test}
In the $\SO_4\times\SO_4$ case of Lemma~\ref{lem:diff-labels-res}, suppose one regular test fixes all eight normalized eigenvalues and a second induces a signed-weight permutation whose square is $-I$. Then $\SO_4\times\SO_4$ is excluded (in both characteristics).
\end{lemma}

\begin{proof}
Suppose for contradiction that $S = \SO_4\times\SO_4$. Since the first test fixes all eight normalized eigenvalues, the $\sigma$-semilinear map $A$ of Lemma~\ref{lem:semilinear} stabilizes each $4$-dimensional orthogonal block. Work on one such block in geometric orthonormal coordinates, and let $g$ be the test matrix divided by the full $8$-dimensional trace $T$. By~\eqref{eq:quartic}, $g$ satisfies $g^t g = b_v I$, so the matrix
\[
Z = g - b_v g^{-1}
\]
is skew-symmetric.

Because the invariant symmetric bilinear form on a simple orthogonal block is unique up to scalars, $A$ acts as coefficient conjugation $\sigma$ followed by a scalar multiple of an orthogonal isometry $M$ with $\det M = \epsilon\in\{\pm 1\}$. Since $A$ fixes $g$ and $b_v$, it fixes $Z$, and the transformation law $\Pf(M Z M^t) = (\det M)\Pf(Z)$ yields a single sign
\[
\frac{\sigma(\Pf Z)}{\Pf Z} = \epsilon \in \{\pm 1\}
\]
independent of the regular test. On the other hand, writing the two reciprocal eigenvalue pairs on this block as $(x_1,y_1)$ and $(x_2,y_2)$ with $x_i y_i = b_v$, the skew matrix $Z$ has eigenvalues $\pm(x_1-y_1)$ and $\pm(x_2-y_2)$. Taking the square root of $\det Z$ gives
\begin{equation}\label{eq:pfaffian}
\Pf Z = \pm(x_1 - y_1)(x_2 - y_2).
\end{equation}
The first test fixes $x_1,y_1,x_2,y_2$ individually and therefore fixes the right-hand side of~\eqref{eq:pfaffian}, which forces $\epsilon = +1$.

Now evaluate~\eqref{eq:pfaffian} at the second test, whose signed-weight permutation $w$ satisfies $w^2 = -I$. No pair $\{e_i,-e_i\}$ can be fixed by $w$ while squaring to $-1$ on it, so $w$ acts on the four pairs as a product of two disjoint $2$-cycles. On each $2$-cycle $(e_a \mapsto \pm e_b \mapsto -e_a)$, the product of the two signs is $-1$, so the two factors $(x_1-y_1)$ and $(x_2-y_2)$ are swapped with one sign flip. Because the $4$-dimensional block is $A$-stable, its two pairs must form one of these $2$-cycles. Hence $\sigma$ negates $(x_1-y_1)(x_2-y_2)$ in~\eqref{eq:pfaffian}, forcing $\epsilon = -1$, a contradiction. The same calculation applies verbatim over $\overline{\mathbb F}_\ell$ without descending the blocks.
\end{proof}

\section{Local tests and returns in type \texorpdfstring{$D_4$}{D4}}\label{sec:local-D4}

\subsection{One coefficient label}\label{subsec:one-label}

\begin{proposition}\label{prop:D4-one-label}
When $K=K_0$ in Theorem~\ref{thm:B}, there are infinitely many full places of $K_0$ (in both characteristics), and at every full place of large odd residue characteristic one can prescribe both~\eqref{eq:partitions} (row $r=4$) and a single transposition on the four pairs in inertia.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:companion-triality}(2), the starting member is orthogonal. Let $G_{\mathrm{ad}}$ over $k=(K_0)_u$ be the local adjoint group of Lemma~\ref{lem:local-open}. Any automorphism over $k$ provides the semilinear intertwiner of Lemma~\ref{lem:semilinear}, which preserves the vector action up to scalars by Proposition~\ref{prop:fields-K-K0}(2). Hence the local diagram action fixes the vector label, and Lemma~\ref{lem:local-orth} descends the $8$-dimensional vector algebra and its orthogonal involution to $k$.

Apply Lemma~\ref{lem:etale-squares} to the identity and to the row $r=4$ partitions $(1,3)$ and $(2,2)$ in~\eqref{eq:partitions}, where the permutation field is the splitting field of the quartic $C_v$ in~\eqref{eq:quartic}. This yields a single local Galois element realizing all three tests simultaneously via Lemma~\ref{lem:local-open}. By Chebotarev over $K_0$, infinitely many places realize this triple of tests, and Proposition~\ref{prop:8dim-blocks} forces fullness in both characteristics outside finitely many primes.

At any subsequent full place of large odd residue characteristic, take the étale algebra
\[
A = k' \times k \times k, \qquad c = (1,\, u_1,\, u_2),
\]
where $k'/k$ is ramified quadratic and $u_1,u_2\in k^\times\setminus k^{\times 2}$ satisfy $u_1 u_2\in\delta k^{\times 2}$. Lemma~\ref{lem:etale-squares} then prescribes a single transposition on the four pairs in inertia.
\end{proof}

\subsection{The three lists over the adjoint field}\label{subsec:three-lists}

Assume $K\ne K_0$ for the rest of \S\ref{sec:local-D4}. At a test, let $t$ denote root-lattice evaluation from a simply connected torus lift in the starting full row. The $24$ root values of $R$ are the nonconstant entries of the exterior-square spectrum divided by $d_v$, and for each label $A\in\{A_0,A_+,A_-\}$ the trace-normalized list is
\begin{equation}\label{eq:three-lists}
x_\omega = \frac{t(\omega - \omega_0)}{\sum_{\nu\in A} t(\nu - \omega_0)}
\qquad (\omega,\omega_0\in A).
\end{equation}
Since $\omega-\omega_0\in Q(R)$, $\omega_0$ cancels; thus root values determine all three lists without extracting $\sqrt{d_v}$, and ratios of distinct nonopposite entries in any list recover the root values.

\begin{lemma}\label{lem:three-lists-K0}
Impose the open conditions that the $24$ root values are distinct and $\ne 1$ with no extra product/inverse relations, all three denominators in~\eqref{eq:three-lists} are nonzero, each list has $8$ distinct entries, and the three unordered lists are pairwise distinct. Then the degree-$24$ polynomial of root values lies in $K_0[X]$, global conjugation transfers this description to every embedding of $K_0$, every Galois map between rows acts as an isometry of $R$ permuting~\eqref{eq:three-lists} compatibly with extensions to $K$, and over the normal closure of $K$ the Galois action lands in $W(D_4)$ of order $192$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:D4-fields}, all extensions of a fixed embedding of $K_0$ share the same exterior-square weight list, and the divided exterior-square action is trivial on the connected center. Dividing the common exterior-square characteristic polynomial by $(X-1)^4$ therefore produces a monic degree-$24$ polynomial
\[
Q_v(X) = \prod_{\alpha\in R} \big(X - t(\alpha)\big) \in K_0[X].
\]
Because all entries are algebraic over $K_0$, conjugation over $\mathbb Q$ carries $Q_v(X)$ and~\eqref{eq:three-lists} to every embedding of $K_0$. Any Galois map between rows preserves inverses and sums in $R$, so it acts as an isometry in $\Aut(R)$ (\S\ref{subsec:demicube}) and permutes~\eqref{eq:three-lists} through the induced label permutation in $S_3$. On the selected labels this matches the action on extensions to $K$, which fixes the permutation of all three labels. Since the three lists~\eqref{eq:three-lists} are distinct, fixing all $24$ root values fixes every $K$-extension, confining the Galois action over the normal closure of $K$ to $\ker(\Aut(R)\to S_3) = W(D_4)$ of order $192$.
\end{proof}

\subsection{Finding an order-three element at the starting place}\label{subsec:order-three}

\begin{proposition}\label{prop:D4-order-three}
When $K\ne K_0$, there exists a good test and a local Galois element at the starting place acting on $R$ with order $3$ inside $W(D_4)$. Consequently, infinitely many places of $K_0$ split completely in $K$ are full in both characteristics with split local integral model (\S\ref{sec:integral-models}).
\end{proposition}

\begin{proof}
Put $k_0 = (K_0)_u$ and let $G_{\mathrm{ad}}$ over $k_0$ be the common local adjoint group of Lemmas~\ref{lem:diff-labels-res} and~\ref{lem:local-open}. Write $k$ for the completion of $K$ at a place above $u$, so $[k:k_0]\le 3$ and the initial label is fixed over $k$ (Lemma~\ref{lem:semilinear}).

\emph{Case 1: the local diagram action fixes some label.} Use vector coordinates for that label and apply the $(1,3)$ construction of Lemma~\ref{lem:etale-squares}. A local Galois element inducing a $3$-cycle on the four pairs lies in $W(B_4)$. Since $|W(B_4)| = 384$ has $3$-adic valuation $1$, its $3$-primary part has order $3$ and fixes that label (whose diagram stabilizer has order $2$), so it lies in $W(D_4)$.

\emph{Case 2: the local diagram action is transitive.} Then $G_{\mathrm{ad}}$ is quasi-split over $k_0$~\cite[Proposition~5.5.8]{Sc}. With simple roots
\[
\alpha_1 = e_1 - e_2, \qquad \beta = e_2 - e_3, \qquad \alpha_3 = e_3 - e_4, \qquad \alpha_4 = e_3 + e_4,
\]
the diagram action fixes both the central root $\beta$ and the sum of all four simple roots $\gamma = \alpha_1+\beta+\alpha_3+\alpha_4 = e_1+e_3$. Successive brackets of the pinned $\beta$-vector with the three commuting outer root vectors yield nonzero fixed root vectors for $\pm\gamma$. Since $\langle\beta,\gamma\rangle = -1$, these roots generate a split $\mathfrak{sl}_3 \subset \Lie(G_{\mathrm{ad}})$ over $k_0$. Here $e_1,-e_3,-e_2$ restrict to the standard $3$-dimensional representation and $e_4$ restricts to $0$, so the $8$-dimensional vector module (and by symmetry all three eights) splits as
\[
V_0|_{\mathfrak{sl}_3} \simeq 3 \oplus 3^\vee \oplus 1^2.
\]
Pick a cubic extension $A/k_0$ staying cubic over $k$ (unramified unless $k$ itself is the unramified cubic, in which case take an Eisenstein cubic), and let a generic trace-zero $b\in A$ (with distinct nonzero conjugate squares) act on the $3$-dimensional summand inside $\mathfrak{sl}_3(k_0)$. The resulting element $X_0\in\Lie(G_{\mathrm{ad}})(k_0)$ has three opposite eigenvalue pairs and two zeros on $V_0$. Since only $e_4$ vanishes on $X_0$, no root of $D_4$ vanishes on $X_0$, so $X_0$ is regular semisimple in $\mathfrak{so}_8$ and its centralizer is a maximal $k_0$-torus $T\subset G_{\mathrm{ad}}$. Over $k$, the three nonzero pairs permute like the embeddings of $A$, giving an element whose $3$-primary part has order $3$ in $W(D_4)$. Replacing $X_0$ by a generic element $X\in\Lie(T)(k_0)$ separates all eigenvalues and enforces Lemma~\ref{lem:three-lists-K0}.

Realize this test by Lemma~\ref{lem:local-open}. In every label, the kernel of $W(D_4)\to S_4$ on unsigned opposite pairs has order $8$, so an order-$3$ element of $W(D_4)$ acts with cycle type $(3,1)$ on the four pairs in \emph{every} label while fixing all three labels. By Lemma~\ref{lem:three-lists-K0} and Chebotarev over $K_0$, infinitely many places split completely in $K$ realize this action. Because a $3$-cycle cannot preserve a partition into two pairs (even if it swapped them), Proposition~\ref{prop:8dim-blocks} and Lemma~\ref{lem:diff-labels-res} give full $\SO_8$ in both characteristics outside finitely many primes. Fixing two distinct labels makes the local diagram action trivial, so the integral model of \S\ref{sec:integral-models} is split at every such place.
\end{proof}

\subsection{Return powers for arbitrary residue degrees}\label{subsec:return-powers}

At an unramified rational prime, around a Frobenius cycle of length $f$ on embeddings of $K_0$, the return on $R$ is an isometry $g\in W(D_4)h\subset\Aut(R)$ whose diagram permutation is the action of $\operatorname{Frob}^f$ on the selected labels. For a place of $K$ above this cycle whose label has orbit length $s\in\{1,2,3\}$ under $g$, the local test uses $g^s$.

\begin{lemma}\label{lem:D4-returns}
For each $s\in\{1,2,3\}$, the prescribed coset $W(D_4)h\subset\Aut(R)$ contains two elements whose $s$th powers force fullness in both characteristics via Proposition~\ref{prop:8dim-blocks} or Lemma~\ref{lem:pfaffian-test}:
\begin{enumerate}
\item[$s=1$:] an unsigned identity and an unsigned $4$-cycle in vector coordinates (with signs adjusted for parity).
\item[$s=2$:] in vector coordinates for the label fixed by the diagram transposition (coset = odd signed permutations), a single sign change ($g^2=I$) and a $4$-cycle with one sign change ($g^4=-I$, so $(g^2)^2=-I$).
\item[$s=3$:] identifying $\mathbb R^4\simeq\mathbb H$ via $1,i,j,k$, left multiplication $L_q$ by $q=(-1+i+j+k)/2$ (order-$3$ isometry of $R$ since $q^2+q+1=0$, cycling the three labels; pick $q^{\pm 1}$ for the direction) gives $L_q^3=I$, while right multiplication $R_i:(1,i,j,k)\mapsto(i,-1,-k,j)$ lies in $W(D_4)$, commutes with $L_q$, and satisfies $R_i^2=-I$, so $(L_q R_i)^3=R_i^3=-R_i$ has square $-I$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $s=1$, Proposition~\ref{prop:8dim-blocks} applies directly. For $s=2$ and $s=3$, Lemma~\ref{lem:diff-labels-res} reduces the possibilities to $\SO_8$ or $\SO_4\times\SO_4$ (essential here since transitivity on pairs need not survive raising to the $s$th power), and the two elements give $g^s=I$ and $(g^s)^2=-I$, excluding $\SO_4\times\SO_4$ by Lemma~\ref{lem:pfaffian-test}.
\end{proof}

\section{Natural density at every coefficient choice}\label{sec:density}

We prove a single density theorem covering all preceding cases, including rational primes with no degree-$1$ place in the coefficient fields. Throughout, we use Proposition~\ref{prop:local-model} (\S\ref{sec:integral-models}) at sufficiently large full places; its proof uses only fullness at that single place and does not depend on this section.

\subsection{Finite actions and one embedding}\label{subsec:finite-actions}

Fix a finite Galois extension $M/\mathbb Q$ containing the normal closure of $K$ (or of $K_0$ in Theorem~\ref{thm:C}), allowing finite Galois enlargement. Call an embedding $K_0\hookrightarrow M$ a \emph{row} ($h=[K_0:\mathbb Q]$ rows) and a good test with its conjugate data across all rows a \emph{column}. Over $M$, each entry carries the permutation group $Q$ of Table~\ref{tab:perm-groups} (projecting $E_6$ isometries to $W$ via~\eqref{eq:aut-E6}; over $K_0$ the group lies in $Q$ except in the last row, where it lies in $\Aut(R)$ with a prescribed label permutation). All tests in one column satisfy the conjugation-invariant generic open conditions.

\begin{table}[t]
\centering
\caption{Finite configurations and permutation groups $Q$ over $M$ in \S\ref{sec:density}.}
\label{tab:perm-groups}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Case & Finite configuration & $Q$ \\
\midrule
Half-spin & Unoriented axes & $S_r$ \\
$E_6,\,E_7$ & Roots, modulo the central sign in~\eqref{eq:aut-E6} for $E_6$ & $W$ \\
$G_2,\,E_8$ & Nonzero weights & $W$ \\
Eight, $K=K_0$ & Four pair sums & $S_4$ \\
Eight, $K\ne K_0$ & Roots with all labels fixed & $W(D_4)$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:single-row-QN}
For every $N\ge 1$, there exist $N$ columns whose joint Galois group over $M$ on one designated row equals $Q^N$ (and hence on each individual row by conjugation).
\end{proposition}

\begin{proof}
We proceed by induction on $N$. Let $M'$ be a finite Galois extension of $\mathbb Q$ containing $M$ and the normal closures of all previous column fields. Select fresh full places of the designated row (\S\S\ref{sec:half-spin}--\ref{sec:local-D4}) lying above distinct large odd rational primes that are unramified in $M'$ (for the inertia prescriptions below). Using Lemma~\ref{lem:local-open}, we enforce finitely many simultaneous local prescriptions on a single new test and study its relative Galois group
\[
H_{\mathrm{rel}} = \Gal(M' F_{\mathrm{new}} / M') \subseteq Q
\]
over $M'$:
\begin{itemize}
\item \emph{Axes and four pair sums ($Q=S_r$ or $S_4$).} At two unramified full places, prescribe the two partitions in the applicable row of~\eqref{eq:partitions}. The $(1,r-1)$ cycle forces $\Gal(K_0 F_{\mathrm{new}}/K_0)$ to be $2$-transitive. At a third full place unramified in $M'$, prescribe a ramified transposition in inertia (Propositions~\ref{prop:first-full-halfspin} and~\ref{prop:D4-one-label}). Because inertia fixes $M'$, the normal subgroup $H_{\mathrm{rel}}\trianglelefteq \Gal(K_0 F_{\mathrm{new}}/K_0)$ contains a transposition; by $2$-transitivity and normality, $H_{\mathrm{rel}}$ contains all transpositions, so $H_{\mathrm{rel}} = S_r$ (or $S_4$).
\item \emph{Exceptional types ($Q=W$).} Using split local models (\S\ref{subsec:exc-tori}, Proposition~\ref{prop:local-model}, Proposition~\ref{prop:first-full-zero}), prescribe every conjugacy class of $W$ as an unramified Frobenius action at distinct full places. By the Burnside fixed-point argument of Proposition~\ref{prop:zero-full}, the Galois group over $K_0$ equals all of $W$. At an additional full place unramified in $M'$ (two places, one per root length, in type $G_2$), prescribe a ramified quadratic action by a root reflection. Since inertia fixes $M'$, the normal subgroup $H_{\mathrm{rel}}\trianglelefteq W$ meets every reflection conjugacy class and therefore equals $W$.
\item \emph{Triality with $K\ne K_0$ ($Q=W(D_4)$).} Work at split full places supplied by Proposition~\ref{prop:D4-order-three}, and fix one extension to $K$ so every prescription uses the same vector label. Using \S\ref{subsec:exc-tori}, prescribe four unramified elements in $W(D_4)$: positive cycles of types $(4)$, $(3,1)$, $(2,1,1)$ together with a double sign flip on the identity permutation. Every element fixes all three labels. Their unsigned images generate $S_4$, and conjugates of the double sign flip generate all even sign changes, so the Galois group over the normal closure of $K$ equals $W(D_4)$. At a fifth split full place unramified in $M'$, prescribe a ramified quadratic action by a root reflection. Because $M'$ fixes all labels and the $W(D_4)$-conjugates of one reflection generate $W(D_4)$, we obtain $H_{\mathrm{rel}} = W(D_4)$.
\end{itemize}
In each case the new column realizes $Q$ over $M'$, completing the induction.
\end{proof}

\subsection{Completely split auxiliary primes and joint openness}\label{subsec:split-aux}\label{subsec:joint-open}

\begin{lemma}\label{lem:split-joint-open}
There exist infinitely many rational primes $\ell$ split completely in $M$ (allowing any finite Galois enlargement of $M$) at which every occurrence is full in both characteristics. At every such prime, choosing one adjoint projection per embedding of $K_0$, the compact joint image of $G_L$ is open in the product $\prod_{\tau:K_0\hookrightarrow\mathbb Q_\ell} G_{\mathrm{ad},\tau}(\mathbb Q_\ell)$. Consequently, adjoint traces also generate $K_0$ for $V_7$.
\end{lemma}

\begin{proof}
Fix $N\ge 1$ and let $M_N/M$ be the joint column extension built from $N$ columns via Proposition~\ref{prop:single-row-QN}. Choose a uniform random element of $\Gal(M_N/M)$. Because all labels are fixed over $M$, we ask in each of the $h$ rows for the sufficient fullness events of \S\S\ref{sec:half-spin}--\ref{sec:local-D4}:
\begin{itemize}
\item $\{1,\ (r),\ (r-1,1)\}$ on axes in the half-spin cases;
\item $\{1,\ \text{order }9\}$ in $E_6$ and $\{\text{order }14,\ \text{order }18\}$ in $E_7$;
\item every conjugacy class of $W$ in $G_2$ and $E_8$;
\item $\{1,\ (4)\}$ for one $8$-dimensional label, or an order-$3$ element of $W(D_4)$ when $K\ne K_0$.
\end{itemize}
Let $c$ be the number of required events per row. Within each row, the $N$ column coordinates are independent and uniform in $Q$. By the union bound over the $h$ rows and $c$ events, the probability that some row misses some required event is bounded by
\begin{equation}\label{eq:union-split}
h c (1 - 1/|Q|)^N < 1 \qquad (N\gg 1).
\end{equation}
The event that every row realizes all required classes is invariant under conjugation in $\Gal(M_N/\mathbb Q)$. Applying Chebotarev for large $N$ therefore produces infinitely many rational primes $\ell$ split completely in $M$ at which every occurrence is full in both characteristics.

At any such prime $\ell$, each individual adjoint projection is open in $G_{\mathrm{ad},\tau}(\mathbb Q_\ell)$ by Lemma~\ref{lem:local-open}. Let $\mathcal G \subseteq \prod_\tau G_{\mathrm{ad},\tau}$ be the connected algebraic monodromy group of the joint adjoint representation over $\overline{\mathbb Q}_\ell$. Because each factor is simple adjoint in characteristic $0$, the simple ideals of $\Lie(\mathcal G)$ project onto the factors, and any ideal mapping onto two distinct factors $\tau_1\ne\tau_2$ defines the graph of an algebraic isomorphism
\[
\psi : G_{\mathrm{ad},\tau_1} \xrightarrow{\;\sim\;} G_{\mathrm{ad},\tau_2}.
\]
Such an isomorphism would force the adjoint traces at $\tau_1$ and $\tau_2$ to coincide identically on $G_L$, contradicting~\eqref{eq:adj-trace}, \eqref{eq:K0-D4}, or (in Theorem~\ref{thm:C}, where $\operatorname{Out}(G)=1$) Proposition~\ref{prop:envC-ambient}(1). Hence $\mathcal G = \prod_\tau G_{\mathrm{ad},\tau}$.

Let $\mathfrak l \subseteq \bigoplus_\tau \Lie(G_{\mathrm{ad},\tau})(\mathbb Q_\ell)$ be the $\mathbb Q_\ell$-Lie algebra of the compact joint image of $G_L$. Because $\mathfrak l$ is invariant under the compact image and that image is Zariski dense in $\prod_\tau G_{\mathrm{ad},\tau}$, $\mathfrak l$ is an ideal of the product Lie algebra. By individual openness, $\mathfrak l$ surjects onto every simple factor, so $\mathfrak l$ equals the full product Lie algebra and the compact joint image is open. Finally, if two distinct embeddings of $K_0$ agreed on $\tr_{\mathrm{ad}} = a_2 - a_1$ for $V_7$ at all split tests, Zariski density would equate $a_2 - a_1$ on two independent factors of the open product, contradicting nonconstancy on the geometric torus.
\end{proof}

\subsection{All splitting types}\label{subsec:all-splitting}

\begin{theorem}\label{thm:density-one}
In Theorems~\ref{thm:A}, \ref{thm:B}, and~\ref{thm:C}, there exists a set $\mathcal L$ of rational primes of natural density $1$ such that at every coefficient choice above every $\ell\in\mathcal L$, both the characteristic-$0$ and geometric residual actions are full and strongly irreducible (and irreducible over $M_\ell(F)$).
\end{theorem}

\begin{proof}
We rebuild $N$ columns with joint independence across all $h$ rows simultaneously. For each local prescription of Proposition~\ref{prop:single-row-QN}, choose a fresh rational prime completely split in $M'$ where every occurrence is full (Lemma~\ref{lem:split-joint-open}), and fix an embedding of $M'$ to index the $h$ rows. Using joint openness (Lemma~\ref{lem:split-joint-open}) together with Lemma~\ref{lem:local-open}, impose the prescription of Proposition~\ref{prop:single-row-QN} on one designated row while enforcing trivial inertia (via unramified tori or rational square decompositions) and trivial unramified action on the remaining $h-1$ rows. Inside $\Gal(\cdot/M')$, the subgroup supported on the designated row is normalized by its row stabilizer and contains the prescribed inertia elements, so it generates $Q$ on that single row. Conjugating globally over $\mathbb Q$ fills all $h$ rows independently, yielding
\[
\Gal(M_N/M) \cong Q^{hN}
\]
for the joint column extension $M_N/M$.

Now choose a uniform random element $\gamma\in\Gal(M_N/\mathbb Q)$ and condition on its restriction $\tau\in\Gal(M/\mathbb Q)$. On the coset $\tau\cdot\Gal(M_N/M)$, each column maps the configuration on row $i$ isomorphically to row $\tau(i)$. Multiplying a fixed lift by independent elements of $Q^{hN}$ makes all row-to-row transitions independent and uniform in their respective groups or cosets. Around any $\tau$-cycle of length $f$ (corresponding to a place of $K_0$ of residue degree $f$), the return product
\[
g_k = \gamma_k(\tau^{f-1}(i)) \cdots \gamma_k(\tau(i))\gamma_k(i) \qquad (1\le k\le N)
\]
is therefore independently uniform in its coset across the $N$ columns. As verified in \S\ref{subsec:transitivity}, \S\ref{subsec:two-orders}, \S\ref{subsec:zero-datum} (Proposition~\ref{prop:zero-full}), and Lemma~\ref{lem:D4-returns}, every required return event (including survival under squaring in half-spin and $E_6$, and the two elements for each $s\in\{1,2,3\}$ in Lemma~\ref{lem:D4-returns}) occurs with conditional probability at least $1/|Q|$ in each column.

Set $b = [K:\mathbb Q]$ in the regular cases and $b = h$ in Theorem~\ref{thm:C}, and let $c$ be the event count per place from~\eqref{eq:union-split} (with $c=2$ for multi-label triality). Applying the union bound over all places and Chebotarev to this conjugation-invariant condition shows that, after excluding finitely many primes depending on $N$ (for ramification, test characteristics, denominators, collisions, and small-characteristic bounds), the upper natural density of rational primes where some occurrence fails is at most
\begin{equation}\label{eq:upper-density}
b c (1 - 1/|Q|)^N.
\end{equation}
Letting $N\to\infty$ proves that simultaneous fullness holds on a set $\mathcal L$ of rational primes of natural density $1$, with no countable intersection of density-one sets required. Lemma~\ref{lem:solvable-irred} supplies all irreducibility assertions, and Proposition~\ref{prop:companion-triality} supplies the companion labels and common adjoint action in Theorem~\ref{thm:B}.
\end{proof}

\section{Individual integral models}\label{sec:integral-models}

\begin{proposition}\label{prop:local-model}
Fix a sufficiently large unramified place $u$ of $K_0$ where all the initial occurrences over $u$ have the asserted full actions in characteristic zero and on the geometric residual curve groups. In the regular cases there is an adjoint model $H_u$ over $\mathcal O_u$, split over a finite unramified extension, with simply connected cover $C_u$. It realizes the adjoint image of $G_B$ integrally. Occurrences over a common embedding of $K_0$ are matched by the unique adjoint isomorphism on that image. The local diagram action permutes the selected labels as it permutes the extensions to $K$; if the diagram action is trivial, the model is split. In Theorem~\ref{thm:C} the entire normalized representation on $G_F$ has a split integral model in its stated linear action.
\end{proposition}

Here sufficiently large only excludes a fixed finite set, and no assumption at other places above the rational prime is needed. We prove Proposition~\ref{prop:local-model} together with the properties of its residual Lie representation used in \S\ref{sec:simultaneous}.

To lift the reduced Lie bracket in \S\ref{subsec:lifting-bracket}, we isolate the representation-theoretic uniqueness properties of the saturated Lie lattice and the invariant alternating products in the following lemma, whose case-by-case verification is carried out in Appendix~\ref{app:uniqueness}.

\begin{lemma}\label{lem:adj-unique}
Under the hypotheses of Proposition~\ref{prop:local-model}, let $u\mid\ell$ be a sufficiently large unramified place of $K_0$.
\begin{enumerate}
\item In Theorems~\ref{thm:A} and~\ref{thm:B}, choose a finite unramified Galois extension of $\mathbb Q_\ell$ defining the occurrence and the coefficient embeddings in use, with integer ring $\mathcal O$, stable lattice $T$, and derived Lie algebra $\mathfrak s$, and define the saturated bracket-closed Lie lattice
\begin{equation}\label{eq:sat-lie}
\mathfrak t = \mathfrak s \cap \End_{\mathcal O}(T).
\end{equation}
Then the reduction $\mathfrak t/\ell\mathfrak t$ injects into $\End(T/\ell T)$ and coincides, bracket included, with the Lie algebra of the geometric residual curve group.
\item In Theorem~\ref{thm:C}, the normalized linear representation descends to a stable $\mathcal O_u$-lattice $T$ over $k=(K_0)_u$. For the adjoint actions of $G_2$ and $E_8$, there is a primitive integral alternating bracket $\beta:\bigwedge^2 T\to T$ whose reduction over the geometric residue field is isomorphic to the split Lie bracket; for the $7$-dimensional minimal representation $V_7$ of $G_2$, there is a primitive integral cross product giving a split composition algebra structure on $\mathcal O_u\oplus T$ whose automorphism group is the split integral $G_2$, and its Lie lattice reduces to the adjoint Lie algebra of the geometric residual curve group.
\end{enumerate}
\end{lemma}

\subsection{Lifting the bracket}\label{subsec:lifting-bracket}

\begin{lemma}\label{lem:bracket-lift}
For all sufficiently large $\ell$, each Lie lattice in Lemma~\ref{lem:adj-unique} becomes isomorphic over a finite unramified extension of $(K_0)_u$ to the split Chevalley Lie lattice $\mathfrak c$, its bracket-automorphism group scheme coincides with the automorphism scheme of the split adjoint Chevalley group, and the residual images of $P$, $\Delta_B$ (or $\Delta_F$ in Theorem~\ref{thm:C}) act absolutely irreducibly on the reduced Lie lattice.
\end{lemma}

\begin{proof}
After a finite extension of the residue field, the reduction of each Lie lattice in Lemma~\ref{lem:adj-unique} is isomorphic to the split Chevalley Lie algebra $\mathfrak c_{\overline{\mathbb F}_\ell}$. Consider the integral Chevalley--Eilenberg cochain complex
\[
C^1(\mathfrak c,\mathfrak c) \xrightarrow{\;d^1\;} C^2(\mathfrak c,\mathfrak c) \xrightarrow{\;d^2\;} C^3(\mathfrak c,\mathfrak c).
\]
Outside finitely many primes $\ell$, the matrix minors for the characteristic-$0$ ranks of $d^1$ and $d^2$ stay nonzero modulo $\ell$, so Whitehead's second lemma~\cite{Wh} yields
\[
H^2(\mathfrak c_{\overline{\mathbb F}_\ell}, \mathfrak c_{\overline{\mathbb F}_\ell}) = 0.
\]
Pick an $\mathcal O$-linear lift of the residual isomorphism so that the transported bracket $[\cdot,\cdot]'$ agrees with $[\cdot,\cdot]$ modulo $\ell^j$ ($j\ge 1$), and define
\[
\omega(x,y) = \frac{[x,y]' - [x,y]}{\ell^j} \bmod \ell.
\]
Linearizing the Jacobi identity for $[\cdot,\cdot]'$ modulo $\ell^{j+1}$ shows $\omega\in Z^2(\mathfrak c_{\overline{\mathbb F}_\ell},\mathfrak c_{\overline{\mathbb F}_\ell})$. Since $H^2=0$, some $A\in\End(\mathfrak c_{\overline{\mathbb F}_\ell})$ satisfies $d^1(A)=-\omega$; modifying the basis by $1+\ell^j\tilde A$ adds the coboundary
\[
(x,y) \longmapsto [Ax,y] + [x,Ay] - A[x,y]
\]
at level $\ell^j$ and aligns the brackets modulo $\ell^{j+1}$. Since $\ell$ stays a uniformizer in an unramified extension, $\ell$-adic iteration lifts the isomorphism integrally.

Differentiation gives a group-scheme homomorphism from the automorphism scheme of the split adjoint Chevalley group (extended by diagram automorphisms, split by a pinning~\cite[Theorem~7.1.9]{Con}) into $\underline{\Aut}_{\mathrm{Lie}}(\mathfrak c)$:
\[
\underline{\Aut}(H_{\mathrm{split}}) \longrightarrow \underline{\Aut}_{\mathrm{Lie}}(\mathfrak c).
\]
In characteristic $0$, any bracket automorphism normalizes $\mathfrak c$ and the connected adjoint group, and conjugation recovers its differential since $Z(\mathfrak c)=0$. Smoothness and trivial kernel make this an isomorphism in characteristic $0$. By finite presentation, its inverse spreads out away from finitely many primes, with inner automorphisms lifting uniquely to the simply connected cover and pinned diagram automorphisms lifting via the pinning. Once split over the unramified extension, the generic adjoint action has trivial diagram component and lands in the integral adjoint group.

By Lemma~\ref{lem:adj-unique} (proved in Appendix~\ref{app:uniqueness}), the order-$\ell$ curves act on the reduced Lie lattice via the adjoint action of the residual curve group. Interpolation shows that this action is already absolutely irreducible on $P$ (the geometric adjoint module is simple by \S\ref{subsec:transitivity}), and Lemma~\ref{lem:solvable-irred} applied to $[P,P]$ (raising the bound on $\ell$ if needed) gives absolute irreducibility on $\Delta_B$ (or $\Delta_F$ in Theorem~\ref{thm:C}).
\end{proof}

\subsection{Descent and diagram action}\label{subsec:descent-diagram}

\begin{proof}[Proof of Proposition~\ref{prop:local-model}]
Consider two full initial occurrences inducing the same embedding of $K_0$. Their adjoint traces agree on a dense subset of $G_B$ by~\eqref{eq:adj-trace} or~\eqref{eq:K0-D4} (and in Theorem~\ref{thm:C}, their normalized polynomials agree on $G_F$). By continuity and Brauer--Nesbitt, their adjoint representations are equivalent. Conjugating Zariski closures produces a unique algebraic group isomorphism matching their dense adjoint images, and its differential preserves Lie brackets. By uniqueness and Galois descent, this isomorphism is defined over a common finite unramified extension and lifts uniquely to the simply connected covers; if two distinct embeddings induce the same place $u$, we apply local coefficient conjugation first.

Because the reduced adjoint representation is absolutely irreducible, Nakayama's lemma implies that any two invariant Lie lattices are homothetic. Each Lie lattice equals its own bracket span:
\[
[\mathfrak t, \mathfrak t] = \mathfrak t,
\]
as follows from residual perfectness $[\mathfrak c_{\overline{\mathbb F}_\ell}, \mathfrak c_{\overline{\mathbb F}_\ell}] = \mathfrak c_{\overline{\mathbb F}_\ell}$ and Nakayama's lemma. Comparing bracket spans forces the homothety factor to be an $\mathcal O$-unit, so Lemma~\ref{lem:bracket-lift} turns the bracket isomorphism into an integral isomorphism of adjoint group schemes.

Now apply this comparison to the Galois conjugates of a single occurrence over a finite unramified splitting extension of $(K_0)_u$. Uniqueness forces the $1$-cocycle condition, so finite étale descent yields an unramified adjoint model $H_u$ and its simply connected cover $C_u$ over $\mathcal O_u$, with the adjoint image of $G_B$ lying in $H_u(\mathcal O_u)$ and matching Lemma~\ref{lem:local-open} on the dense image. In a full group, a diagram automorphism fixing a label preserves its normalized polynomial functions, whereas swapping distinct labels in~\eqref{eq:halfspin-weights}, $E_6$, or~\eqref{eq:triality-lists} changes them by Proposition~\ref{prop:fields-K-K0}(2). The local diagram action therefore permutes the selected labels in the same way that it permutes extensions of $u$ to $K$. In particular, it fixes the single selected label in $D_4$ when $K=K_0$, is uniquely determined whenever at least two labels are selected, and is trivial in Theorem~\ref{thm:C}.

Once the diagram action is fixed, isomorphisms realizing that diagram action form a smooth $H_u$-torsor trivialized over an unramified extension. By Lang's theorem~\cite{La}, its special fiber admits a $\kappa_u$-point, which lifts to an $\mathcal O_u$-point by smoothness. Thus $H_u$ is the unramified pinned form, and it is split whenever the diagram action is trivial. In Theorem~\ref{thm:C}, bracket automorphisms (together with Appendix~\ref{subsec:adj-octonion} for $V_7$) identify the normalized lattices with split integral models.
\end{proof}

\section{From local groups to the simultaneous image}\label{sec:simultaneous}

\subsection{Finite images and simultaneous logarithms}\label{subsec:finite-logs}

Start with the density-one set $\mathcal L$ from Theorem~\ref{thm:density-one}, omitting finitely many further primes as needed below. Put $D=B$ in the regular cases and $D=F$ in Theorem~\ref{thm:C}, and define
\[
H_u^+ = \im\big(C_u(\mathcal O_u) \longrightarrow H_u(\mathcal O_u)\big).
\]
By smooth lifting, $H_u^+$ surjects onto $\im(C_u(\kappa_u)\to H_u(\kappa_u))$ over the residue field $\kappa_u$. Because the central isogeny $C_u\to H_u$ has degree prime to $\ell$, étale lifting at the identity identifies the two principal congruence kernels:
\[
\ker\big(C_u(\mathcal O_u)\to C_u(\kappa_u)\big) \xrightarrow{\;\sim\;} \ker\big(H_u(\mathcal O_u)\to H_u(\kappa_u)\big).
\]
Hence $H_u^+$ contains the entire principal congruence kernel of $H_u(\mathcal O_u)$, and the quotient $H_u(\mathcal O_u)/H_u^+$ embeds into the abelian group $H^1(\kappa_u,Z)$ of prime-to-$\ell$ order, where $Z = Z(C_u)$. By~\cite[Theorems~5, 34 and Corollary to Lemma~64]{Ste}, for all sufficiently large $\ell$ the finite groups $C_u(\kappa_u)$ (whether split or twisted, including triality) are generated by unipotent elements, have nonabelian simple adjoint quotients, and satisfy $Z(C_u(\kappa_u)) = Z(\kappa_u)$. Since any abelian quotient of $C_u(\kappa_u)$ is generated by $\ell$-elements while factoring through the prime-to-$\ell$ center, $C_u(\kappa_u)$ is perfect and its adjoint image equals $H_u(\kappa_u)^+$.

\begin{proposition}\label{prop:sim-nori}
For each $\ell\in\mathcal L$ outside a finite set, let $\mathcal H = \prod_{u\mid\ell}\operatorname{Res}_{\kappa_u/\mathbb F_\ell}(H_u)_{\kappa_u}$ with Lie algebra $\mathfrak h$ ($\dim_{\mathbb F_\ell}\mathfrak h = d[K_0:\mathbb Q]$), and let $\Gamma_\ell\subset\mathcal H(\mathbb F_\ell)$ be the simultaneous adjoint image of $G_D$. Then
\begin{equation}\label{eq:nori-sim}
\Gamma_\ell^+ = \mathcal H(\mathbb F_\ell)^+
= \prod_{u\mid\ell} \im\big(C_u(\kappa_u) \longrightarrow H_u(\kappa_u)\big),
\end{equation}
which coincides with the reduction of the adjoint image of $\Delta_D$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:bracket-lift}, each geometric summand of $\mathfrak h_{\overline{\mathbb F}_\ell}$ indexed by the residue embeddings of $K_0$ is a simple $\Gamma_\ell$-module. Pick finitely many good Frobenius classes whose adjoint traces generate $K_0/\mathbb Q$ via~\eqref{eq:adj-trace}, \eqref{eq:K0-D4}, or Lemma~\ref{lem:split-joint-open} (normalized traces in the adjoint cases), and drop the finitely many primes dividing their residue characteristics, denominators, or norms of nonzero differences of distinct conjugates. For all remaining $\ell$, the reduced traces distinguish all $[K_0:\mathbb Q]$ residue embeddings, including distinct embeddings above the same unramified place $u$, so the geometric simple summands of $\mathfrak h_{\overline{\mathbb F}_\ell}$ are pairwise nonisomorphic.

Identify $\mathfrak h$ with its image under the adjoint differential, and set
\[
\mathfrak L = \spn_{\mathbb F_\ell}\big\{\log y : y\in\Gamma_\ell,\ \ord(y)=\ell\big\}.
\]
We first verify that $\mathfrak L\subseteq\mathfrak h$. Pass to a geometric splitting field and lift any simultaneous order-$\ell$ element $y\in\Gamma_\ell$ to the joint finite image carrying one original residual action per place. Taking its $\ell$-primary part as in \S\ref{subsec:envelope} produces a truncated curve~\eqref{eq:nori-curves} acting on the reduced Lie lattice via conjugation on~\eqref{eq:sat-lie}, via the bracket, or via conjugation on octonion endomorphisms in the case of $V_7$. Bounded-degree polynomial interpolation over $\mathbb F_\ell$ identifies this action with the adjoint curve in $\mathcal H$ for large $\ell$. Differentiating at $t=0$ and descending back to $\mathbb F_\ell$ yields $\mathfrak L\subseteq\mathfrak h$.

Next, $\mathfrak L$ is $\Gamma_\ell$-stable. Because the original order-$\ell$ curves generate each factor, the central kernel of the adjoint projection has order prime to $\ell$, and order-$\ell$ elements lift by taking $\ell$-primary parts, $\mathfrak L_{\overline{\mathbb F}_\ell}$ projects nontrivially onto every geometric simple summand of $\mathfrak h_{\overline{\mathbb F}_\ell}$. Pairwise nonisomorphism of these simple summands forces $\mathfrak L = \mathfrak h$. The smooth connected algebraic subgroup of $\mathcal H$ generated by the simultaneous curves therefore has Lie algebra $\mathfrak h$ and must equal $\mathcal H$. Nori's theorem~\cite{No} (in the form~\cite[Theorem~2.9(i)]{Hu}) yields~\eqref{eq:nori-sim}. Finally, since the right-hand side of~\eqref{eq:nori-sim} is perfect and $H_u(\kappa_u)/H_u(\kappa_u)^+$ is abelian, the reduction of the adjoint image of $\Delta_D$ coincides with~\eqref{eq:nori-sim}.
\end{proof}

\subsection{Congruence layers and distinct residue characteristics}\label{subsec:congruence}\label{subsec:distinct-char}

\begin{proposition}\label{prop:sim-adj-product}
Set $A_\ell = \prod_{u\mid\ell} H_u^+$. Outside finitely many small $\ell$, every $A_\ell$ is topologically perfect, any closed subgroup of $A_\ell$ surjecting onto~\eqref{eq:nori-sim} equals $A_\ell$, and across all $\ell\in\mathcal L$ we have
\begin{equation}\label{eq:sim-adj}
\im_{\mathrm{ad}}(\Delta_D) = \prod_{\ell\in\mathcal L} A_\ell.
\end{equation}
This also yields Theorem~\ref{thm:C}.
\end{proposition}

\begin{proof}
Work in the $m$-dimensional adjoint matrix representation over $\mathbb Z_\ell$ obtained by restriction of scalars, with $m = d[K_0:\mathbb Q]$. Let $K\subseteq A_\ell$ be a closed subgroup surjecting onto~\eqref{eq:nori-sim}, and lift a unipotent generator $1+N\in\Gamma_\ell^+$ of order $\ell$ to $1+Y\in K$. Since $N^m\equiv 0\pmod{\ell}$, we have $Y^m\in\ell M_m(\mathbb Z_\ell)$. For $\ell > 2m$, this implies $\ell^2\mid Y^\ell$ and $\binom{\ell}{j}/\ell \equiv (-1)^{j-1}/j\pmod{\ell}$ ($1\le j\le m-1$), so the binomial expansion gives
\begin{equation}\label{eq:cong-log}
\frac{(1+Y)^\ell - 1}{\ell} \bmod \ell = \sum_{j=1}^{m-1} \frac{(-1)^{j-1}}{j} N^j = \log(1+N).
\end{equation}
Because the logarithms $\log(1+N)$ span $\mathfrak h$ (Proposition~\ref{prop:sim-nori}), smoothness and injectivity of the adjoint differential show that $K$ covers the first principal congruence layer $\mathfrak h$. For $j\ge 1$ and odd $\ell$, $(1 + \ell^j X)^\ell \equiv 1 + \ell^{j+1} X \pmod{\ell^{j+2}}$, so induction and $\ell$-adic completeness force $K = A_\ell$. Applying this to $\im_{\mathrm{ad}}(\Delta_D)$ and to $\overline{[A_\ell,A_\ell]}$ proves both full adjoint image and topological perfectness at each $\ell\in\mathcal L$.

Because $A_\ell$ is topologically perfect, any nontrivial finite simple quotient $Q$ of $A_\ell$ is nonabelian, kills the pro-$\ell$ principal congruence kernel, and matches one of the simple residue factors $H_u(\kappa_u)^+$. Every such factor contains an element $x$ of order $\ell$ conjugate over $\mathbb F_\ell$ to all nonzero square powers $x^{a^2}$ ($a\in\mathbb F_\ell^\times$): in a split group take a root subgroup and its coroot torus, and in a pinned twisted group take a root subgroup for a diagram-fixed simple root (the central node for triality, or a fixed node for the $D_r$ or $E_6$ involution), whose $\mathbb F_\ell$-root subgroup survives modulo the prime-to-$\ell$ center.

If $Q$ also occurred as a quotient at a different characteristic $\ell'\ne\ell$, its faithful $d$-dimensional adjoint realization over $\overline{\mathbb F}_{\ell'}$ would send $x$ to a non-scalar semisimple matrix, so some eigenvalue ratio $\zeta$ would have order $\ell$. Conjugacy of $x$ to $x^{a^2}$ would then place $(\ell-1)/2$ distinct powers $\zeta^{a^2}$ among the at most $d(d-1)$ ordered ratios of eigenvalues:
\[
\frac{\ell - 1}{2} \le d(d-1).
\]
Discarding the finitely many primes $\ell \le 2d(d-1)+1$ eliminates any shared finite simple quotient across distinct characteristics. Because a nonabelian simple quotient of a finite product factors through a single coordinate, profinite Goursat's lemma, induction, and compactness yield~\eqref{eq:sim-adj}.

In Theorem~\ref{thm:C}, we have $Z(G)=1$ and the normalized representation already lands in $G(\mathcal O_u)$ at every place $u$. Formula~\eqref{eq:sim-adj} therefore gives the full product on $\Delta_F$, on $G_F$, and (by topological perfectness) on $G_{F^{\mathrm{sol}}}$. Semisimplicity and agreement of normalized polynomials identify repeated occurrences, and undoing the scalar twist leaves the images on $\Delta_F$ and $G_{F^{\mathrm{sol}}}$ unchanged. This completes Theorem~\ref{thm:C}.
\end{proof}

\subsection{Recovering all linear actions and descent to \texorpdfstring{$G_{F^{\mathrm{sol}}}$}{G_F^sol}}\label{subsec:recover-linear}\label{subsec:solvable-descent}

\begin{proposition}\label{prop:linear-and-descent}
In Theorems~\ref{thm:A} and~\ref{thm:B}, the group $\mathcal J = \prod_{\ell\in\mathcal L}\prod_{u\mid\ell} C_u(\mathcal O_u)$ is topologically perfect and satisfies
\[
R(\Delta_B) = R(G_{B^{\mathrm{sol}}}) = R(G_{F^{\mathrm{sol}}}) = \Phi(\mathcal J),
\]
with the center kernels described in Theorems~\ref{thm:A} and~\ref{thm:B}.
\end{proposition}

\begin{proof}
Fix a place $u\mid\ell$ and write $K_u = \overline{[C_u(\mathcal O_u),C_u(\mathcal O_u)]}$. By Proposition~\ref{prop:sim-adj-product}, $K_u$ maps onto $H_u^+$, and by finite perfectness of $C_u(\kappa_u)$, $K_u$ reduces onto $C_u(\kappa_u)$. Put $b = |Z(C_u)|$, so $\ell\nmid b$. Any element $x$ in the principal congruence kernel of $H_u(\mathcal O_u)$ is pro-$\ell$ and therefore admits a $b$th root $y$ in that kernel. Lift $y$ to an element $\tilde y \in K_u$. Its reduction modulo $\ell$ lies in $Z(C_u(\kappa_u))$ and hence has order dividing $b$. Thus $\tilde y^b \in K_u$ belongs to the principal congruence kernel of $C_u(\mathcal O_u)$ and maps to $x$:
\[
\tilde y^b \in K_u \cap \ker\big(C_u(\mathcal O_u)\to C_u(\kappa_u)\big) \xrightarrow{\;\sim\;} \ker\big(H_u(\mathcal O_u)\to H_u(\kappa_u)\big).
\]
Consequently $K_u$ contains the entire principal congruence kernel of $C_u(\mathcal O_u)$, so $K_u = C_u(\mathcal O_u)$. Taking products shows that $\mathcal J$ is topologically perfect.

Next, for any $g_1,g_2\in G_B$, lift their adjoint coordinates in $H_u(\mathcal O_u)$ to geometric points $\tilde g_1,\tilde g_2 \in C_u(\overline{\mathbb Q}_\ell)$. Because $Z(C_u)$ is central, the commutator $[\tilde g_1,\tilde g_2]$ is independent of the choice of lifts, Galois-invariant factor by factor, and integral over $\mathcal O_u$ because the central isogeny is finite. Hence the tuple of lifted commutators lies in $\mathcal J$. On each linear occurrence (including every companion family in Theorem~\ref{thm:B} by Proposition~\ref{prop:companion-triality}), $g_1$ and $g_2$ act as scalar multiples of the images of $\tilde g_1$ and $\tilde g_2$. Taking commutators kills the scalars, so $\Phi$ maps this lifted commutator tuple to the actual tuple of linear commutators $R([g_1,g_2])$.

Let $\mathcal K\subseteq\mathcal J$ be the closed subgroup generated by all these lifted commutators. By~\eqref{eq:sim-adj}, $\mathcal K$ surjects onto $\prod_{\ell\in\mathcal L} A_\ell$. Together with the central kernel $Z(\mathcal J)$, $\mathcal K$ therefore generates all of $\mathcal J$:
\[
\mathcal K \cdot Z(\mathcal J) = \mathcal J \implies \overline{[\mathcal J,\mathcal J]} = \overline{[\mathcal K,\mathcal K]} \subseteq \mathcal K.
\]
Since $\mathcal J$ is topologically perfect, we conclude $\mathcal K = \mathcal J$ and hence $R(\Delta_B) = \Phi(\mathcal J)$. Because $\Phi(\mathcal J)$ has no nontrivial prosolvable quotient and $G_{B^{\mathrm{sol}}}\subseteq\Delta_B$, we also obtain $R(G_{B^{\mathrm{sol}}}) = \Phi(\mathcal J)$. The center-kernel descriptions follow from $P/Q$: the geometric center is $C_4$ for odd $D_r$, is $\mu_2\times\mu_2$ for even $D_r$ (with distinct order-$2$ kernels whose product gives the third kernel in $D_4$), and acts faithfully on the minuscule modules of $E_6$ and $E_7$ (\S\ref{subsec:two-orders}).

Finally, we descend from $G_{B^{\mathrm{sol}}}$ to $G_{F^{\mathrm{sol}}}$ without assuming that $B/F$ is solvable. Clearly $G_{B^{\mathrm{sol}}}\subseteq G_{F^{\mathrm{sol}}}$. Conversely, any $g\in G_F$ normalizes $\Delta_B$. Conjugation by $g$ on the dense image in $H_u^+$ induces an automorphism $\theta_u(g)$ of the connected adjoint group over $(K_0)_u$. By residual irreducibility on $\Delta_B$ and bracket-span saturation (\S\ref{sec:integral-models}), the differential of $\theta_u(g)$ preserves the Lie lattice, so $\theta_u(g)\in\Aut_{\mathcal O_u}(H_u)$. Uniqueness on the dense image matches $\theta_u(g)$ across all occurrences over $u$, including all companions via the $G_F$-normalized joint derived Lie algebra of \S\ref{subsec:companion-det}.

Modulo inner automorphisms from $H_u^+$, the group $\Aut_{\mathcal O_u}(H_u)/H_u^+$ is an extension of a diagram subgroup inside $S_3$ by the abelian quotient $H_u(\mathcal O_u)/H_u^+$ (\S\ref{subsec:finite-logs}), and is therefore finite and solvable. The continuous homomorphism from $G_F$ to $\prod_{u}\Aut_{\mathcal O_u}(H_u)/H_u^+$ therefore kills $G_{F^{\mathrm{sol}}}$. For any $g\in G_{F^{\mathrm{sol}}}$, formula~\eqref{eq:sim-adj} supplies a single element $\delta\in\Delta_B$ inducing the exact same adjoint automorphisms $\theta_u(g)$ across all places $u$ simultaneously. Then $g\delta^{-1}$ centralizes the irreducible image of $\Delta_B$ on every occurrence and thus acts by scalars by Schur's lemma. Hence $R(G_{F^{\mathrm{sol}}})/\Phi(\mathcal J)$ is abelian. Since $G_{F^{\mathrm{sol}}}$ is topologically perfect, we deduce $R(G_{F^{\mathrm{sol}}}) = \Phi(\mathcal J)$. This completes Theorem~\ref{thm:A} and the simultaneous image assertion of Theorem~\ref{thm:B}.
\end{proof}

\newpage
\section{The third eight-dimensional representation and its polynomial}\label{sec:third-eight}

\subsection{A canonical summand}\label{subsec:canonical-summand}

\begin{proposition}\label{prop:third-eight}
At a common retained coefficient choice for two differently labeled families in Theorem~\ref{thm:B}, their tensor product decomposes over the joint derived group as $V_A\otimes V_B \simeq V_{56}\oplus V_C$, where $V_C$ is the unique irreducible $8$-dimensional summand (carrying the third label), is $G_F$-stable, and acts on $G_B$ by the third representation scaled by the product of the two scalars. On a density-one set of good places of $B$, the $8$ roots of $P_C$ are precisely the multiplicity-$4$ entries among the $64$ pairwise products of input roots (Figure~\ref{fig:triality}(a)).
\end{proposition}

\begin{proof}
Relabel the three eight-dimensional representations so that $V_A = V_0$ (vector) and $V_B = V_+$ (positive half-spin). Clifford multiplication provides a surjective $\Spin_8$-equivariant map
\[
V_0 \otimes V_+ \twoheadrightarrow V_-.
\]
The sum of highest weights is $\lambda = (3,1,1,1)/2$, which occurs with multiplicity $1$ in $V_0\otimes V_+$ and generates an irreducible summand $V_{56}$. Using the half-sum of positive roots $\rho = (3,2,1,0)$, the Weyl dimension formula gives
\[
\dim V_{56} = \prod_{1\le i<j\le 4} \frac{(\lambda+\rho)_i^2 - (\lambda+\rho)_j^2}{\rho_i^2 - \rho_j^2} = 56,
\]
which accounts for the full remaining dimension $64 - 8 = 56$.

Because $V_C = V_-$ is the unique $8$-dimensional irreducible summand of $V_A\otimes V_B$ over the joint derived group and $G_F$ normalizes that derived group, $V_C$ is $G_F$-stable. Over $G_B$, its scalar factor is the product of the two input scalars independently of the choice of central lifts by Proposition~\ref{prop:linear-and-descent}.

Finally, consider the $64$-element sumset $A_0 + A_+$. Adding a vector weight $\pm e_i$ to a positive half-spin weight either flips the sign of coordinate $i$ (producing each of the $8$ weights of $A_-$ with multiplicity $4$) or adds with the same sign to create an entry $\pm 3/2$ (producing $32$ outer weights of $V_{56}$, each with multiplicity $1$). Accidental coincidences among distinct weight evaluations cut out a proper algebraic locus on the joint torus, which has natural density $0$ by \S\ref{subsec:connected}. Outside this density-$0$ locus, the $8$ eigenvalues of $V_C$ are precisely the multiplicity-$4$ products among the $64$ pairwise products of roots of $P_A$ and $P_B$.
\end{proof}

\begin{figure}[t]
\centering
\definecolor{triGreenFill}{RGB}{16,118,62}
\definecolor{triGreenStroke}{RGB}{8,72,36}
\definecolor{triSlateFill}{RGB}{192,199,208}
\definecolor{triSlateStroke}{RGB}{82,92,104}
\definecolor{triRed}{RGB}{186,38,38}

\begin{tikzpicture}[font=\footnotesize]

\begin{scope}[shift={(0,5.80)}]
  \node[anchor=west, font=\small\bfseries] at (0, 3.82)
    {(a) Pairwise-sum weight multiplicities in $A_0 + A_+$ ($8 \otimes 8 = 56 \oplus 8$)};

  \draw[black, line width=0.7pt] (0,0) -- (12.3,0);
  \draw[black, line width=0.7pt] (0,0) -- (0,2.66);
  \foreach \m/\yy in {1/0.62, 2/1.24, 3/1.86, 4/2.48} {
    \draw[black!15, line width=0.45pt] (0,\yy) -- (12.3,\yy);
    \draw[black, line width=0.5pt] (0,\yy) -- (-0.12,\yy) node[left, inner sep=3pt] {$\m$};
  }
  \node[rotate=90, anchor=center, font=\scriptsize] at (-0.68, 1.33) {Multiplicity};

  \foreach \k in {1,...,8} {
    \pgfmathsetmacro{\xpos}{0.26 + (\k-1)*0.27}
    \filldraw[fill=triGreenFill, draw=triGreenStroke, line width=0.6pt]
      (\xpos, 0) rectangle (\xpos+0.19, 2.48);
  }
  \draw[triGreenStroke, line width=0.8pt] (0.26, 2.66) -- (2.34, 2.66);
  \node[triGreenStroke, anchor=south, align=center, font=\scriptsize\bfseries] at (1.30, 2.74)
    {$8$ weights of $A_-$\\[-1pt](mult.~$4$)};

  \draw[black!40, dashed, line width=0.6pt] (2.64, 0) -- (2.64, 3.20);

  \foreach \k in {1,...,32} {
    \pgfmathsetmacro{\xpos}{2.86 + (\k-1)*0.29}
    \filldraw[fill=triSlateFill, draw=triSlateStroke, line width=0.45pt]
      (\xpos, 0) rectangle (\xpos+0.19, 0.62);
  }
  \node[triSlateStroke, anchor=south, align=center, font=\scriptsize\bfseries] at (7.50, 0.78)
    {$32$ outer weights of the $56$-dim.\ summand\\[-1pt](mult.~$1$, one coordinate $\pm\tfrac{3}{2}$)};

  \node[draw=triGreenStroke!70, fill=triGreenFill!8, rounded corners=2pt, inner sep=4.5pt,
        anchor=north east, align=left, font=\scriptsize] at (12.22, 3.20)
    {Generic place: $4$-fold products isolate $A_-$ directly.\\
     At collisions: system~\eqref{eq:recon} recovers $P_C$ ($T_A,T_B\ne 0$).};

  \node[anchor=north, font=\scriptsize] at (6.15, -0.18)
    {The $40$ distinct weights in the $64$-element sumset $A_0 + A_+$ ($32 + 32 = 64$)};
\end{scope}

\begin{scope}[shift={(0,0)}]
  \node[anchor=west, font=\small\bfseries] at (0, 4.10)
    {(b) Zero-trace obstruction on $S^1$: central sign flip preserves $A_+,A_-$ but negates $A_0$};

  \begin{scope}[shift={(2.20, 2.05)}, scale=1.34]
    \draw[black!28, line width=0.55pt] (-0.98,0) -- (0.98,0);
    \draw[black!28, line width=0.55pt] (0,-0.98) -- (0,0.98);
    \draw[black!60, line width=0.75pt] (0,0) circle (1.0);

    \filldraw[fill=triSlateStroke, draw=black, line width=0.6pt] (0:1.0) circle (2.5pt);
    \draw[black, line width=0.6pt] (0:1.0) circle (4.2pt);
    \node[anchor=west, inner sep=8pt, font=\scriptsize] at (0:1.0) {$1,1$};

    \filldraw[fill=triSlateStroke, draw=black, line width=0.6pt] (180:1.0) circle (2.5pt);
    \draw[black, line width=0.6pt] (180:1.0) circle (4.2pt);
    \node[anchor=east, inner sep=8pt, font=\scriptsize] at (180:1.0) {$-1,-1$};

    \foreach \ang/\lbl/\anch in {25/$z$/south west, -25/$z^{-1}$/north west, 68/$w$/south west, -68/$w^{-1}$/north west} {
      \filldraw[fill=triGreenFill, draw=triGreenStroke, line width=0.7pt] (\ang:1.0) circle (2.5pt);
      \node[triGreenStroke, anchor=\anch, inner sep=3.5pt, font=\scriptsize\bfseries] at (\ang:1.0) {\lbl};
    }

    \foreach \ang/\lbl/\anch in {155/$-z^{-1}$/south east, 205/$-z$/north east, 112/$-w^{-1}$/south east, 248/$-w$/north east} {
      \filldraw[fill=white, draw=triRed, line width=0.9pt] (\ang:1.0) circle (2.4pt);
      \node[triRed, anchor=\anch, inner sep=3.5pt, font=\scriptsize] at (\ang:1.0) {\lbl};
    }

    \node[anchor=north, font=\scriptsize\bfseries] at (0, -1.32)
      {Vector spectrum on $S^1$};
    \node[anchor=north, font=\scriptsize] at (0, -1.58) {%
      \tikz[scale=1,baseline=-2.2pt]\filldraw[fill=triGreenFill, draw=triGreenStroke, line width=0.6pt] (0,0) circle (2.1pt);
      \;$A_0$ ($T_C>0$)\quad
      \tikz[scale=1,baseline=-2.2pt]\filldraw[fill=white, draw=triRed, line width=0.8pt] (0,0) circle (2.1pt);
      \;$-A_0$ ($-T_C<0$)};
  \end{scope}

  \draw[triRed, line width=1.05pt, -{Latex[length=6pt,width=4.5pt]}]
    (4.45, 2.15) -- (5.95, 2.15)
    node[midway, above=4pt, font=\scriptsize\bfseries, align=center] {Central sign\\[-1pt]in $\operatorname{Spin}_8$};

  \node[draw=black!50, fill=white, rounded corners=2pt, inner sep=6pt,
        anchor=west, align=left, font=\scriptsize] at (6.20, 2.05) {%
    \textbf{Half-spin spectra $A_+$ and $A_-$}\\[4pt]
    Sign flip on the two $\pm 1$ axes preserves parity\\
    and negates every half-spin weight value, hence:\\[3pt]
    \quad $\bullet\;\; T_A = 0$ and $T_B = 0$ (symmetric under $-1$)\\
    \quad $\bullet\;\; P_A, P_B$ and $d_A, d_B$ are \textbf{unchanged}\\
    \quad $\bullet\;\; $Vector trace flips:
      \textcolor{triGreenStroke}{$T_C = 2\operatorname{Re}(z+w)$} $\mapsto$
      \textcolor{triRed}{$-T_C$}\\[4pt]
    \textit{Thus $T_A = T_B = 0$ leaves a genuine pointwise}\\
    \textit{ambiguity (even given $d_A, d_B$).}
  };
\end{scope}

\end{tikzpicture}

\caption{Pointwise $\Spin_8$ triality reconstruction and its zero-trace obstruction (\S\ref{sec:third-eight}). \textbf{(a)}~In the $64$-element sumset $A_0+A_+$, the $8$ weights of $A_-$ have multiplicity $4$ while the $32$ outer weights of $V_{56}$ have multiplicity $1$; at eigenvalue collisions, system~\eqref{eq:recon} still recovers $P_C$ when $T_A,T_B\ne 0$. \textbf{(b)}~For the spectrum~\eqref{eq:zero-trace-spec} on $S^1$, the central sign flip preserves $P_A,P_B$ and $d_A,d_B$ while negating $T_C\mapsto -T_C$.}
\label{fig:triality}
\end{figure}

\subsection{Reconstruction also at collisions}\label{subsec:recon-collisions}

\begin{proposition}\label{prop:recon-formulas}
Let $A,B_1$ be the two input matrices at a common good class on $B$ and $C$ the matrix on the third $8$-dimensional summand, with traces $T_A,T_B,T_C$, multipliers $d_A=a^2, d_B=b^2, d_C=d_A d_B$, and $J_2=a_2(A)/d_A$. Then
\begin{equation}\label{eq:recon}
\begin{aligned}
T_B T_C &= (d_B/d_A)\big(a_3(A) + d_A T_A\big), \\
T_C^2/d_C &= a_4(A)/d_A^2 - T_B^2/d_B + 2J_2 + 2, \\
a_2(C) &= d_C J_2, \\
a_3(C) &= d_C(T_A T_B - T_C), \\
a_4(C) &= d_C^2\big(T_A^2/d_A + T_B^2/d_B - 2J_2 - 2\big),
\end{aligned}
\end{equation}
together with $a_{8-i}(C) = d_C^{\,4-i} a_i(C)$ ($0\le i\le 3$, $a_0=1$) and the symmetric counterpart of the first equation. In particular, $P_C(X)$ is determined explicitly whenever $T_A,T_B\ne 0$ (or whenever $d_A,d_B$ are given and one of $T_A,T_B$ is nonzero).
\end{proposition}

\begin{proof}
Remove scalars temporarily, so $a=b=1$ and $d_A=d_B=d_C=1$. On $\Spin_8$, the exterior powers of the vector representation $V_0$ decompose as
\[
\bigwedge^2 V_0 \simeq \mathfrak{so}_8, \qquad
\bigwedge^3 V_0 \simeq V_{56}, \qquad
\bigwedge^4 V_0 \simeq \operatorname{Sym}^2_0 V_+ \oplus \operatorname{Sym}^2_0 V_-.
\]
Here $\bigwedge^3 V_0$ has highest weight $e_1+e_2+e_3$, the sum of the two half-spin highest weights, and dimension $56$. The two self-dual and anti-self-dual summands of $\bigwedge^4 V_0$ have highest weights $e_1+e_2+e_3\pm e_4$, which are twice the two half-spin highest weights; each has dimension $35$ by the Weyl dimension formula, matching $\dim \bigwedge^4 V_0 = 70 = 35+35$ inside the $36$-dimensional symmetric squares $\operatorname{Sym}^2 V_\pm \simeq \operatorname{Sym}^2_0 V_\pm \oplus \mathbb C$.

Write $x,y,z$ for the three unscaled traces of $V_0,V_+,V_-$. From $V_+ \otimes V_- \simeq V_{56} \oplus V_0$ and $\tr(\operatorname{Sym}^2 V_\pm) = \tr(V_\pm)^2 - \tr(\bigwedge^2 V_\pm)$, we obtain
\[
\tr\Big(\bigwedge^3 V_0\Big) = yz - x, \qquad
\tr\Big(\bigwedge^4 V_0\Big) = (y^2 - J_2 - 1) + (z^2 - J_2 - 1) = y^2 + z^2 - 2J_2 - 2.
\]
Permuting $(V_0,V_+,V_-)$ cyclically and restoring the scalar powers of $a,b,ab$ yields all five equations in~\eqref{eq:recon}. Self-duality of $V_C$ with multiplier $d_C$ yields the palindromic relations $a_{8-i}(C) = d_C^{\,4-i} a_i(C)$. Whenever $T\ne 0$, formula~\eqref{eq:quartic} gives $d = T a_8 / a_7$, so $T_A,T_B\ne 0$ determines $d_A,d_B,d_C$ and recovers $P_C(X)$ completely even when eigenvalues collide in $V_A\otimes V_B$. If instead $d_A,d_B$ are supplied and $T_A\ne 0$, the symmetric counterpart of the first equation in~\eqref{eq:recon} gives
\[
T_C = \frac{d_A}{d_B T_A}\big(a_3(B_1) + d_B T_B\big). \qedhere
\]
\end{proof}

\subsection{Why a trace condition enters}\label{subsec:zero-trace}

Even when the multipliers $d_A$ and $d_B$ are known, vanishing traces $T_A=T_B=0$ leave a genuine pointwise ambiguity (Figure~\ref{fig:triality}(b)). Take the two half-spin representations as inputs and choose a complex torus element whose vector spectrum is
\begin{equation}\label{eq:zero-trace-spec}
1,\, 1,\, -1,\, -1,\, z,\, z^{-1},\, w,\, w^{-1}.
\end{equation}
On a torus lift in $\Spin_8$, the two vector coordinates corresponding to angles $0$ and $\pi$ have half-spin factors $\pm 1$ and $\pm i$. Flipping the signs in these two coordinates preserves parity and negates every half-spin weight value:
\[
(\epsilon_1,\epsilon_2,\epsilon_3,\epsilon_4) \longmapsto (-\epsilon_1,-\epsilon_2,\epsilon_3,\epsilon_4)
\quad\Longrightarrow\quad
\chi_{\omega} \longmapsto -\chi_{\omega}.
\]
Both half-spin spectra are therefore symmetric under $-1$, which forces $T_A = T_B = 0$. Now multiply this lift by the central element of $\Spin_8$ that acts as $-1$ on $V_+$ and $V_0$ and as $+1$ on $V_-$. This central shift preserves $P_A, P_B, d_A, d_B$ identically, while negating the vector spectrum and sending $T_C \mapsto -T_C$, which is nonzero for generic $z,w$. Thus separate input polynomials cannot determine $P_C$ pointwise when $T_A = T_B = 0$, completing the proof of Theorem~\ref{thm:B}. \qed

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:A}, \ref{thm:B}, and~\ref{thm:C} propagate single-place algebraic monodromy to simultaneous integral commutator images across the half-spin family ($D_r$, $r\ge 5$), $E_6(27)$, $E_7(56)$, $\Spin_8$ triality, and (under~\eqref{eq:envC}) $G_2(7,14)$ and $E_8(248)$. Once density-one fullness is established, all three theorems use the same integral descent pipeline: Lie-lattice saturation, Whitehead lifting ($H^2=0$), étale descent over $K_0$, Nori's theorem, congruence layers, and profinite Goursat's lemma.

Two open problems mark the boundaries of these methods. First, Theorem~\ref{thm:C} requires~\eqref{eq:envC} because $\mathfrak g_2$ and $\mathfrak e_8$ have zero-weight multiplicities $2$ and $8$, which regularity excludes:

\begin{openquestion}[Unconditional residual envelopes for $G_2$ and $E_8$]\label{oq:envC}
\hfill\\
Let $\rho=(\rho_\lambda)$ be a weakly compatible system over a number field with uniformly potentially unipotent bad inertia whose connected derived action at one coefficient place is a non-regular $V_7$, $\mathfrak g_2$, or $\mathfrak e_8$. Does the residual algebraic envelope property~\eqref{eq:envC} hold unconditionally for all sufficiently large rational primes $\ell$?
\end{openquestion}

Second, among the five exceptional types, $F_4$ (minimal dimension $26$, adjoint dimension $52$, zero-weight multiplicities $2$ and $4$, two root lengths) is the sole type remaining in Figure~\ref{fig:landscape}. Because the Lie-lattice saturation and Whitehead lifting steps of \S\S\ref{sec:integral-models}--\ref{sec:simultaneous} hold for any simple Chevalley group outside finitely many primes, we expect the same simultaneous integral image once root-length recognition and residual envelopes are proved:

\begin{conjecture}[Simultaneous integral images in type $F_4$]\label{conj:F4}
\hfill\\
Let $\rho=(\rho_\lambda)$ be a weakly compatible system over a number field $F$ with uniformly potentially unipotent bad inertia whose connected derived action at one place is the $26$-dimensional minimal representation or the $52$-dimensional adjoint representation of $F_4$, and let $K_0$ be the field generated by the characteristic polynomials of the scalar-normalized system. Then there is a density-one set $\mathcal L$ of rational primes for which the normalized simultaneous representation $R^\circ$ satisfies
\[
R^\circ(G_F) = R^\circ(\Delta_F) = R^\circ(G_{F^{\mathrm{sol}}})
= \prod_{\ell\in\mathcal L} \prod_{u\mid\ell} F_4(\mathcal O_u).
\]
\end{conjecture}

Finally, while~\eqref{eq:recon} recovers $P_C$ whenever $T_A,T_B\ne 0$ (or $d_A,d_B$ are known and one trace is nonzero), \eqref{eq:zero-trace-spec} shows pointwise polynomial data cannot resolve the central sign when $T_A=T_B=0$; whether global compatibility or local Hodge--Tate data determines that sign at zero-trace places remains open.

\appendix
\section{Endomorphism multiplicities, bracket uniqueness, and split octonions}\label{app:uniqueness}

We now prove Lemma~\ref{lem:adj-unique} case by case.

\subsection{Saturation and the half-spin calculation}\label{subsec:saturation}

\begin{proposition}\label{prop:app-halfspin}
Lemma~\ref{lem:adj-unique}(1) holds for the $8$-dimensional orthogonal representation of $D_4$ and for the half-spin representations of $D_r$ ($r\ge 5$).
\end{proposition}

\begin{proof}
Drop the finitely many primes ramified in a fixed number field. By~\cite[Lemma~5.3.1(3)]{BLGGT}, a finite unramified Galois extension of $\mathbb Q_\ell$ with integer ring $\mathcal O$ defines the occurrence and the coefficient embeddings in use. Choose a stable $\mathcal O$-lattice $T$ whose reduction $T/\ell T$ is absolutely irreducible, and define the saturated Lie lattice $\mathfrak t = \mathfrak s\cap\End_{\mathcal O}(T)$ as in~\eqref{eq:sat-lie}. Saturation yields an injection
\[
\mathfrak t / \ell\mathfrak t \hookrightarrow \End(T/\ell T)
\]
of dimension $d = \dim\mathfrak s$. By bounded-degree polynomial interpolation on conjugation by~\eqref{eq:nori-curves} over $\mathbb F_\ell$, the subspace $\mathfrak t/\ell\mathfrak t$ is stable under the geometric residual curve group.

For $\SO_8$, scale the invariant symmetric bilinear form on $T$ to be primitive over $\mathcal O$. Its reduced radical is a proper invariant subspace of $T/\ell T$ and therefore vanishes by Proposition~\ref{prop:8dim-blocks}. Thus $\mathfrak t$ is the skew-symmetric Lie algebra of a unimodular symmetric form over $\mathcal O$ and reduces directly to $\mathfrak{so}_8$.

Now let $V$ be a half-spin representation of $D_r$ ($r\ge 5$) with vector representation $W_0$. In characteristic $0$, Clifford theory~\cite[Lectures~19--20]{FH} decomposes $\End(V)$ as
\begin{equation}\label{eq:halfspin-end}
\End(V) \simeq
\bigoplus_{\substack{0\le j<r \\ j\text{ even}}} \bigwedge^j W_0
\;\oplus\; M, \qquad
M = \begin{cases}
0 & r\text{ odd}, \\
(\bigwedge^r W_0)_\pm & r\text{ even}.
\end{cases}
\end{equation}
When $r$ is even, a normalized volume element separates the two middle-degree Hodge summands $(\bigwedge^r W_0)_\pm$. Checking highest weights and applying the Weyl dimension formula shows that every summand in~\eqref{eq:halfspin-end} is irreducible, with dimensions $\binom{2r}{j}$ ($j<r$ even) and $\binom{2r}{r}/2$ ($r$ even). The adjoint summand $\bigwedge^2 W_0$ has dimension $d = r(2r-1)$. Every higher summand has strictly larger dimension: for $j\ge 4$ with $j<r$ we have $\binom{2r}{j} \ge \binom{2r}{4} > d$, and for even $r\ge 6$ we have $\binom{2r}{r}/2 \ge \binom{2r}{4}/2 > d$. Only the trivial line $j=0$ has dimension smaller than $d$. Consequently, $\End(V)$ contains a unique $d$-dimensional submodule.

Fix a characteristic-$0$ splitting of~\eqref{eq:halfspin-end} over a number field, and clear denominators in both the equivariant isomorphism and its inverse; by flatness, both maps remain equivariant over the localized split group scheme. Retaining the nonzero spanning Lie-operator minors (\S\ref{subsec:transitivity}) for $V$ and every constituent spreads this decomposition to the geometric residual action outside finitely many primes. Since the Lie algebra of the residual curve group is a $d$-dimensional submodule of $\End(T/\ell T)$, uniqueness identifies it with $\mathfrak t/\ell\mathfrak t$, bracket included.
\end{proof}

\subsection{Recognizing the adjoint inside the minuscule endomorphisms}\label{subsec:exc-end}

\begin{proposition}\label{prop:app-exc}
Lemma~\ref{lem:adj-unique}(1) holds for $E_6(27)$ ($d=78$) and $E_7(56)$ ($d=133$).
\end{proposition}

\begin{proof}
Work first in characteristic $0$, and let $\lambda$ be the minuscule highest weight of $V$. Every highest weight $\mu$ occurring in $\End(V) \simeq V\otimes V^\vee$ lies in the root lattice $Q(R)$ and satisfies $\|\mu\|\le 2\|\lambda\|$. Moreover, the dimension of the simple module $V_\mu$ is at least the Weyl orbit size $|W\cdot\mu|$. Suppose $\mu\ne 0$ satisfies $|W\cdot\mu|\le d$. Then the stabilizer $W_\mu$, which is generated by the simple reflections at nodes where $\mu$ has Dynkin label $0$, must satisfy
\[
|W_\mu| \ge \frac{|W|}{d}.
\]
Recall that $|W(A_j)| = (j+1)!$ and $|W(D_j)| = 2^{j-1} j!$. We test the parabolic subgroups obtained by deleting nodes from the Dynkin diagram:
\begin{itemize}
\item In $E_6$ (branch lengths $2,2,1$), we require $|W_\mu| \ge 51840/78 = 664.6\dots$. Among single-node deletions, only $D_5$ (order $1920$) and $A_5$ (order $720$) exceed this bound; the remaining single deletions give $A_4+A_1$ (order $240$) or $A_2^2+A_1$ (order $72$), and any two deletions leave order at most $192$.
\item In $E_7$ (branch lengths $3,2,1$), we require $|W_\mu| \ge 2903040/133 = 21827.3\dots$. Among single-node deletions, only $E_6$ (order $51840$) and $D_6$ (order $23040$) exceed this bound; all other single deletions have order at most $7! = 5040$, and any two deletions leave order at most $1920$.
\end{itemize}
The fundamental weights with stabilizer $D_5$ (in $E_6$) or $E_6$ (in $E_7$) are the minuscule weights $\lambda$, while the other surviving fundamental weight is the highest root $\theta$, which has orbit size $|W\cdot\theta| = 72$ in $E_6$ and $126$ in $E_7$.

Solving the Cartan equations gives
\[
\|\lambda\|^2 = \frac{4}{3}\;\;(E_6), \qquad \|\lambda\|^2 = \frac{3}{2}\;\;(E_7), \qquad \|\theta\|^2 = 2.
\]
Hence $\|k\theta\| = k\sqrt{2} > 2\|\lambda\|$ for every $k\ge 2$, ruling out all higher multiples of $\theta$. In $E_6$, any positive multiple of $\lambda$ lying in $Q(R)$ is at least $3\lambda$, whose norm $3\sqrt{4/3} = 2\sqrt{3}$ exceeds $2\|\lambda\|$. In $E_7$, the weight $2\lambda$ lowers at the minuscule tip $i$ to the adjacent fundamental weight $2\lambda - \alpha_i$, whose Weyl orbit size exceeds $133$. Thus the only nonzero highest weight of $\End(V)$ with constituent dimension at most $d$ is $\theta$.

We next check that the adjoint representation $\mathfrak s$ occurs in $\End(V)$ with multiplicity $1$, or equivalently that $V$ occurs in $V\otimes\mathfrak s$ with multiplicity $1$. Let $w\in V\otimes\mathfrak s$ be a highest-weight vector of weight $\lambda$, and write $v_\lambda\in V$ for a highest-weight vector. We claim that $w$ projects nontrivially to $v_\lambda\otimes\mathfrak h$. Otherwise, among the nonzero terms of $w$ with minimal positive lowering height in the first factor, every simple raising operator $e_j$ would annihilate the first factor, which is impossible below $v_\lambda$ in an irreducible highest-weight module. Write the projection of $w$ onto $v_\lambda\otimes\mathfrak h$ as $v_\lambda\otimes H$ with $H\in\mathfrak h$. At every node $j$ where $\langle\lambda,\alpha_j^\vee\rangle = 0$, the vector $\lambda - \alpha_j$ is not a weight of $V$, so the raising equation $e_j\cdot w = 0$ forces
\[
\alpha_j(H) = 0 \qquad \text{for every } j \text{ with } \langle\lambda,\alpha_j^\vee\rangle = 0.
\]
Because $\lambda$ is a fundamental weight, only a single node has nonzero Dynkin label. Hence $H$ lies in a $1$-dimensional subspace of $\mathfrak h$, proving $\dim\Hom_{\mathfrak s}(V,V\otimes\mathfrak s) \le 1$. Differentiating the action gives multiplicity at least $1$, and Schur's lemma gives multiplicity $1$ for the trivial summand. Spreading the decomposition out to characteristic $\ell$ exactly as in Proposition~\ref{prop:app-halfspin} identifies $\mathfrak t/\ell\mathfrak t$ on reduction.
\end{proof}

\subsection{The adjoint bracket and the octonion product}\label{subsec:adj-octonion}

\begin{proposition}\label{prop:app-thmC}
Lemma~\ref{lem:adj-unique}(2) holds for the adjoint actions $\mathfrak g_2,\mathfrak e_8$ and for the $7$-dimensional action $V_7$ of $G_2$.
\end{proposition}

\begin{proof}
We first descend the normalized linear representation to $k=(K_0)_u$. Start with a stable lattice over a finite extension of $k$. By absolute residual irreducibility, we can pick $n^2$ elements in the group image whose matrices form a basis of the residual matrix algebra, so their trace-pairing determinant is a unit while all their pairwise traces lie in $k$. Their $\mathcal O_u$-span $\Lambda$ is a unital $\mathcal O_u$-order containing the group image whose reduction $\Lambda/\ell\Lambda$ is central simple over the finite field $\kappa_u$, hence split by Wedderburn's theorem. Lifting a rank-$1$ idempotent $e_0\in\Lambda/\ell\Lambda$ via Hensel iteration $X\mapsto 3X^2 - 2X^3$ gives an idempotent $e\in\Lambda$, and the free rank-$n$ left ideal $T = \Lambda e$ over $\mathcal O_u$ realizes the normalized representation integrally over $\mathcal O_u$.

\emph{Adjoint actions ($\mathfrak g_2$ and $\mathfrak e_8$).} On a split adjoint Lie algebra $\mathfrak g$, we prove that any $G$-equivariant alternating map $\beta:\bigwedge^2\mathfrak g\to\mathfrak g$ is a scalar multiple of the Lie bracket $[\cdot,\cdot]$ both in characteristic $0$ and in large characteristic $\ell$. By weight comparison on a split Cartan subalgebra $\mathfrak h$, we have $\beta(\mathfrak h,\mathfrak h)\subseteq\mathfrak h$. Because $-1\in W$ (a half-turn in $G_2$, or the coordinate sign flip in $D_8\subset E_8$), the involution $-1$ acts as $-1$ on $\mathfrak h$ and as $+1$ on $\bigwedge^2\mathfrak h$, which forces $\beta|_{\bigwedge^2\mathfrak h} = 0$.

For each root $\alpha$, weight comparison writes $\beta(H,X_\alpha) = c_\alpha(H) X_\alpha$ for a linear functional $c_\alpha\in\mathfrak h^\vee$. Applying the infinitesimal action of $X_\alpha$ to any pair $(H,K)\in\mathfrak h^2$ gives
\[
\alpha(H) c_\alpha(K) - \alpha(K) c_\alpha(H) = 0 \implies c_\alpha = k_\alpha \alpha
\]
for a scalar $k_\alpha$. By Weyl invariance, $k_\alpha$ depends only on the length of $\alpha$. Now take two simple roots $\alpha,\eta$ (of distinct lengths in $G_2$, or adjacent in $E_8$) such that $Z = [X_\alpha,X_\eta]\ne 0$, and write $\beta(X_\alpha,X_\eta) = m Z$. Applying the infinitesimal action of $X_\alpha$ to the pair $(H,X_\eta)$ yields
\[
k_\eta \eta(H) = -m\alpha(H) + k_{\alpha+\eta}(\alpha+\eta)(H) \qquad (H\in\mathfrak h).
\]
Since $\alpha$ and $\eta$ are linearly independent, $m = k_\eta = k_{\alpha+\eta}$, and reversing $\alpha$ and $\eta$ gives $m = k_\alpha$ as well. Subtracting $m[\cdot,\cdot]$ from $\beta$ kills every pair meeting $\mathfrak h$. Applying $X_\alpha$ then kills every pair whose first entry is $[X_\alpha,H] = -\alpha(H)X_\alpha$, which covers all root spaces and yields $\beta = m[\cdot,\cdot]$.

Because equivariance is a linear system over $k$, Zariski density descends this $1$-dimensional line to $k$. Scaling to a primitive integral map $\beta:\bigwedge^2 T\to T$, the Jacobi identity holds integrally from characteristic $0$, and interpolation on order-$\ell$ curves identifies its reduction with a nonzero multiple of the split bracket.

\emph{Minimal action $V_7$ of $G_2$.} The invariant symmetric form embeds $\mathfrak g_2\hookrightarrow\bigwedge^2 V_7$ as an irreducible $14$-dimensional submodule with no nonzero $G_2$-map to $V_7$, whereas the octonion cross product surjects $\bigwedge^2 V_7 \twoheadrightarrow V_7$. Counting dimensions ($21 = 14+7$) gives
\[
\bigwedge^2 V_7 \simeq \mathfrak g_2 \oplus V_7,
\]
so the invariant cross product is unique up to scalars, and this decomposition persists in large characteristic $\ell$ by the spanning-minor argument of \S\ref{subsec:transitivity}. Descend a primitive integral alternating product $X(x,y)$ on $T$, and write $X_x(y) = X(x,y)$. Define a symmetric bilinear form $b$ and a multiplication on $\mathcal O_u\oplus T$ by
\[
b(x,y) = -\frac{1}{6}\tr(X_x X_y), \qquad
(a,x)(c,y) = \big(ac - b(x,y),\, ay + cx + X(x,y)\big).
\]
For the standard octonion cross product, one has $X_x^2(y) = b(x,y)x - b(x,x)y$. Therefore $b$ is unimodular over $\mathcal O_u$, and $\mathcal O_u\oplus T$ is a unital composition algebra of norm $N(a,x) = a^2 + b(x,x)$. Over the finite residue field $\kappa_u$, this $3$-fold Pfister form is isotropic and hence split. By smoothness for odd $\ell$, hyperbolic pairs lift from $\kappa_u$ to $\mathcal O_u$, so $\mathcal O_u\oplus T$ is the split octonion algebra over $\mathcal O_u$. By~\cite[Theorems~2.1.7 and~2.2.1]{AHW}, its automorphism group scheme is the split integral group $G_2$. Both the normalized Galois image and its residual curves preserve this multiplication, so the Lie lattice reduces to the adjoint Lie algebra of the geometric residual curve group by dimension comparison.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\end{document}